\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm,top=27mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,67,92}
\definecolor{teal}{RGB}{8,100,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
 pdftitle={Projective fillings and a framed rotation concordance in every codimension},
 pdfauthor={Nuutti Kuosa}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\CP}{\mathbb C P}
\newcommand{\eps}{\varepsilon}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\hofib}{\operatorname{hofib}}
\newcommand{\hocolim}{\operatorname{hocolim}}

\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathbf i}
\title{\vspace{-2em}\bfseries\LARGE Projective fillings and a framed rotation\\[3pt]
concordance in every codimension}
\author{\href{https://orcid.org/0009-0003-4770-6289}{Nuutti Kuosa}}
\date{\small 27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each positive integer $q$ we prove the existence of a
$C^2$ foliation on $\mathrm{SO}(q)\times\mathbb{R}^q\times[0,1]$
transverse to the fibres over the group and time. Its leaves on the two end collars
are given by $y=a$ and $y=ga$. We interpret the construction
requested in Hurder's Problem F.5.4 in Langevin's list as a
procedure from $q$. For $q\ge5$ it includes an unbounded
search for a finite frame homotopy. Each candidate can be checked by quantifier elimination.
Homotopy comparisons prove termination classically. We give no
complexity bound and have not run the full search.
Local inverses and limits with derivative estimates
then give charts. The geometric step fills a framed Hopf
pullback with a prescribed stabilization. We
assemble these fillings on a union of products of projective
spaces and compare the resulting lift with discrete linear
actions. An average over a finite Weyl group in a rational
auxiliary space gives an ordinary null-homotopy of the frame
orbit. The proof does not assume the smooth Haefliger--Thurston
connectivity conjecture. As a separate application, projective
tests and flat sphere bundles detect all rational characteristic
classes of the oriented normal bundle through degree $2q$.
\end{abstract}
\setcounter{tocdepth}{1}
\begingroup
\makeatletter
\renewcommand*\l@section[2]{%
  \addvspace{.32em}%
  \@dottedtocline{1}{0pt}{1.9em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\section{The rotation problem}\label{intro}

On $\SO(q)\times\R^q$ the level sets of $y$ and of $g^{-1}y$
give two foliations. Both are transverse to the fibres over
$\SO(q)$. The problem is to join them through a foliation on
the product with $I=[0,1]$ while retaining fibre transversality.
On an end collar we speak of the leaves of the restricted
foliation.

\begin{theorem}\label{main}
For every positive integer $q$ there exists a jointly
$C^2$ codimension $q$ foliation on
\[
           \SO(q)\times\R^q\times I
\]
everywhere transverse to the fibres $\{g\}\times\R^q\times\{t\}$.
On collars of $0$ and $1$ the respective level maps are
\[
                    y,\qquad g^{-1}y .
\]
Thus the leaves there have equations $y=a$ and $y=ga$ with
$a\in\R^q$. The vertical basis induces a normal framing.
\end{theorem}

\paragraph{Construction.}
For $q\le4$ the constructions in the small ranks below and in
Section~\ref{examples} avoid the search of Proposition~\ref{finite-homotopy}.
For $q\ge5$ that proposition finds a frame homotopy by an
unbounded search for finite semialgebraic data.
Each candidate is checked by quantifier elimination. The
homotopy comparison theorems prove that some candidate passes.
They are not needed to check a candidate or to construct
charts from a successful one.
The resulting chart data consist of formulas with local
domain tests and error estimates for values and the first
two vertical derivatives. See Sections~\ref{finite}
and~\ref{margins}.

Hurder asks for an explicit construction in \cite[F.5.4]{List}.
Fibre transversality implies transversality to the time slices in
\cite[Problem~14.4]{Hurder}. Reversing time gives the order of the
ends in the opening sentence of that problem. Compare the framed germ
questions of Vogt in \cite[F.2.1--2]{List} and \cite[Problem~14.3]{Hurder}.
We seek a construction from the integer
$q$, including a way to make the auxiliary homotopies. Our meaning
of construction allows a series with control of two derivatives,
finite searches with a proof of termination, and local inverses
obtained by contractions. We specify which steps use these devices.
We prove termination classically by establishing the existence of
finite witnesses. We give no complexity bound for the search.
The full finite search has not been run. In particular we make no
claim about a small number of coordinate charts. A gain to local
$C^{2,\alpha}$ for a range of positive exponents is recorded
in Section~\ref{holder}. Appendix~\ref{smoothappendix} improves
the range and gives a smooth version in ranks $1$ through $8$
and $10,12$. Its smooth local commutator input is qualitative.
Our smooth construction does not cover the remaining ranks.

Two ingredients play different roles. First, the geometric construction
in Theorem~\ref{stabilized} gives a transverse atlas on the tautological
complex line over $\CP^n$ with only $n-2$ trivial real directions,
$n\ge2$. The behaviour of this atlas upon adding one more direction
will be essential. Its proof uses a cancellation for an $l$-torus in
an $n$-dimensional transverse space when $l<n$. The strict inequality
enters the second derivative estimate. This part takes place entirely
in actual families of charts.

Second, an ordinary lift on one projective space will not by itself
give the desired homotopy of the whole rotation group. We assemble
one lift on a union of products and compare it with a fixed discrete
torus. We use the completed sections and rational auxiliary space
of \cite[\S\S2--3]{Kuosa}. The new use of these sections requires
compatibility on the discrete torus. We spell out this requirement
in Section~\ref{comparison}. An average is taken in a simplicial
affine space. Only after returning to the original auxiliary fibre
do we conclude that the integral frame orbit is null. A finite
part of the constructed model then supports an ordinary homotopy
and admits transverse charts.

\paragraph{Guide to the proof.}
Sections~\ref{atlas}--\ref{topcell} construct the local
fillings and the relative stabilization. The input to the
comparison is assembled in Sections~\ref{test}--\ref{diagrams}.
Sections~\ref{comparison} and~\ref{orbit} prove ordinary nullity.
Proposition~\ref{finite-homotopy} converts this assertion into
a finite search. In particular, the object found by the search
is a semialgebraic homotopy in a finite frame bundle.
The transverse charts themselves need not be semialgebraic.
The end of Section~\ref{finite} constructs them, and
Section~\ref{margins} gives the estimates for carrying out
the analytic choices. The proof in class $C^2$ uses none of
the appendices.

\paragraph{Notation for the comparison.}
The following symbols are used together in
Sections~\ref{test}--\ref{finite}. Other uses, such as the
coordinate $S=s+T$ in a stabilized chart, are local.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
$G,B$ & $\SO(q)$ and its classifying space \\
$G',B'$ & odd subgroup $\SO(2r+1)$ and its classifying space \\
$K,\xi$ & projective test complex and prescribed bundle \\
$Y,V$ & discrete classifying space and union of comparison cylinders \\
$S(X)$ & realization of the singular simplicial set of $X$ \\
$C(q),E$ & Grassmannian skeleton and auxiliary base built from $S(V)$ \\
$F$ & frame space over $E$, modelling the fibre of $E\to B$ \\
$\mathcal D,A$ & auxiliary space over $B$ and its rational fibre \\
$E_\alpha$ & finite model used in the search
\end{tabular}
\end{center}

\subsection*{Relation to earlier work}
Ga\"el Meigniez discusses the ordinary frame orbit in
\cite[Question~9.2]{NY}, reports the answer through rank four
on Hurder's authority and lists real cohomological injectivity
through degree $2q$ as consequence (3) of an all-rank answer.
We give separate tests for the $C^2$ conclusion. In the rational
case \cite[F.2.5]{List} relates injectivity to F.2.1 and F.5.4
and refers to J.~Petro's 1982 thesis. We use no such equivalence.
For the classical product argument and its
application through rank four see \cite[Proposition~3.1]{Product}.
In class $C^1$,
Tsuboi's theorem \cite{Tsuboi} already gives a weak equivalence
of the normal bundle map \cite[Theorem~4.5]{Classifying}, so the
ordinary orbit and characteristic class questions in that class
follow directly.
Kuosa gives explicit smooth constructions for
$q=3,4$ in \cite{K3,K4}. Ordinary orbit results using classical
connectivity in ranks $5,6,7,8,10,12$ appear respectively in
\cite{K5,Kuosa,K78,K1012}.

Two related constructions give more detail in low ranks.
In rank four, \cite{K4P} gives a smooth concordance with 218 prisms
and explicit lower bounds for the vertical determinants.
In rank five, \cite{K5H} gives a rotation concordance and a relative
Hopf filling that preserves prescribed charts and transitions on an
outer collar. We prove Theorem~\ref{main} independently of both
constructions.

For arbitrary rank,
\cite[Theorem~1.4]{Kuosa} already implies ordinary nullity from
the smooth connectivity assertion of \cite{Shin}. Relative recovery
and radial extension from such a homotopy are discussed in
\cite[\S2]{Frame}. Under the smooth Haefliger--Thurston
hypothesis, \cite[\S3]{Frame} also gives vanishing on reduced
homology for the frame orbit in every rank and cohomological
injectivity through degree $2q+1$ in class $C^2$.

Alternatively, for $q\ge2$ the $C^2$ fibre is reported to be
exactly $(2q-1)$-connected in \cite[(i), Theorem~1]{ShinOrder}.
Thus the smooth $2q$ bound would fail in this regularity.
The reported connectivity exceeds the largest rational
homotopy degree of $\SO(q)$ and would suffice by
\cite[Theorem~1.1]{Kuosa}, using the same linear germs for the
completed sections. It would also give injectivity with constant
coefficients through degree $2q$ in class $C^2$. Indeed, in
the cohomology Serre spectral sequence of the normal bundle map,
the first possible differential to the base row from a positive
fibre degree then has length $2q+1$. For odd $q$ the homology
isomorphism below $2q$, together with the torsion lifts of
\cite[Lemma~4.1]{K5}, would also yield the additive splitting
through $2q+1$. The last two degrees have no free part, since
neither is a multiple of four. This argument does not exhibit
the test manifolds. We use neither connectivity claim.
These recent manuscripts are cited for their stated results,
without an independent certification of their proof packages here.
No priority claim for existence is intended. Our aim is to
realize the orbit contraction on a finite part of a specified
diagram carrying transverse charts, with a way to find the data.

The projective formulas are nested variants of
\cite[Theorem~2.1]{K5}.
The distinction
between ordinary and circle-equivariant Hopf fillings matters
here, in view of the obstruction in \cite{KCircle}. The
concordances below allow changes of the transverse charts which
do not preserve the given circle action. The self-similar
placement of commuting fields is adapted from \cite{KFlows},
in the tradition of Mather's infinite repetition argument
\cite{Mather,Mather74}. For the homology of foliated products
and related scaling arguments see Tsuboi \cite{Tsuboi85}.
We apply it to a pair of atlases and retain the entire concordance
in one higher rank. The comparison with a discrete torus, the
choice of a maximal $p$-toral object and the use of nested
projective tests were already developed in \cite[\S3]{K1012}.
Here the comparisons have to coexist on a union in all ranks,
including the faces of the simplices in its homotopy colimit.
The low-dimensional subdivision in Lemma~\ref{elem} adapts
the spatial fragmentation of \cite{Shin}. Our derivative
estimates give a construction in class $C^2$. The unpublished
notes \cite{KCircle,KFlows,KDetect} record related results and
the origins of some arguments. No result from those notes
is required without proof.

\subsection*{Small ranks}

For $q=1$ the product foliation suffices. For $q=2,3$ use
Corollary~\ref{cells} on the rotation group with the two prescribed
end atlases, since $\dim\SO(q)\le q$. Section~\ref{atlas} then
gives relative smoothing and extension to the whole fibre.
In the part of the proof involving completion we always take $q\ge3$.

\section{Transverse charts and changes of parameters}\label{atlas}

A transverse chart in a bundle $E\to Z$ of rank $q$ is a map
$K(b,x)$ on an open part of the total space with values in $\R^q$,
with $D_x K$ invertible in local bundle coordinates. On overlaps,
at each point, there must be a \emph{fixed} local $C^2$
diffeomorphism $T$ of $\R^q$ such that $K'=T\circ K$ on a common
neighbourhood in the base and fibre. We only need the germ of $T$.
It is unique, since $K$ on the single fibre already has open image
near the point. Inverses and the triple overlap law follow. The charts
cover a neighbourhood of the zero section. We may choose their
orientations consistently for oriented bundles by postcomposing with
reflections on separate patches. On a smooth base, jointly $C^2$
charts define a foliation by their local levels. In a fixed trivialization
we call an atlas horizontal where $x$ itself is an admissible chart.
In particular the atlas over a point is horizontal.

A concordance is such an atlas over a product with $I$, equal to the
specified end atlases on product collars. We use equality of atlases to
mean that all the charts are mutually compatible on the indicated
overlap. This lets us keep specified representatives themselves whenever
required. Substitution of $(f(b),A_b(x))$ in every chart, on the open
preimages of the domains, preserves all transitions. It preserves
vertical invertibility if $D_x A_b$ is invertible. When $f$ also
depends on $x$ we check the full vertical derivative separately.

\subsection{Continuous parameters}
On compact metric bases we also use charts which are continuous with
their first two fibre derivatives. The very same fixed transition rule
holds. In particular testing compatibility separately at each base
point would be insufficient. Continuous base substitutions and
continuous families of linear isomorphisms are allowed.

Suppose two such atlases agree on the intersection of two closed
pieces of a finite closed cover. At an intersection point use the
fixed transition on the intersection to postcompose one local chart.
The two representatives then agree on a relative neighbourhood in
the intersection for an open set of fibre variables. Shrink the domains
to a common neighbourhood and glue. The chart and both fibre
derivatives are continuous by closed pasting. Two resulting charts
have fixed transitions on each piece. Those transitions agree as
germs, by restriction to the common fibre and its open chart image.
They therefore give one transition after shrinking. This argument
also works with finitely many pieces, since closed pieces missing the
point can first be excluded and the germs from pieces meeting there
all agree. In particular it applies at corners.

\begin{lemma}[Relative smoothing]\label{smooth}
On a compact smooth manifold, possibly with boundary, with a smooth
Euclidean bundle, continuous
parameter charts can be replaced, after shrinking the radius, by jointly
$C^2$ charts. The replacement is connected to the original by a
continuous parameter concordance. It can be taken identical near a
closed set on a neighbourhood of which the charts are already jointly
$C^2$. This includes retaining a smaller closed boundary collar
inside a regular open collar. The same statement holds in class
$C^\infty$ when all fibre
derivatives are continuous and transitions are smooth.
\end{lemma}

\begin{proof}
Use a finite smooth partition of unity $\lambda_i$ on the base, with
supports in patches where $K_i$ is defined on a fixed ball. Use a smooth
cutoff $\zeta$ equal to one near the prescribed set and supported
where the charts are already regular. In smooth local orthonormal frames
put $A_i(b)=D_xK_i(b,0)$. Take $M\ge1$ bounding the norms of $A_i$
and $A_i^{-1}$ on the supports. Choose $r>0$ with
$\|D_xK_i(b,x)-A_i(b)\|<1/(16M)$ for $|x|\le r$ there.
Choose smooth $L_i(b)\colon\R^q\to E_b$ and $a_i(b)\in\R^q$
approximating $A_i^{-1}$ and $K_i(b,0)$ respectively within
$1/(16M)$ and $r/(8M)$. Local samples and finer partitions of
unity give these approximations. Define
\[
 B_b(x)=\zeta(b)x+(1-\zeta(b))
  \sum_i\lambda_i(b)L_i(b)\big(K_i(b,x)-a_i(b)\big).
\]
Since $\|L_i\|\le 2M$, we have
$\|D_xB_b-I\|\le 1/4$ and $|B_b(0)|\le r/4$.
For $|y|<r/2$, the map $x\mapsto x+y-B_b(x)$ is a contraction
of the closed $r$-ball into itself. Its fixed point $B_b^{-1}(y)$
is approached from zero to within $r4^{-m}$ after $m$ iterations.
The same estimates hold on the segment from $\id$ to $B$.

Use the new charts $K_i(b,B_b^{-1}(y))$. Near any chart point solve
for $z$ in
\[
 y=B_b(K_i(b,\cdot)^{-1}(z)).
\]
The right side is jointly $C^2$. In the sum all occurrences of
$K_j\circ K_i^{-1}$ are fixed transitions on small neighbourhoods.
Indices outside their closed supports can be discarded. The coefficient
of the term involving $K_i^{-1}$ alone is supported in the regular
region. There each chart is jointly regular by the fixed transition
rule. The derivative in $z$ is invertible, so the implicit function
theorem gives the required regularity, including the smooth variant.
At a boundary point apply the theorem to a local extension of the
right side across the boundary and restrict the solution back.
The original transitions persist exactly. The segment mentioned above,
traversed with end collars, supplies the concordance.
\end{proof}

\subsection{Collars and changes of an atlas on a subcomplex}

If two compact parameter spaces with atlases are joined by a mapping
cylinder, we will specify a concordance on the source between its
atlas and the pullback of the target atlas, including its bundle
identification. Use a product in a neighbourhood of the target end.
For a chart on the target, extend its domain by the entire inverse
image of the domain on a short open collar and pull back the chart
there. This gives an open domain in the quotient. Interior charts of
the cylinder are used only off the attached end. On the overlap the
fixed transition condition holds by equality of the end atlases on
the collar. No injectivity of the attaching map is necessary. For
more than one cylinder at a target use this rule on all collars.
The bundle identification on the collar is the one used in the
gluing. In a disk frame $V$ it transports a vector $x$ at $r u$ to
$V(u)V(r u)^{-1}x$ on the boundary, $|u|=1$.

For a finite polyhedral pair $(Z,D)$, an atlas on a bundle on $Z$
and a concordance of its restriction on $D$ extend to a concordance
on $Z$, with continuous parameters. Indeed, put the given data on
\[
           (Z\times\{0\})\cup(D\times I)
\]
by closed pasting. Use the strong deformation retraction of
$Z\times I$ to this subspace. Lift the retraction to bundle
isometries fixed on the subspace. To see the last step, realize
the bundle as an orthogonal summand of a trivial bundle. Subdivide
time into intervals so small that the endpoint projections differ
in norm by less than $1/2$. Between two such planes take the
orthogonal projection restricted to the first plane followed by
its polar normalization. This gives an isometry, equal to the
identity when the planes agree. Compose along the subdivision.
Pullback gives the required extension. End collars can be arranged
by a common time substitution, keeping any previously fixed
intervals on which an atlas is already stationary.

In a finite closed construction it suffices to work on germs along
the zero section. In applications to a smooth compact base we
take finite subcovers with smaller compact supports and then a
common radius. All assertions of fixed transitions refer to open
neighbourhoods in both variables. If a smaller radius is needed for
a prescribed overlap, first take a smaller product neighbourhood of
a point of the overlap, then cover the relevant compact intersections
of supports by finitely many of them. The estimates in
Lemma~\ref{smooth} allow all further choices with strict inequalities.

\subsection{Extending to the whole fibre}
On a trivial rank $q$ bundle suppose the two ends of a concordance
have level maps $y$ and $g^{-1}y$ on a common open ball of radius
$\rho$. In all charts make the substitution
\[
              R_\rho(y)=y(1+|y|^2/\rho^2)^{-1/2}.
\]
It is a diffeomorphism onto that ball with determinant
$(1+|y|^2/\rho^2)^{-(q+2)/2}$. Its equivariance under orthogonal
maps allows fixed postcomposition at the ends by $R_\rho^{-1}$.
The level sets there are connected since $\SO(q)$ is connected.
The vertical bundle is a complement to the leaf tangent bundle
and lies in every time slice, giving both the stated framing and
transversality to the slices.

\section{Finite filling of a prism boundary}
The graph pullback, staggered staircases and blank levels below
are adapted from the section \emph{Fragmentation at a spatial level}
of \cite{Shin}, especially the proof of the proposition on blank
levels and the subsequent strip argument. We use cubical
parameters with $p+1$ walls and retain a common closed fibre box
through the recursive prism fillings. For a related subdivision
in rank five see \cite[\S3]{K5H}. For the classical smooth
$(q+1)$-connectivity theorem of Mather and Thurston see
\cite[Theorem~3.3]{Flat}.

Write
\[
 h(t)=\begin{cases}e^{-1/t}&t>0,\\0&t\le0,\end{cases}\qquad
 \beta(t)=\frac{h(t)}{h(t)+h(1-t)},\qquad b(t)=\beta(3t-1).
\]
Use the time profile $b$ on each interval of a concatenation,
rescaled to that interval. Both ends then have product collars.
Let $\mathcal B$ be a closed rectangular fibre box of positive side lengths
in $\R^q$. Designate $a$ coordinates as active. The others are
passive. A passive collar of width $d$ means the part within
distance at most $d$ of either end of a passive coordinate,
including at corners. All conditions on closed sets are required
on open neighbourhoods. In particular a horizontal atlas admits
the chart $x$ locally in all variables, with no parameter-dependent
transition.

\begin{lemma}\label{elem}
Let $0\le p\le a\le q$ and let $d>0$. Suppose a jointly $C^2$ transverse
atlas on a neighbourhood of $S^p\times \mathcal B$ is horizontal in all
passive collars of width $d$. It extends over $D^{p+1}\times \mathcal B$
as a radial product of the given atlas near the boundary and
is horizontal on a core ball. It is horizontal in all passive
collars of some positive width $d'\le d$.

For a jointly $C^2$ transverse atlas on a neighbourhood of $I^p\times \mathcal B$
with the same passive conditions, assume also horizontality on
a collar of $\partial I^p$ of width $d_B>0$. There is a concordance
to the horizontal atlas, constant on a smaller positive base
boundary collar, with product time collars and horizontal in all
passive collars of some positive width $d'\le d$. In both
conclusions all charts are defined on open sets covering the
product with the full closed box, including its boundary.
Both assertions also hold with jointly $C^\infty$ input and
output charts.
\end{lemma}

\begin{proof}
For $p=0$ the chart $x$ is admissible over each point of $S^0$,
so the horizontal atlas on $D^1\times\mathcal B$ extends the given
one. The atlas over $I^0$ is already horizontal. This includes
$a=0$. We use induction on $a$. At each positive $a$ the cube
argument will use only sphere assertions with fewer active
coordinates. The sphere assertion at that $a$ then follows from
the cube argument at the same $a$.

\paragraph{From a cube to a sphere.}
Use stereographic coordinates $u$ about a pole and the opposite
coordinates $u/|u|^2$ off that pole. Collapse a neighbourhood of
the pole by
\[
                  u\longmapsto (1-t+t b(|u|))u ,
\]
using the identity outside the unit coordinate ball. The resulting
atlas is horizontal for $|u|<1/3$, thus strictly outside radius
three in the opposite coordinates. Apply the cube assertion on
$[-4,4]^p$ in those coordinates, by affine rescaling. Its outer
boundary has a horizontal collar of width at least $1/2$ before
rescaling. Shrink the output collar if necessary to lie within this
one. Extend horizontally outside the cube. Use these two
concordances on the annuli of radii $[2/3,1]$ and $[1/3,2/3]$,
time increasing inwards with the indicated end flattening.
Fill the core horizontally. Every use of these annuli means
pullback by the direction and the flattened time, so the two
seams are product seams.

\paragraph{Normal products and rounding.}
For a rectangular cell use $[-1,1]$ coordinates on each axis.
A face product of width $\omega$ means that within distance
$\omega$ of the face the atlas is the pullback of its face
restriction by setting the defining coordinates to their face
values. Impose this for all proper faces. At a corner the normal
projections commute. Suppose an atlas on each facet of an
$n$-cube has this property along subfaces, and their restrictions
agree on intersections. Choose $0<\delta\le1/8$ strictly less
than every available normalized width, for instance the minimum
of $1/8$ and half of those widths. Constants on vertices need
no width constraint. On the inner band where some $|z_i|>1-\delta$
project to the corresponding signed facet and pull back its
atlas. The two projections on an overlap give the common pullback
from the intersection by the product assumption. This defines
one atlas on the band with the stated open extensions.

Take $m=1+\lceil4n/\delta\rceil$, so
$n^{-1/(2m)}>1-\delta/4$. For
$r=(\sum_i z_i^{2m})^{1/(2m)}\ge1-\delta/3$ use the base pullback
of this band atlas along
\[
              z\longmapsto(1-\lambda(r))z+\lambda(r)z/r
\]
where $\lambda=0$ for $r\ge1-\delta/8$ and $\lambda=1$ for
$r\le1-\delta/4$, with a reversed rescaled step between.
Both $z$ and $z/r$ have the same signed maximal component
of modulus greater than $(1-\delta/3)(1-\delta/4)>1-\delta$.
The segment stays in that band. Within normalized distance
$\delta/16$ of any facet the original normal product is unchanged.
The region $r\le r_0=1-\delta/3$ is identified with a round disk
by $z\mapsto (r/r_0)z/|z|$. This is smooth away from zero,
and the inner rim has the same radial product from both sides.
At zero use the horizontal core, so no regularity of this change
of coordinates at the origin is needed. The output retains
normalized width $\delta/16$ on every outer facet. In original
units this is the corresponding side length times $\delta/32$.

\paragraph{The grid.}
For the cube assertion let $z$ denote the first active fibre
coordinate, of interval length $l_z$. Take $N=p+1$ interior wall
levels $y_j$, $0\le j<N$, spaced by $\Delta_z=l_z/(N+1)$,
also the spacing to the ends. For each base coordinate $u_i$ use
on $|z-y_j|\le\Delta_z/4$ the functions
\[
 G_i(u,z)=h_j(u_i),\qquad
 h_j(v)=L_{\rm grid}^{-1}\sum_{l=0}^{L_{\rm grid}-1}\beta\big(4(NL_{\rm grid}v-Nl-j)-1/2\big).
\]
Interpolate adjacent values with $\beta$ on the gaps and extend
constantly in $z$ outside the extreme walls. Consecutive functions
differ by at most $1/L_{\rm grid}$ because the jumps interlace. On $[0,1]$
one has $h(t)+h(1-t)\ge e^{-2}$ and $0\le h'\le4e^{-2}$, so
$0\le\beta'\le4$. Hence $\|D_xG\|\le C/L_{\rm grid}$ with
$C=8\sqrt p/\Delta_z$. Deform the base argument of each chart
$K$ by $u\mapsto(1-t)u+tG(u,z)$. Chart changes remain fixed.
The new vertical derivative factors as
\[
    D_x K\big(I+t(D_xK)^{-1}D_uK\,D_x G\big).
\]
The ratio $(D_xK)^{-1}D_uK$ is unchanged by chart transitions.
Take any upper bound $M$ for its norm on the compact input and
set $L_{\rm grid}=1+\lceil2CM\rceil$. The second factor has least singular
value greater than $1/2$. Apply the flattened time profile to the
deformation. The passive collars stay horizontal. In the base
collar of width $\min(d_B/2,1/(16NL_{\rm grid}))$ the relevant component
of $G$ is its endpoint, so the entire homotopy stays over the
old horizontal collar.

Divide every base axis into $2NL_{\rm grid}$ equal intervals. Each interval
meets the variation of at most one $h_j$, since a jump is supported
where $NL_{\rm grid}v-Nl-j$ lies in $[1/8,3/8]$. Every $h_j$ is constant
within distance $1/(16NL_{\rm grid})$ of each division point. Accordingly
at the end of the deformation the atlas is a normal product
at every grid face, also between walls. On a $k$-cell at least
$N-k$ walls have every component of $G$ locally constant along
the whole cell and in the wall collar. There the atlas is
horizontal. Designate all such indices, so the set for a face
contains that for the cell. Indeed a component normal to the
face is frozen at a division point, and the remaining intervals
are unchanged. At a vertex $G$ may still depend on $z$ between
walls but is independent of the base on a neighbourhood. The
deformed chart is then a fixed local diffeomorphism of the fibre.
This proves horizontality at the vertices for the entire box.

\paragraph{Inductive invariant for the prisms.}
Give vertices horizontal products and give all grid cells in
the outer base boundary horizontal products. Proceed by increasing
cell dimension $k\ge1$. On the boundary of a cell $e$ times $I$
use the deformed atlas on the bottom, the horizontal atlas on top
and the already constructed concordances on the sides.
The data to retain at each filled prism are as follows.
\begin{itemize}
\setlength{\itemsep}{0pt}
\item Every facet has a normal product of positive width.
\item Passive ends have horizontal collars of positive width.
\item For $k<p$ each designated wall has a horizontal collar
of positive width.
\item The designated set of a face contains that of its cell.
\item Each reduction of a width uses finitely many faces or
recursive calls with fewer active coordinates.
\end{itemize}
At this step take the minimum
$w_e$ of $\Delta_z/8$ and the inherited widths for the walls
designated on $e$. Likewise take the minimum $d_e$ of the input
passive width and the inherited passive widths, omitting unused
conditions. Both minima are positive. More explicitly, on
a side $f\times I$ every required wall belongs to the designated
set of $f$. On the bottom we have the original wall widths
and on top there is no restriction. At a corner take the
minimum over all incident boundary pieces before rounding.
For a normal product of width $u$ on an axis of length $h$
use $2u/h$ in $[-1,1]$ coordinates. Include the widths on
the bottom, top and sides in choosing $\delta$ as above.
The boundary agrees on all intersections, and rounding
preserves the indicated horizontal regions. We now fill the
rounded sphere of dimension $k$.

Use a cutoff $\psi$ of the passive coordinates equal to zero
within $d_e/4$ of any passive end and one outside all collars
of width $d_e/2$. Take the product of rescaled steps at all ends
or one in the absence of passive coordinates. We may first cap
$d_e$ by one quarter of each passive interval length. On an
annulus the following substitutions are pullbacks along
\[
             (\rho,\theta,x)\longmapsto(\theta,A_{t(\rho)}(x)),
\]
using direction $\theta$ and a flattened inward time from zero
to one. Take $t(\rho)=b(2-2\rho)$ on $1/2\le\rho\le1$.
Each $A_t$ changes only $z$. The cutoff keeps the substitution
identically fixed at passive ends, important since time is now
a base variable.

\paragraph{One wall at the top.}
For $k=p$ use any one designated wall $y_j$ and set
\[
           z\longmapsto z+t\psi(1-\eta)(y_j-z),
             \qquad \eta=w_e/(4l_z).
\]
The vertical determinant is at least $\eta>0$. At $t=1$
and $\psi=1$ the new distance to $y_j$ is at most
$\eta l_z=w_e/4<w_e$. If $\psi<1$, some unchanged passive
coordinate lies within $d_e/2$ of its end. Thus the image at
$t=1$ lies in the open region of horizontality. The substitution
on this plateau is independent of the base, so the resulting
atlas is horizontal there. Fill the rest horizontally. Throughout
the annulus the substitution is the identity on a neighbourhood
of each old passive collar of width $d_e/8$, since $d_e/8<d_e/4$.
Retain this width.

\paragraph{Two or more walls below the top.}
For $k<p$ let $y_-,y_+$ be the extreme designated levels.
Choose a smooth increasing $\chi$ identical on a neighbourhood
of $[y_-,y_+]$. On each side integrate outwards with speed
\[
   1-(1-c_0)\beta(8u/w_e-1),\qquad c_0=w_e/(8l_z),
\]
where $u$ is distance from the endpoint of that interval.
The speed is one through distance $w_e/8$ and $c_0$ beyond
$w_e/4$. Hence on either outer slab, with adjacent wall $y$,
\[
        |\chi(z)-y|\le w_e/4+c_0 l_z=3w_e/8<w_e .
\]
Use
\[
                z\longmapsto(1-t\psi)z+t\psi\chi(z).
\]
The determinant is at least $c_0$. The identity is retained
within $w_e/8$ of each designated level throughout this annulus.
As above it is also the identity within $d_e/4$ of any old
passive end. In the final plateau both outer slabs are horizontal
by the same dichotomy in $\psi$. Fill them horizontally.

On every slab $J$ between consecutive designated walls the
substitution is the identity. Treat $z$ there as passive and
use the sphere assertion for $(k,a-1)$, legitimate since
$k<p\le a$. Give it the common passive width
\[
       d_J=\min\{w_e/16,d_e/8\},
\]
omitting the second term when there are no old passive ends.
Indeed $d_J<w_e/8$ at both walls and $2d_J<\Delta_z\le |J|$.
At old passive ends $d_J<d_e/4$. These inequalities apply
simultaneously at corners. The radial boundary product of this
filling matches the final annular plateau. Write $d'_J$ for its
returned width, with $0<d'_J\le d_J$. With $J$ ranging over
these inner slabs, retain the widths
\[
 \begin{aligned}
   w'_y&=\min\bigl(w_e/16,\min_{J\ni y}d'_J\bigr)
                     &&\text{at a designated wall }y,\\
   d'_e&=\min\bigl(d_e/8,\min_J d'_J\bigr)
                     &&\text{at old passive ends, if any}.
 \end{aligned}
\]
The two sides of each dividing wall are therefore horizontal on
an open collar, including when one side is an outer slab. Equality
with a returned width is allowed by the open neighbourhood
condition of the induction. The new cores share a horizontal ball
by taking the minimum of their finitely many radii. All minima
are finite and positive at each stage, since calls on slabs
decrease $a$ and inherited widths at fixed $a$ come only from
lower-dimensional faces.

\paragraph{Gluing.}
The normalized width $\delta/16$ from rounding provides the
claimed normal products on all facets of the new prism, including
the two time ends. For two neighbouring prisms both extensions
near a shared face are pullbacks of the same lower-dimensional
atlas by setting the same normal coordinates to their face values.
Near a multiple intersection the projections commute, so they
give a single atlas on an open neighbourhood. This also keeps
a positive collar of the outer base boundary horizontal. Take
the minimum over all relevant prisms and the earlier base margin.
The bottom products agree with the time plateau of the grid
deformation. All strict margins persist slightly beyond the
closed fibre faces.

For the smooth assertion run this induction with jointly smooth
charts. Each fixed change of chart is smooth by restricting to
one fibre and inverting there. The graph substitution, including
its dependence on $z$, is smooth, and its derivative estimate
uses only first derivatives. All cutoff profiles, the integrated
speed and the rounding maps off the centre are smooth. At the
centre use the horizontal core. At every seam the two descriptions
coincide as atlases on an open product collar, so either side's
smooth product charts work across the seam. This proves the
smooth step for the prisms and then for the sphere by the two
annuli. The same finite choices of widths work at every derivative
order. This completes the induction.
\end{proof}

\begin{corollary}\label{cells}
For a rank $q$ Euclidean bundle over a finite polyhedral pair,
a prescribed atlas on the subcomplex extends across all remaining
cells of dimension at most $q+1$. Two prescribed atlases on a base
of dimension at most $q$ are concordant. One may keep a comparison
already given on a subcomplex. These statements use continuous
parameters with two continuous vertical derivatives.
They hold also with continuous vertical derivatives of all orders.
\end{corollary}

For the classical connectivity background see
\cite{Haefliger,Thurston} and \cite[Theorem~4.3]{Classifying}.
We need a recipe on a fixed fibre box and use the proof above.

\begin{proof}
Work one closed disk at a time in a frame. Over the boundary sphere,
first apply Lemma~\ref{smooth} to the pullback. Keep the resulting
concordance in a collar, retaining the original boundary by the
rule in Section~\ref{atlas}. Apply Lemma~\ref{elem} with all $q$
coordinates active to the smoothed boundary on a common smaller
box. The case of a zero-cell uses a horizontal chart. A comparison
uses the same extension on the cells of the product with the time
interval, relative to the given end collars and comparison. Place
that comparison in product form at its ends first.

For the all-orders assertion every fixed transition is smooth
by restriction to a single fibre. The closed pasting of
Section~\ref{atlas} keeps each vertical derivative continuous
on the same chart domains. Use the smooth version of
Lemma~\ref{smooth} on each boundary sphere and the smooth
assertion of Lemma~\ref{elem} on its disk. The interpolating
fibre inverses in the collar have continuous derivatives of
every vertical order by implicit differentiation. This proves
the assertion cell by cell. In particular rank four permits
all disks through dimension five, since the largest boundary
uses $p=a=4$.
\end{proof}

All later uses of this corollary are on finite pieces. In particular
the largest sphere required here has dimension $q$. The exceptional
case of dimension $q+1$ for a boundary sphere would need a further
argument and is avoided.

\section{A prescribed stabilization}\label{pair}

We need to control two constructions on the same parameter space.
All spaces in this section are compact polyhedra or compact spaces
presented by such models. We use a fixed trivialization at every
stage of a framed construction.

\begin{definition}
A pair on $B$ of rank $n$ consists of a transverse atlas $A$ in
rank $n$ on $B$ and a transverse atlas $L$ in rank $n+1$ on
$B\times I_s$. Its restrictions at $s=0,1$ are respectively
$A\oplus\eps$ and the horizontal atlas. Here $\eps$ means the
horizontal real direction. These are equalities of atlases. We
impose no time collar in $s$. In coordinates $(v,T)\in\R^n\times\R$
the constant pair has charts
\[
                        v,\qquad (v,s+T).
\]
The word constant refers to $B$.
\end{definition}

Concordance means a pair on $B\times I_r$, with collars in $r$.
Thus the restrictions at $s=0,1$ must agree with the prescribed
atlases \emph{over the entire concordance}, including the parameter
$r$. A based pair has the constant pair as its restriction to the
basepoint. A based concordance has the constant pair on the whole
basepoint interval in $r$. Pullbacks of pairs along parameter maps
and finite closed pasting of compatible pairs follow from
Section~\ref{atlas}, applied separately in the two ranks. This
applies also to pasting over a point in $B$, where compatibility
includes the entire $s$-interval for $L$.

\begin{lemma}\label{pairlaw}
The based concordance classes of pairs on $\Sigma D$ form a group,
abelian on a double reduced suspension. Pullback by a suspension
map preserves the group law. On a sphere $S^k$, $k\ge2$, a based
map of degree $a$ acts by multiplication by $a$. A based pair on
a sphere freely concordant to the constant pair is based concordant
to it.
\end{lemma}

\begin{proof}
A based homotopy gives a based concordance by pullback, using collars
in $r$. On a finite wedge, based pairs and concordances glue at the
basepoint by closed pasting, so classes on a wedge are the product
of the individual sets of classes. Use suspension pinch and reflection
for the operation and inverse. The usual based homotopies of the
interval prove the group identities, with the two coordinate
pinches on a double suspension satisfying interchange. On a sphere
the description by degree follows by pinching into oriented copies
of the sphere. A free concordance to the constant pair gives a pair
on the disk by filling the inner collar with that pair. Contract
the boundary inclusion within the disk to the chosen boundary point
by straight segments, fixing this point throughout. Pulling back gives
the based conclusion.
\end{proof}

We will once encounter a free concordance between two based pairs
whose value at the basepoint is a nonconstant loop of pairs. If
that loop extends to a disk, it is based null by the same contraction.
The concordance can then be made based. In detail let
\[
      D=(B\times\partial I_r)\cup(\{b\}\times I_r).
\]
At the basepoint interval prescribe the homotopy of the loop to
the constant loop relative to its ends. Keep the two end pairs
on $B$ unchanged. Glue this to the given concordance at the start
of the new homotopy. The retraction of
$(B\times I_r)\times I$ to its initial face together with
$D\times I$ gives the extension by pullback. Use identity maps in
the fibre and in $s$. This is an application of the homotopy
extension property for the indicated polyhedral pair. Only the
original and final boundary values in $r$ matter, so product collars
in $r$ can be restored at the end.

For the next sections fix smooth functions $\lambda,c:\R\to[0,1]$
with
\[
 \lambda(S)=
 \begin{cases}1&S\le1/3,\\0&S\ge2/3,\end{cases}
 \qquad
 c(S)=
 \begin{cases}1&S\le3/4,\\0&S\ge7/8.\end{cases}
\]
Use decreasing rescalings of the step from Lemma~\ref{elem} between
these ranges. For $S=s+T$ the gap between the supports of
$\lambda$ and $1-c$ leaves room to perform coordinate changes
before the centre is moved. Write $\e(t)=\exp(2\pi\ii t)$ and
$\mathbb T^l=(\R/\Z)^l$.

\section{Cancellation on a torus of commuting flows}\label{torus}

Fix $n\ge 2$ and $1\le l<n$. Let $Y=(Y_1,\ldots,Y_l)$ be commuting
compactly supported $C^2$ vector fields on $\R^n$. Their flows are
complete and define a joint $C^2$ action $\Phi(t)$ of $\R^l$.
Indeed compact support prevents escape, and differentiating the
pullback of one field along another gives the pullback of their
zero bracket. Invariance of each field gives commutation of the
flows by uniqueness. Write
$K=\bigcup_i\supp Y_i$. Use the spatial one-point compactification
$S^n=\R^n\cup\{\infty\}$ and set
\[
 X=(S^n\times \mathbb T^l)/(\{\infty\}\times \mathbb T^l)
   = S^n\wedge(\mathbb T^l)_+,\qquad \mathbb T^l=\R^l/\Z^l .
\]
The collapsed set is the basepoint. We will associate a pair
in the sense of Section~\ref{pair} to $Y$ on $X$. In each concordance
below we reparametrize the concordance variable to be constant near
its endpoints, leaving the parameter $s$ of the pair unchanged.

\subsection{Charts and the spatial cutoff}

Fix $p_*\in\R^n$. Choose bounded open sets $\Omega_0,\Omega_1$ with
$K\subset \Omega_0$, $\overline{\Omega}_0\subset \Omega_1$. Choose a continuous
centre $u:S^n\to\R^n$ equal to $x$ on a neighbourhood of
$\overline{\Omega}_1$ and to $p_*$ near infinity. A smooth cutoff on
$\R^n$ suffices. For the second chart use
\[
 S=s+T,\qquad U(x,S)=c(S)u(x)+(1-c(S))p_* .
\]
Here $s\in[0,1]$ is the parameter of the pair and $T$ the extra
fibre coordinate. We use $c=1$ on $S\le 3/4$, $c=0$ on $S\ge 7/8$,
$\lambda=1$ on $S\le 1/3$ and $\lambda=0$ on $S\ge 2/3$, with the
smooth steps of Section~\ref{pair}.

Over $\Omega_1$ use local real lifts $t$ of the torus coordinates and
take the following charts, with $v\in\R^n$ small.
\begin{equation}\label{torus-inner}
 A=\Phi(t)(u(x)+v),\qquad
 L=\big(\Phi(\lambda(S)t)(U(x,S)+v),S\big).
\end{equation}
Over $S^n\setminus\overline{\Omega}_0$ use
\begin{equation}\label{torus-outer}
 A=u(x)+v,\qquad L=(U(x,S)+v,S).
\end{equation}
The inner transitions for a change of lift by $k\in\Z^l$ are
the fixed diffeomorphisms
\[
 y\longmapsto\Phi(k)(y),\qquad
 (y,S)\longmapsto\big(\Phi(\lambda(S)k)(y),S\big).
\]
The fibre Jacobian of $L$ in the coordinates $(v,T)$ is block
triangular with invertible diagonal blocks.
On the seam, $x+v$ misses $K$ uniformly for $v$ small. Whenever
$\lambda(S)$ is active, $U(x,S)=x$ there. Thus the inner and outer
formulas agree on the seam. Farther out, the cutoff $u$ could take
values in $K$ again. Only \eqref{torus-outer} is used there.
Near infinity the charts are $p_*+v$ and $(p_*+v,S)$, hence the pair
descends to $X$ with the prescribed constant pair at its basepoint.
At $s=0$ the second atlas is the first with the extra horizontal
axis, and at $s=1$ it is horizontal.

Write $z(Y)$ for the based concordance class. For fixed $p_*$ it is
independent of the cutoffs. First shrink the inner regions to a common
neighbourhood of $K$, using the identity of the flows outside $K$.
Then interpolate the two centres away from that neighbourhood using
only \eqref{torus-outer}. This gives a concordance constant over the
basepoint and horizontal at $s=1$ throughout.

\begin{theorem}\label{cancel}
For $1\le l<n$, the pair \eqref{torus-inner}--\eqref{torus-outer}
on $X$ is based concordant to the constant pair. In particular
$z(Y)=0$ integrally.
\end{theorem}

We first prove the assertion with $p_*$ chosen outside a sufficiently
large cube. The last paragraph removes this restriction.

\subsection{Three operations on the pair}

\paragraph{Affine placement.}
Take an open bounded cube $Q$ containing $K$ compactly and with
$p_*\notin\overline Q$. Suppose $B(x)=b+\rho x$, $\rho>0$, sends
$\overline Q$ into $Q$. Then
\begin{equation}\label{torus-placement}
                     z(B_*Y)=z(Y).
\end{equation}
We give the concordance since a time-dependent scaling of the whole
fibre could move the atlas over the basepoint.

Set $B_a=(1-a)\id+aB$ for $0\le a\le1$. There is an ambient isotopy
$H_a$ equal to $B_a$ near $\overline Q$ and equal to the identity
near $p_*$ and outside a compact set. Indeed multiply the time-dependent
field $\dot B_a\circ B_a^{-1}$ by a smooth cutoff equal to one on a
neighbourhood of the moving closed cubes, supported away from $p_*$.
Use its flow starting at the identity. Uniqueness gives the asserted
agreement along the moving cubes and on a neighbourhood of them.

Take $\overline{\Omega}_1\subset Q$. Move both regions by $H_a$ and set
\[
 u_a=H_a\circ u\circ H_a^{-1},\qquad
 U_a(x,S)=c(S)u_a(x)+(1-c(S))p_* ,
\]
where $H_a$ fixes infinity on the spatial sphere. On $H_a \Omega_1$ use
\[
 \begin{split}
 A_a&=\Phi(t)\big(H_a^{-1}(u_a(x)+v)\big),\\
 L_a&=\big(\Phi(\lambda(S)t)\big(H_a^{-1}(U_a(x,S)+v)\big),S\big).
 \end{split}
\]
On the moving outer region use these same formulas with the flows
omitted. On the moving seam $u_a(x)=x$, and $H_a^{-1}(x+v)$ stays
outside $K$ uniformly by compactness of the closed seam times $[0,1]$.
This also checks the seam of $L_a$ since $c=1$ wherever $\lambda$
is active. The transition maps are precisely the original fixed maps
for $\Phi$, independent of $a$. Near infinity and also near $s=1$
in the second chart, the relevant centre is $p_*$ and $H_a^{-1}$ is
the identity on the required fibre neighbourhood. At $s=0$ the
charts are $(A_a,T)$ over the full parameter interval.

At $a=1$ postcompose by the fixed maps $H_1$ and $(H_1,\id)$.
This gives the charts for the conjugate action with cutoff $u_1$.
Its fields are $(H_1)_*Y=B_*Y$ since the original supports lie in $Q$.
This proves \eqref{torus-placement}.

\paragraph{Disjoint cubes.}
Suppose $Y=\sum_{\alpha=1}^h Y^{(\alpha)}$ with the support of each
family compactly inside its own cube $Q_\alpha$, the closed cubes
being disjoint.
Then
\begin{equation}\label{torus-add}
                    z(Y)=\sum_{\alpha=1}^h z(Y^{(\alpha)}).
\end{equation}
Use a separate inner region and centre map $u_\alpha$ in each cube,
with $u_\alpha=p_*$ on a neighbourhood of $\partial Q_\alpha$.
Off the cubes use the constant
centre $p_*$. This choice is allowed by the independence just proved.
The flows in each cube are those of its own family, since each flow
fixes a neighbourhood of the boundary. The pair is constant on a
neighbourhood of the region collapsed by the spatial pinch
\[
 S^n\longrightarrow\bigvee_{\alpha=1}^h S^n
\]
that keeps the cube interiors and uses oriented identifications of
the cube quotients with $S^n$. Thus it is pulled back from a pair on
the wedge after smashing the pinch with $(\mathbb T^l)_+$. Projecting to
each sphere gives degree one. The pinch is therefore based homotopic
to the iterated suspension pinch by the Hurewicz isomorphism in
degree $n$ for this wedge. Likewise each single cube extended by the
constant pair represents its corresponding summand, by the degree
one collapse. For instance identify each open cube with $\R^n$
by increasing affine rescalings to $(-1,1)$ followed in each
coordinate by $t\mapsto t/(1-|t|)$. This fixes the positive sign.
This proves \eqref{torus-add} with the group law
of Section~\ref{pair}. Only finite gluings occur here.

\paragraph{Multiplication of time.}
Let $P_N$ multiply all torus coordinates by a positive integer $N$
and leave the spatial sphere fixed. In both charts the time $Nt$
for the fields $Y_i/N$ gives exactly the time $t$ for $Y_i$.
The same is true with the factor $\lambda(S)$. Consequently
\begin{equation}\label{torus-time}
                       z(Y)=P_N^*z(Y/N).
\end{equation}

\subsection{An exact identity of $C^2$ fields}

Choose an integer $b\ge3$ and put
\[
           N=b^n,\qquad D=N^l,\qquad
           \rho=\frac{1}{2b^l}.
\]
Inside a large cube $Q$ place $D$ disjoint closed subcubes of side
ratio $\rho$, with positive distance from its boundary. Divide each
coordinate into $b^l$ equal intervals and use their middle halves.
Write $B_1,\ldots,B_D$ for the positive homotheties and translations
carrying $Q$ to the interiors of these cubes. The unused region contains
a smaller open cube $Q_0$ with closure disjoint from all $B_j\overline Q$
and contained in $Q$. By initially scaling and translating the entire
configuration we may arrange $K\subset Q_0$. Choose $p_*$ outside
$\overline Q$. If needed, use a single $Q$ large enough for these
choices for all $1\le l'\le l$. There are only finitely many grids
and each leaves room near a common corner.

For a finite word $w$ in $\{1,\ldots,D\}$ put
$B_{jw}=B_j\circ B_w$, $B_{\varnothing}=\id$. Define
\begin{equation}\label{torus-tree}
 W_i=\sum_{w} N^{-|w|}(B_w)_*Y_i .
\end{equation}
The closed cubes $B_w\overline Q_0$ are pairwise disjoint. For words
with a common prefix this follows by removing the prefix and using
either two different children or the gap between $Q_0$ and all
children. A term of depth $k$ has derivative of order $a=0,1,2$
bounded by
\[
           N^{-k}\rho^{k(1-a)}\|D^aY_i\|_\infty .
\]
At each spatial point at most one term can contribute. With the
maximum norm for the derivatives through order two the tail after
depth $k$ is therefore bounded by
\[
       (N\rho)^{-k-1}\|Y_i\|_{C^2},\qquad
       N\rho=\tfrac12 b^{n-l}>1 .
\]
This proves convergence in $C^2$. The supports of the limit fields
are contained in the compact subset
$\overline Q_0\cup\bigcup_{j=1}^D B_j\overline Q$ of $Q$.
Their brackets vanish by $C^1$ convergence, since the finite
truncations commute on each cube and have disjoint supports between
cubes. Thus we can use the actual joint flow of $W$. No convergence
of concordance classes is invoked.

Grouping the terms of \eqref{torus-tree} by first letter gives
the finite identity
\[
          W_i=Y_i+\sum_{j=1}^D(B_j)_*(W_i/N).
\]
Each entire branch has support compactly inside its own cube.
Equations \eqref{torus-placement} and \eqref{torus-add} give
\begin{equation}\label{torus-id}
             z(W)=z(Y)+N^l z(W/N).
\end{equation}

\subsection{Cancellation on each summand}

For $J\subseteq\{1,\ldots,l\}$ let
\[
 p_J:(\mathbb T^l)_+\longrightarrow\bigwedge_{j\in J} S^1_j
\]
be the projection followed by the smash quotient, using $0$ in
each $\R/\Z$ as basepoint. For $J=\varnothing$ map the torus to
the nonbasepoint of $S^0$. The iterated pinch of one suspension
followed by the suspended $p_J$, then suspended another $n-1$ times,
gives a based map
\begin{equation}\label{torus-split}
   h:\Sigma^n(\mathbb T^l)_+\longrightarrow
           \bigvee_{J\subseteq\{1,\ldots,l\}} S^{n+|J|}.
\end{equation}
Using one $0$-cell and one $1$-cell on each circle, the reduced
cellular homology of the source has one suspended product generator
for each $J$, including the empty set. Each projection detects
its corresponding generator with degree one and kills all the others
in that degree. Both spaces are simply connected since $n\ge2$,
so the homology isomorphism gives a homotopy equivalence. The map
is itself a suspension, hence respects the group law on based
concordance classes. Pullback by $h$ identifies this group with
the product of the groups on the individual spheres, by the
based gluing property of Section~\ref{atlas} and Lemma~\ref{pairlaw}.

The pinch is natural for suspended maps. Simultaneous multiplication
of all angles by $N$ acts through \eqref{torus-split} by degree
$N^{|J|}$ on precisely the $J$-sphere, for every $J$. There are no
other components since the projections $p_J$ commute with the
corresponding power maps. Also, setting the coordinates outside
$I\subseteq\{1,\ldots,l\}$ equal to zero gives the inclusion of the
summands $J\subseteq I$. Indeed all other smash projections then
vanish, and the unused pinch intervals may be shrunk to points.

Take the top component of \eqref{torus-id}. By
\eqref{torus-time} applied to $W$, its left side is already
$N^l z(W/N)_{\{1,\ldots,l\}}$. Cancelling in the abelian group gives
\[
                  z(Y)_{\{1,\ldots,l\}}=0.
\]
For each proper nonempty $I$, the restriction of the pair to the
coordinate subtorus is the pair for $(Y_i)_{i\in I}$ with the same
cutoff, since the other times are zero. Applying the top component
argument to that family with $|I|$ in place of $l$ proves
$z(Y)_I=0$. The empty component has charts $u(x)+v$ and
$(U(x,S)+v,S)$. Linearly contracting $u$ to $p_*$ in both charts
contracts this pair relative to infinity. This proves the theorem
for the chosen distant $p_*$.

Finally, any initial value of $p_*$ may be used. To compare it to
a distant $p_*'$, interpolate the spatial centres with the inner
region fixed, initially retaining $p_*$ as the contraction centre
in $U$. This gives a free concordance of pairs, still horizontal at
$s=1$ over the whole concordance. At the end change the contraction
centre to $p_*'$ by the fixed target translation
\[
       (y,S)\longmapsto
          \big(y+(1-c(S))(p_*'-p_*),S\big).
\]
It acts only where the second flow is absent. Thus the original
pair is freely concordant to the constant pair. This concordance
extends the original pair over the cone on $X$ by using a constant
collar at the cone point. The cone contracts to the chosen basepoint
in its base relative to that point, since the point inclusion is
both a cofibration and a homotopy equivalence in this finite CW
model. Pulling the extension back along this contraction on the
base gives a based concordance, with the entire $s$-interval fixed
there. This finishes the proof of Theorem~\ref{cancel}.\hfill$\square$

\begin{remark}\label{torus-effective}
For the explicit fields used below, the flow on $B_w Q_0$ in
\eqref{torus-tree} is
$B_w\circ\Phi(N^{-|w|}t)\circ B_w^{-1}$ and is the identity off
the union of these cubes. The same formula on finite truncations
extends by the identity. On bounded time sets the omitted terms in
the flow minus the identity satisfy bounds of order
$(N\rho)^{-|w|}$ through two derivatives. Indeed the spatial
derivatives of orders zero through two of $\Phi(t)-\id$ are
$O(|t|)$ near zero by the flow equation differentiated in space,
and each time derivative brings a factor $N^{-|w|}$. In the
application $\Phi$ itself is given by elementary rotations.
The auxiliary isotopy $H_a$ can be computed by Picard iteration
on short intervals, using a smooth compact cutoff with bounded
derivatives.

The maps of \eqref{torus-split}, the pinches, the coordinate
inclusions and the power maps admit compact semialgebraic models
using unit circles and polyhedral suspension coordinates. A based
homotopy inverse to $h$ and the required based homotopies can be
found by the finite graph search of Section~\ref{finite}. For
example, approximate an inverse relative to the basepoint, then
the homotopies relative to their ends and basepoint. The homotopy
equivalence above ensures termination. All equalities of classes
in the cancellation use pullbacks, finite pasting and the pinch
identities of Lemma~\ref{pairlaw}, so these choices also give
concordances of the actual pairs.
\end{remark}

\section{Nested projective atlases}\label{weight}

Put $C_m=\CP^m$, and let $L_m$ be its tautological complex line,
also considered as an oriented real plane. A complex coordinate
of a vector in $L_m$ will always be its coefficient in a unit frame.
Our goal is the following relative assertion.

\begin{theorem}\label{stabilized}
There are explicit atlases $P_m$ on $L_m\oplus\eps^{m-1}$, $m\ge1$,
with $P_m|_{C_{m-1}}=P_{m-1}\oplus\eps$ for $m\ge2$.
Each $P_m$ is invariant as an atlas under complex conjugation
of the base and of the tautological vector, with every real
axis fixed. The horizontal axis in the restriction is appended
after all preceding real axes.
For every $n\ge2$ there is an atlas $B_n$ on
$L_n\oplus\eps^{n-2}$ and a concordance
\[
           B_n|_{C_{n-1}}=P_{n-1},\qquad
           h_n:B_n\oplus\eps\simeq P_n
                   \quad\text{relative to }C_{n-1}.
\]
The real coordinates occur in their indicated order, with the
newest coordinate last. Continuous parameters with two continuous
vertical derivatives suffice. On the smooth projective spaces
the constructions can also be taken jointly $C^2$.
Relativity means equality of the restricted atlases over
$C_{n-1}\times I$. No neighbourhood of this subspace is prescribed.
\end{theorem}

\subsection{Centres and weights}
Let $w=(w_0,\ldots,w_m)\in S^{2m+1}\subset\C^{m+1}$,
$x_i=|w_i|^2$ and $w_i=\sqrt{x_i}\e(t_i)$. A phase means a local
real lift, used only when its coordinate does not vanish. Put
\[
  s_j=\frac{x_j}{x_0+\cdots+x_j}\quad(2\le j\le m).
\]
Start with the conjugate of the first component of the normalized
pair $(w_0,w_1)$. At step $j$ multiply all earlier centres by
$c(s_j)$ and append $s_j$. The resulting centre, in real coordinates
followed in our formulas by a complex coordinate, is
\[
 p(w)=(X_2^0,\ldots,X_m^0,Z^0),\qquad
 X_i^0=s_i\prod_{k>i}c(s_k),\qquad
 Z^0=\frac{\overline{w_0}}{\sqrt{x_0+x_1}}\prod_{k=2}^m c(s_k).
\]
If a denominator vanishes, a later first nonzero coordinate has
$s_j=1$. The factor $c(s_j)$ is then zero on a whole neighbourhood.
Use zero there for the discarded centres. These conventions give
smooth functions. Passing between the displayed order and the
bundle order is a single fixed coordinate permutation. In the
oriented bundle order the complex block comes first. Moving this
two-dimensional block past real axes has positive sign. In the
companion below we display $S$ last, so the same convention applies.

Write $p(w)+v=(X_2,\ldots,X_m,Z)$ with $v=(U,V)$. Let $\alpha$
be the increasing step from zero to one on $[1/4,3/4]$,
constant on either side. Use the functions
\begin{align*}
 f_0&=\alpha(|Z|^2)\prod_{k=2}^m\lambda(X_k),&
 f_1&=(1-\alpha(|Z|^2))\prod_{k=2}^m\lambda(X_k),\\
 f_i&=(1-\lambda(X_i))\prod_{k>i}\lambda(X_k)&& (2\le i\le m).
\end{align*}
Empty products are one. These functions sum to one for every
$(X,Z)$. The charts are
\begin{equation}\label{phasechart}
       K(w,v)=\left(X,Z\,\e\left(\sum_{i=0}^m t_i f_i\right)\right).
\end{equation}
All weights in this formula are evaluated \emph{after} adding the
fibre variable. An index can be omitted on an open set where its
weight is identically zero.

Here are useful closed sets in the one-point compactification
$S^n$ of the space $(X,Z)$, with $n=m+1$.
\begin{align*}
 C_1^*&=\{\infty\}\cup\{|Z|^2\ge4/5\}
             \cup\bigcup_{k=2}^m\{X_k\ge3/4\},\\
 C_i^*&=\{\infty\}\cup\{X_i\le1/4\}
             \cup\bigcup_{k>i}\{X_k\ge3/4\}\qquad(2\le i\le m).
\end{align*}
At every finite point of $C_i^*$ the corresponding $f_i$ is zero
on a neighbourhood. If $w_i=0$ with $i\ge1$, then $p(w)\in C_i^*$.
Indeed if a later $s_k\ge3/4$ choose the largest such $k$, so
$X_k^0=s_k$. Otherwise all later factors are one, whence
$X_i^0=0$ for $i\ge2$, or $|Z^0|=1$ for $i=1$. The same argument
covers a discarded initial segment. If $w_0=0$ then $Z^0=0$
and $f_0$ vanishes near the centre. Compactness gives a common
positive working radius. These checks are the reason for the
particular gaps between the cutoffs.

The transverse transformation at fixed phases is a diffeomorphism,
as it preserves all real coordinates and $|Z|^2$ and adds a
function of just these invariants to the angle. Its determinant is
one, including on the axis by continuity. Changing the unit frame
$w$ to $w\e(a)$ multiplies $Z^0$ and $V$ by $\e(-a)$.
The increments in the phases are $a$ plus locally constant integers.
The common change cancels because the weights sum to one. The
remaining transition is a fixed rotation with angle a function of
the transverse invariants. An omitted index causes no change to
this verification. Thus \eqref{phasechart} defines $P_m$ on the
line bundle with its real summands. Setting $w_m=0$ gives precisely
the asserted restriction, since $c(0)=1$ and $\lambda$ is
identically one on the new small fibre interval.

For conjugation take the conjugate unit representative, choose
the negative phase lifts and conjugate the complex fibre
coefficient. The centre has the same real coordinates and
conjugate complex coordinate. Thus $X$ and $|Z|^2$ are
unchanged, every $f_i$ is unchanged, and the output of
\eqref{phasechart} changes by the fixed map
$(X,Z')\mapsto(X,\overline{Z'})$. All other choices are covered
by the fixed transitions just checked. This proves equality of
atlases, including on the charts omitting a phase.

\subsection{The framed pair on the attaching sphere}
Keep $n=m+1$. Use $w$ itself as a frame, so that
\eqref{phasechart} is now a framed atlas on $S^{2n-1}$.
With $S=s+T$ define its companion by
\begin{equation}\label{companion}
  L_K=\left(X,Z\,\e\left(\lambda(S)\sum_{i=0}^m t_i f_i\right),S\right),
       \qquad (X,Z)=c(S)p(w)+v .
\end{equation}
Here the weights are functions of this new $(X,Z)$.
The frame $w$ is part of the sphere parameter. Only integer
changes of the lifts of the angles occur here. We do not descend
the companion through arbitrary changes of projective unit frame.
On the support of $\lambda$ the centre has not moved. On the part
where it moves, all phases have been dropped. The fixed transitions
use $\lambda(S)f_i$ and the vertical derivative is block triangular
with determinant one. At $s=0$ the atlas is $K\oplus\eps$, and at
$s=1$ it is horizontal. The pair is based at $b=(1,0,\ldots,0)$.
Indeed one uses the branch $t_0=0$ at $b$ and subtracts
$c(S)p(b)$ by a fixed transverse postcomposition.

The formula with $c(s)$ instead of $c(S)$ defines a freely
concordant pair. Linearly interpolate the two coefficients.
For sufficiently small $|T|$ all changes take place off the support
of $\lambda$, and the restrictions at $s=0,1$ are unchanged as
atlases throughout the concordance. We will need this variant on
the actual attaching disk of $C_n$. In general the variant is no
longer based. At $b$ put $v=0$ and $T=s_0-s$ for $s$ close to a
point $s_0$ where $c$ is strictly decreasing. The constant companion
chart stays fixed while $c(s)p(b)$ varies. We use $c(S)$ for
the group calculation and pass to $c(s)$ only after obtaining
a null concordance.

\subsection{Separating two occurrences of a phase}
Write $S^{2n-1}=S^1*S^{2m-1}$ using the first coordinate and the
remaining coordinates. On $(S^1_\phi\times S^1_\theta)*S^{2m-1}$
use $\phi$ in $Z^0=|Z^0|\e(-\phi)$ and $\theta$ as the coefficient
of $f_0$ in both charts. At $x_0=0$ both first angles are forgotten.
There $|Z^0|=0$ and the weight $f_0$ vanishes on a neighbourhood.
For uniformity put $R_j=\sum_{i\le j}x_i$. Wherever $|Z^0|>0$
the $R_j$ are positive for $j\ge1$ and
$R_1=\prod_{j=2}^m(1-s_j)\ge8^{1-m}$ since $c(s_j)>0$.
Hence $|Z^0|^2\le8^{m-1}x_0$ everywhere, including $m=1$.
At $x_0=1$ the remaining coordinates are forgotten and their
weights vanish on a neighbourhood. The phase in the centre is
used only through a continuous function, including at the first
collapse. Thus the formulas give a pair with continuous parameters
on the entire join, based at the identity of the first torus.

Let $D_1$ be its pullback by $(\phi,\theta)=(t_0,0)$, and $D_2$
its pullback by $(\phi,\theta)=(0,t_0)$. In the group of
Lemma~\ref{pairlaw},
\begin{equation}\label{sumaxes}
                       [(K,L_K)]=[D_1]+[D_2].
\end{equation}
In fact the diagonal loop is the sum of the two axes in the torus.
Joining with $S^{2m-1}$ gives the $2m$-fold suspension of this
identity. More precisely, passing from the join to the reduced join
collapses the union of the two basepoint cones, a contractible
subcomplex. This is a natural based homotopy equivalence. The space
of the reduced join is the suspension of the smash product. This
proves the identity of the three based homotopy classes of maps
from the sphere to the join, with the sum defined by pinch.
Pulling the one pair back by those maps gives \eqref{sumaxes}.

\subsection{The summand with constant first phase in the centre}

For $D_2$ put $a=|Z^0|$. Choose a smooth step $\eta$ equal to one
for $a^2\le1/16$ and zero for $a^2\ge1/8$. Replace the nonnegative
real centre $a$ by
\[
                     a_u=\sqrt{a^2+u\delta\,\eta(a^2)},
                  \quad 0\le u\le1,\quad 0<\delta<1/32 .
\]
In \eqref{companion} the same replacement is made before multiplication
by $c(S)$. Where $w_0=0$ the squared centre is at most $\delta$.
The other closed-set conditions persist under an increase of the
modulus. After decreasing the working radius, all omitted phases
remain admissibly omitted. This is a based concordance, since the
centre at $b$ has not changed. The new centre $a_1$ is uniformly
positive. Whenever $c(S)=1$, use the right half-plane coordinates
\[
              Z=a_1+V=R\,\e(\vartheta),\qquad
              \vartheta=\arg(Z)/(2\pi).
\]
In the first rank we can always use these coordinates.

Let $P[N]$ raise every phase of $w$ to its $N$-th power, preserving
the moduli, for an integer $N>1$. This continuous map has degree
$N^n$ by the join of the circle power maps. It fixes $b$ and
preserves the shifted centre. Take decreasing smooth steps
$\beta_0,\chi_0$ with transitions on $[.70,.72]$ and $[.73,.74]$,
respectively. In the first rank precompose on the complex fibre by
\[
             V\longmapsto R\,\e(N^{-r}\vartheta)-a_1,\qquad
                           0\le r\le1.
\]
In the second rank replace $r$ by $r\beta_0(S)$, using the identity
outside the region $c=1$. Both substitutions are common to all
charts. A common fibre ball suffices since
\[
 |R\,\e(t\vartheta)-a_1|^2
    = (R-a_1)^2+2Ra_1(1-\cos(2\pi t\vartheta))
    \le |V|^2,\qquad 0\le t\le1,\quad |\vartheta|<1/4 .
\]
They preserve the invariants of the angular weights, are
vertically invertible, and agree at $s=0$ as required for pairs.
At $s=1$ the second substitution is the identity.

At $r=1$ use a fixed local postcomposition multiplying the lifted
output angle by $N$ in the first rank and $N^{\beta_0(S)}$ in the
second. On the support of $\lambda$ this multiplier is $N$.
The resulting angle in the second chart there is
\[
                 \vartheta+\lambda(S)\sum_i Nt_i f_i .
\]
In this region the postcomposition on a nonzero complex output
$z$ is $z^N/|z|^{N-1}$, a local diffeomorphism. It is independent
of the choice of lifted angle. Where $\beta_0$ changes the rotation
is already absent, and the lift
of the angle is taken in the right half-plane. Where $c$ changes
the postcomposition is the identity. Explicitly, in the second rank
these prescriptions define one fixed local diffeomorphism on
\[
 \{S<.70,\ z\ne0\}\ \cup\
 \{\operatorname{Re}z>0\}\ \cup\ \{S>.72\}.
\]
On the middle set use the principal angle multiplied by
$N^{\beta_0(S)}$, and on the last set use the identity. They agree
on the overlaps. The last set permits $z=0$. No base parameter
occurs in this map. The resulting pair is the pullback of the
shifted pair by $P[N]$. Undo the shift on this pullback.

To use the degree calculation, we check the trace of the basepoint.
At $b=(1,0,\ldots,0)$ all $s_j$ vanish and $|Z^0|=1$.
Thus $\eta(a^2)=0$ and $a_1(b)=1$ throughout the angular
substitution. After the fixed translations by the centre,
the two charts at the basepoint are
\[
 \psi_r(v),\qquad (\psi_{r\beta_0(S)}(v),S),
 \qquad
 \psi_r(V)=|1+V|\,\e\big(N^{-r}\arg(1+V)/(2\pi)\big)-1
\]
with real coordinates unchanged in $\psi_r(v)$. Extend $\psi_r$
near zero to a compactly supported isotopy $G_r$ of $\R^n$. For
example, multiply the generating field with complex component
$-(\log N)\ii(1+V)\arg(1+V)$ by a smooth cutoff supported in the
coordinate neighbourhood and equal to one on a smaller ball. All
trajectories starting sufficiently close to zero stay where the
cutoff is one. Equivalently a cutoff depending on the modulus,
the real coordinates and the angle can be chosen to keep the flow
in this neighbourhood. Let $b_u$ be a straight segment from zero
to a point outside the support with a neighbourhood fixed by all
$G_r$. The two charts
\begin{equation}\label{loop}
     G_r(b_u+v),\qquad
     \left(G_{r\beta_0(S)}(\chi_0(S)b_u+v),S\right)
\end{equation}
give a free contraction of the trace loop. Indeed the ends $r=0,1$
agree as atlases over all $u$ by the fixed postcompositions $G_1$
and $(z,S)\mapsto(G_{\beta_0(S)}(z),S)$. Use collars to glue those
ends. At $s=0$ the second chart adds the horizontal coordinate
to the first, and at $s=1$ it is horizontal over all $r,u$.
At $u=1$ we have $\chi_0=1$ wherever $\beta_0$ is active.
The remaining shift $\chi_0(S)b_1$ is a fixed postcomposition.
Thus the pair at $u=1$ is constant over the entire circle. This
proves the disk extension of the trace loop. Section~\ref{pair}
makes the comparison based.

It follows that $(N^n-1)[D_2]=0$. Use $N=2$ and $N=2^n-1$.
The second multiplier is congruent to $-1$ modulo the first.
Consequently $[D_2]=0$ integrally.

\subsection{The summand with zero coefficient of the first weight}

For $D_1$ remove the index zero from the angular action. Multiply
the remaining $f_i$ by a common smooth compactly supported cutoff
which depends only on the real coordinates and $|Z|^2$, and equals
one on a neighbourhood of all the centres $p(w)$. Call the results
$g_i$. Each $g_i$ vanishes near $C_i^*$, including infinity.
The fields
\[
   Y_i(X,Z)=(0,\ldots,0,2\pi\ii Zg_i(X,|Z|^2)),\qquad 1\le i\le m ,
\]
commute. Their flow is multiplication of $Z$ by
$\e(\sum t_i g_i)$, keeping $X$ fixed. The inequality for
Theorem~\ref{cancel} is $m=n-1<n$.

Take the quotient $\mathcal Y$ of $S^n\times\mathbb T^m$ in which
the $i$-th angle is forgotten over $C_i^*$, with the spatial
coordinate retained. The projection factors through
$\mathcal X=(S^n\times\mathbb T^m)/(\{\infty\}\times\mathbb T^m)$.
Write $q_0:\mathcal X\to\mathcal Y$ for the resulting map.
These are compact polyhedra up to homeomorphism. For example, on
the standard sphere encode each circle by multiplying its unit
vector by the distance to the corresponding closed semialgebraic
set. The resulting compact semialgebraic image realizes exactly
the desired quotient.

The pair of the torus theorem descends to $\mathcal Y$. Choose its
inner region to contain the centres as well as all the supports.
At a given spatial point use branches for the circles retained
there. On a smaller spatial neighbourhood these circles remain
uncollapsed. The other fields vanish on a neighbourhood even after
the small fibre addition. Omit those angles altogether. These are
saturated chart domains, and transitions are fixed, including in
the companion with times $\lambda(S)t_i$. At infinity use the
prescribed exterior charts. The map
\[
     j:S^{2n-1}\longrightarrow\mathcal Y,\qquad
     j(w)=[p(w),t_1,\ldots,t_m]
\]
is continuous by the closed-set checks. Its pullback of the pair
is $D_1$. In the companion, a common exterior centre $p_*$ used
by the torus construction contributes the fixed shift $(1-c(S))p_*$
after the rotations have stopped. Removing this shift is a fixed
postcomposition.

For completeness $q_0$ has an explicit homotopy inverse.
The complement of each $C_i^*$ in $\R^n$ is convex and they contain
a common small closed ball of radius $a_*>0$ about
$p_*'=(1/2,\ldots,1/2,0)$, with complex coordinate zero.
For $0\le u\le1$ let
\[
 B_u(p)=p_*'+\frac{p-p_*'}{1-u|p-p_*'|^2/a_*^2}
\]
when the denominator is positive and put $B_u(p)=\infty$ otherwise,
also at infinity. This is continuous jointly, since the distance
to $p_*'$ never decreases and the image escapes to infinity at
the threshold. Along a ray from $p_*'$ one cannot re-enter an open
convex complement after leaving it. Thus each $C_i^*$ is preserved,
and the homotopy descends to both quotients. At $u=1$ every $C_i^*$
goes to infinity, giving a map
$R:\mathcal Y\to\mathcal X$, $[p,t]\mapsto[B_1(p),t]$.
The two homotopies give $q_0R\simeq\id$ and $Rq_0\simeq\id$.

The pullback by $q_0$ is the pair of Theorem~\ref{cancel}, hence
null. Pull back this null concordance by $Rj$ and use $j\simeq q_0Rj$.
This first gives free nullity of $D_1$, which suffices by
Lemma~\ref{pairlaw}. Equation~\eqref{sumaxes} now gives a null
concordance of the entire framed pair. The same holds freely for
the version using $c(s)$ by the earlier comparison.

\section{Returning to the given projective cell}\label{topcell}

\begin{proof}[Proof of Theorem~\ref{stabilized}]
Let $D=D^{2n}$ and use the continuous frame of the tautological
line on its characteristic disk given by the unit representative
\[
           (z,\sqrt{1-|z|^2}),\qquad z\in D\subset\C^n .
\]
On the boundary this is the Hopf frame used in \eqref{phasechart}.
In the rest of the proof $L_K$ denotes the version of
\eqref{companion} with centre coefficient $c(s)$.

The null concordance just constructed gives a pair on $D$ by using
it in an annulus and filling the core by the constant pair. This
gives an atlas $B_D$ in rank $n$ on $D$ and an atlas $M$ in rank
$n+1$ on $D\times I$ satisfying
\[
\begin{aligned}
 B_D|_{\partial D}&=K,&
 M|_{D\times\{0\}}&=B_D\oplus\eps,\\
 M|_{\partial D\times I}&=L_K,&
 M|_{D\times\{1\}}&=\text{horizontal}.
\end{aligned}
\]
Here horizontality on $D\times\{1\}$ uses the characteristic frame
above, which restricts to the frame of $L_K$ at $s=1$.
Both atlases are products in the radial variable in a collar of
$\partial D$. The first already provides the claimed $B_n$
after attachment. It remains to identify the stabilization over
the \emph{whole} disk relative to its boundary.

Write $z=rw$ for $r>0$, $|w|=1$. Pull back $M$ by the maps
\[
 (rw,a)\longmapsto (r_a(r)w,s_a(r)),\quad
 \begin{cases}
 r_a(r)=(1-a)r+a\min(\sqrt2 r,1),\\
 s_a(r)=a\min(2(1-r^2),1).
 \end{cases}
\]
At $r=0$ the first component is zero. At $r=1$ the pair of
arguments is $(w,0)$ throughout. The initial atlas is
$B_D\oplus\eps$. At $a=1$ the outer shell has the side formula
$L_K$ at $s=\min(2(1-r^2),1)$, and the inner disk is horizontal.
This agrees across $r=1/\sqrt2$ with the side formula extended
using $s=1$ on the inner disk, by closed pasting. Now let the
factor two in that expression for $s$ decrease continuously
to one. Near $r=0$ the only formula required is $(v,s+T)$,
independent of $w$, so the pullback extends continuously at
the centre in all parameters. The boundary stays fixed.
At the end $s=1-r^2$. The new complex coordinate in the
characteristic frame has phase zero, the previous normalized
unit vector is $w$, the previous centres are multiplied by $c(s)$
and the preceding weights by $\lambda(s+T)$. This is precisely
the recursion for $P_n$.

For the attachment, first make the entire comparison a radial
product near $\partial D$. Precompose the radial variable with a
function $\sigma(r)\ge r$ equal to $r$ away from the boundary and to
one near the boundary, with the change taking place inside the
product region of $B_D$. This leaves $B_D$ unchanged. The new
outer collar of the comparison is the pullback from $C_{n-1}$
by forgetting the last complex coordinate and normalizing the
initial segment. On the bundle use the identification induced
by the same normalization, leaving the coefficient in the given
frame unchanged. The atlas therefore descends over the whole
collar by the mapping cylinder rule in Section~\ref{atlas}.
This step uses the full relative condition on $\partial D\times I$.
The inequality $\sigma(r)\ge r$ ensures that the modification
never leaves the original product region of $B_D$ where it differs
from the identity. There is no assumption that $P_n$ was already
a product throughout an outer shell.
The resulting comparison ends at the radial modification of $P_n$.

We may realize the radial modification by the following smooth
projective homotopy. Write a representative as $(z,t)$ with
$z\in\C^n$, $t\in\C$. Near the lower space multiply $t$ by a
smooth function of $|t|^2/(|z|^2+|t|^2)$ which is zero close to
zero and one off a slightly larger neighbourhood. Interpolate
the multiplier from one to this function. Normalize the resulting
vector, transporting line coefficients in its unit frame.
This is smooth, equivariant under phase change, and fixed over
$C_{n-1}$. On the characteristic disk the final operation gives
a permissible $\sigma$. Use the reverse homotopy to return to
the original $P_n$.

Finally one can smooth $B_n$ by Lemma~\ref{smooth} relative to
the lower neighbourhood. At the start of the comparison insert
the reverse of its smoothing concordance with one extra real
direction. Flatten the times at the two ends of the resulting
continuous comparison to the radially modified $P_n$. It is
already smooth near its ends and over a neighbourhood of
$C_{n-1}$, where it is pulled back from the lower atlas. Apply
relative smoothing to this comparison before appending the reverse
smooth projective homotopy. All restrictions in the theorem persist.
\end{proof}

\subsection{Pontryagin tests}\label{pontryagin}
Morita \cite[pp.~257--259]{Morita} uses a codimension-two
foliation on the total space of a Kodaira fibration with nonzero
first Pontryagin number, then takes products. The second problem at the end of
his Remark~3 concerns injectivity in degree $4k$ for rank $2k$.
The tests here address this degree in class $C^2$. For the
unoriented formulation it suffices to restrict to the oriented
tests, since the Pontryagin polynomials remain independent on
$B\SO(2k)$.
For the earlier spherical method see Lawson \cite{Lawson} and
Hurder \cite[Theorem~2.2]{Rigid}. The latter gives independence
of the monomials $\prod_i p_i^{a_i}$ in the range
$\sum_i(4i-2)a_i\le q$. In particular this already covers
every pure power $p_1^j$ with $2j\le q$. The improvement in the
weight concerns the factors $p_i$ with $i\ge2$.
Here the projective tests admit the
larger range $\sum_i 2i a_i\le q$ in class $C^2$. The
integral argument in odd rank reuses the splitting method of
\cite[Theorem~1.3]{K5}, which treats all odd $q\ge3$ through
degree $4\lfloor(2q+1)/5\rfloor+3$. The range $2q+1$ below agrees
with that bound for $q=3,5,7$ and is larger from $q=9$ onward.
Our target uses $C^2$ germs.

An immediate consequence of the first part of the filling is
useful independently of the rotation problem. Write
$B\Gamma_q^{+,2}$ for the classifying space of oriented $C^2$
germs in rank $q$. We use its derivative map to $B\SO(q)$.
An atlas in a Euclidean bundle as above gives the required
Haefliger cocycle by restriction to the zero section. Its normal
bundle is identified with the given bundle by the vertical
derivatives of the charts.

\begin{corollary}\label{classes}
In each degree at most $2q$ the integral Pontryagin polynomials
admit a left inverse after pullback, as abelian groups. In
particular the rational Pontryagin subring injects in this range.
For $q=4$ the class $p_1^2-2p_2$ evaluates to one on the example
over $\CP^4$.

For odd $q$, the normal map induces a split surjection on integral
homology in degrees $j\le 2q+1$. Its cohomology pullback is
injective through the same range for every constant abelian
coefficient group.
\end{corollary}

\begin{proof}
We apply the integral tests of \cite[\S\S3--4]{K5} with
the new rank cost $2a$ for a projective factor $C_{2a}$.
Put $r=\lfloor q/2\rfloor$. For $1\le k\le r$ and each partition
$\mu$ of $k$, take the monomial symmetric polynomial $m_\mu$ in
$r$ variables, summing over the distinct permutations of the
exponents of $\mu$ padded with zeros. Write it over the integers
in the elementary symmetric polynomials and substitute $p_j$ for
the $j$-th of these. These classes $m_\mu(p)$ give an integral
basis of weight $k$ polynomials, with $p_j$ of weight $j$.

For a partition $\lambda=(\lambda_1,\ldots,\lambda_s)$ of $k$,
use the external sum of the $B_{2\lambda_i}$ on
$\prod_i C_{2\lambda_i}$, adding trivial directions to reach
rank $q$. This costs $2k\le q$ real directions before padding.
On this product $p_j$ is the $j$-th elementary symmetric polynomial
in the squared first Chern classes of the lines, padded with zeros.
This calculation is integral by taking the complexification on
the actual sum of real planes. Evaluation on the product gives
\[
             \big\langle m_\mu(p),[\textstyle\prod_i C_{2\lambda_i}]
                        \big\rangle=\delta_{\mu\lambda},
\]
where pullback by the test is understood. Indeed the only possible
top monomial uses exponent $\lambda_i$ on each squared variable,
with coefficient one when present, and
$\int_{C_{2a}}c_1(L_{2a})^{2a}=1$. Thus evaluations give the stated
left inverse. Degree zero uses a point. In rank four the bundle
$L_4\oplus\eps^2$ has $p_1=c_1(L_4)^2$ and $p_2=0$.

For odd $q=2r+1$, put $B=B\SO(q)$ and let $T_j$ denote the
torsion subgroup of $H_j(B;\Z)$. The rational cohomology ring
is $\Q[p_1,\ldots,p_r]$. Thus for $0<j\le 2q+1=4r+3$ the free
quotient $F_j=H_j(B;\Z)/T_j$ vanishes unless $j=4k$, in which
case $k\le r$ and its rank $N$ is the number of partitions of $k$.
In this case let $\phi:\Z^N\to F_j$ send the standard basis to
the images of the projective cycles, and let $\psi:F_j\to\Z^N$
evaluate the $m_\mu(p)$. Since $\psi\phi=\id$, we have
$F_j=\im\phi\oplus\ker\psi$. The kernel is torsion-free of rank
zero, hence zero. Thus the cycles give a basis modulo torsion.

We include the torsion argument of \cite[Lemma~4.1]{K5}.
The space $B$ has finite type by the oriented Grassmannian model,
and all torsion in $H^*(B;\Z)$ is killed by two, by the
presentation in \cite[Theorem~1.5]{Brown}. See also
\cite[Corollary~6.9 and the beginning of Chapter~9]{BCM}.
The integral universal coefficient theorem embeds
$\operatorname{Ext}^1_{\Z}(H_j(B;\Z),\Z)$ in $H^{j+1}(B;\Z)$.
The source is abstractly isomorphic to $T_j$ by finite generation,
so $2T_j=0$.

Let $i:BV\to B$ come from the diagonal sign group
$V\cong(\Z/2)^{q-1}$ of determinant one. In mod two cohomology
the splitting into coordinate lines gives
\[
 i^*:\mathbb F_2[w_2,\ldots,w_q]\longrightarrow
 \mathbb F_2[x_1,\ldots,x_q]/(e_1),\qquad w_a\longmapsto e_a,
\]
where $x_b$ are the coordinate characters and $e_a$ are the
elementary symmetric polynomials in them. This map is injective.
Indeed, if $P(e_2,\ldots,e_q)=e_1 f$ in the polynomial ring,
then $f$ is symmetric by cancellation of $e_1$. The symmetric
ring is polynomial on $e_1,\ldots,e_q$, so setting $e_1=0$
in that ring gives $P=0$.

Consequently $i_*$ is onto in mod two homology. For $X=B$ or
$BV$, write $\beta_X:H_{j+1}(X;\mathbb F_2)\to H_j(X;\Z)$ for
the connecting map for multiplication by two on $\Z$. Exactness
gives $\im\beta_B=T_j$. Naturality and surjectivity in degree
$j+1$ give $i_*(\im\beta_{BV})=T_j$. Both groups are killed by
two, so this surjection admits an $\mathbb F_2$-linear section.
Taking linear germs at the origin lifts $i$ to $B\Gamma_q^{+,2}$,
and hence gives a section on $T_j$ in every degree.

Lift the free coordinates by the projective cycles, subtract
their images from the given class, and lift the torsion remainder
by this section. The resulting lift is additive. In degree zero
use a point. The universal coefficient sequence now gives
injectivity for every constant coefficient group, since the
splittings in degrees $j$ and $j-1$ give injections on the Hom
and Ext terms, respectively \cite[Lemma~4.2]{K5}.
\end{proof}

In \cite[F.2.6]{List}, also \cite[Problem~15.2]{Hurder},
Vogt asks for a transversely oriented
codimension-four Haefliger structure with $p_1^2-2p_2$ rationally
nonzero. The example gives this in class $C^2$. The foliation is
defined near the zero section in the total space, with no assertion
of a foliation of $\CP^4$ itself. The vanishing results of
\cite{KFlows} concern restricted families and specified cycles.
They do not assert universal vanishing of this polynomial.
The corollary also addresses
the Pontryagin part of \cite[F.2.5]{List}
and \cite[Problem~14.5]{Hurder}. In even rank the remaining
terms with one Euler factor are handled by different tests
in Appendix~\ref{euler}. Corollary~\ref{all-classes} combines
the two calculations over the rationals and the reals.

For integral and mod $p$ coefficients, injectivity in all
degrees is classical by Bott and Heitsch \cite{BH}. See also
\cite[Theorem~5.2]{Classifying} for the integral statement
and the remark following \cite[Problem~14.7]{Hurder} for mod $p$.
Here we give explicit tests for the free part and an additive
integral homology splitting in the indicated odd-rank range.
Integral cohomology injection alone does not give the
rational evaluations used here. Nor does the corollary
establish injectivity of the full characteristic homomorphisms
of \cite[Conjecture~6.5]{Classifying}. For a related use of
characteristic numbers in the holomorphic category see
\cite[Theorem~1.5 and historical discussion]{Samuelsen}.

\section{One projective test complex}\label{test}

For the rest of the proof write
\[
           q\in\{2r+1,2r+2\},\quad r\ge1,\qquad
           G'=\SO(2r+1),\quad G=\SO(q),\quad B'=BG',\quad B=BG.
\]
Use the standard inclusion $G'\subset G$, adding a final trivial
coordinate when necessary. We will first seek a lift for the
restriction to $B'$ and then handle the extra Euler direction of
the even group. The Euler products of Appendix~\ref{euler}
are not needed in this argument.

Let $\Lambda$ be the finite poset of $r$-tuples $j$ of nonnegative
integers with $|j|=\sum_i j_i\le r$, ordered componentwise.
Inside $(\CP^\infty)^r$ form
\[
            K=\bigcup_{j\in\Lambda}\prod_{i=1}^r C_{2j_i},
        \qquad
            \xi=\bigoplus_{i=1}^r L^{(i)}\oplus\eps^{q-2r}.
\]
Here $L^{(i)}$ is the tautological line in the $i$-th factor.
At $C_0$ it is the fixed complex line spanned by the first
coordinate vector. Its two real axes are available for the other
factors. In particular we do not allocate two transverse
coordinates to every factor independently of the point in $K$.

The signed permutation group
$W=(\Z/2)^r\rtimes\mathfrak S_r$ acts on $K$ by complex conjugations
and permutations. On the first $r$ planes of $\xi$ use the same
operations, on the next real coordinate use the product of the
conjugation signs, and keep the last coordinate if present.
These maps preserve the orientation and define a group action.
The corresponding oriented $(2r+1)$-plane over the Borel space
$Z=EW\times_W K$ gives $f:Z\to B'$. Its pullback to $EW\times K$
is identified with the indicated sum of lines and a real direction.
This last identification is needed when averaging a lift.

\begin{lemma}\label{invariants}
The map $f^*$ is an isomorphism on rational cohomology through
degree $4r+1$.
\end{lemma}

\begin{proof}
Put $x_i=c_1(L^{(i)})$. Products of projective cells give a basis
of cohomology on $K$ consisting of the monomials
$\prod x_i^{a_i}$ with $\sum_i\lceil a_i/2\rceil\le r$.
Indeed all cells are even-dimensional, and the restrictions of
these monomials pair diagonally, with unit entries up to sign,
against the corresponding products of projective subspaces.
All other monomials vanish by restriction to the union of the
retained cells. Sign invariance therefore selects exactly the
monomials with even exponents, all of which survive in real
degrees at most $4r$. Taking permutation invariants gives the
symmetric polynomials in the $x_i^2$ in these degrees.
For the finite group $W$ the rational cohomology of $Z$ is this
ring of invariants by transfer, or the Serre spectral sequence.
The standard rational cohomology formula
$H^*(B';\Q)=\Q[p_1,\ldots,p_r]$ sends these generators to the
elementary symmetric polynomials in $x_i^2$. Both sides vanish
in degree $4r+1$.
\end{proof}

The passage to $Z$ will occur only after a lift has been made on
all of $K$. Lifts on individual products without control on their
intersections would not justify that passage.

\section{Compatible comparisons on the projective test complex}\label{diagrams}

Following the one-factor constructions in \cite[\S3]{K1012},
we build a single comparison for the bundle on \(K\) of
Section~\ref{test}.  Two features of the construction will matter.
A comparison on a smaller projective space uses the same named
coordinates wherever it occurs.  Also, an index with \(j_i=0\)
contributes a fixed real two-plane, available for use by the other
factors.  We make the coordinate choices over simplices of chains in
\(\Lambda\).  The unused directions over each simplex suffice
to extend every prescribed boundary condition.

Write \(T(p,d)\) for the application of Corollary~\ref{cells}
to a prescribed atlas on an \(S^p\) boundary in a trivial
rank \(d\) bundle, with \(p\le d\).  The required data may
depend continuously on the base in the sense of
Section~\ref{atlas}.

Throughout this section, an equality of atlases means equality of the
structures they define on the indicated bundle, including all parameters
of the base.  A fixed change of target charts is allowed in such an
equality.  All assertions about atlases on spaces built from discrete
classifying spaces can be read on their compact finite pieces, with the
same formulas on common pieces.  Section~\ref{finite} gives these pieces
explicitly. We equip the spaces with the weak topology from
these finite parts, using compactly generated products.
Only the underlying spaces, bundles and bundle identifications
will be needed on the infinite models.

\subsection{Synchronizing the relative comparisons}

Use the rank \(m+1\) atlas \(P_m\) of Section~\ref{weight} on
\(L_m\oplus\eps^{m-1}\) over \(C_m\).  In addition to the complex
line, use real axes in the order \(A_1,A_2,\ldots\).  On \(C_l\)
the first \(l-1\) of them belong to \(P_l\), and the rest are
horizontal.  Write \(h_m\) for the comparison of
Theorem~\ref{stabilized}, with
\[
 B_m|_{C_{m-1}}=P_{m-1},\qquad
 h_m:B_m\oplus\eps\simeq P_m
       \quad\text{relative to }C_{m-1}.
\]
In this formula \(B_m\) uses the first \(m-2\) real axes and the
stabilizing line is \(A_{m-1}\).

\begin{lemma}\label{diag-sync}
There are rank \(m\) atlases \(B'_m\) on \(L_m\oplus\eps^{m-2}\)
and comparisons \(h'_m:B'_m\oplus\eps\simeq P_m\) such that, for
\(2\le l\le m\le 2r\),
\[
 B'_m|_{C_l}=B'_l\oplus\eps^{m-l},\qquad
 h'_m|_{C_l\times I}=h'_l\oplus\eps^{m-l}.
\]
In the second equality the time parameters agree, and the axis
used by the comparison on \(C_l\) is \(A_{l-1}\).
\end{lemma}

\begin{proof}
Subdivide \(I\) once for all into successive intervals indexed by
\(2,\ldots,2r\).  Arrange that \(h'_m\) has reached its terminal
value by the end of interval \(m\).  Take \(B'_2=B_2\) and use
\(h_2\) on the first interval.

For the induction step, reverse the part of \(h'_{m-1}\) through
interval \(m-1\).  Its initial value is \(P_{m-1}\), which is the
restriction of \(B_m\).  Extend this change of \(B_m|_{C_{m-1}}\)
to a change of \(B_m\) over \(C_m\).  Indeed, the inclusion
\(C_{m-1}\subset C_m\) is a subcomplex inclusion.  Retract the
cylinder onto its bottom and the cylinder of the subcomplex, carrying
a bundle isometry equal to the identity on this union, as in
Section~\ref{atlas}.  Pull back the given atlas on the union using
this isometry.  Write \(B'_m\) for the other end.

Reverse the resulting comparison and add one horizontal axis.
Use it through interval \(m-1\), followed by \(h_m\) on interval
\(m\).  Over \(C_{m-1}\) the first part is precisely
\(h'_{m-1}\) with one more horizontal axis.  The second part is
constant there.  This proves both equalities by induction.  The
individual intervals can be given stationary end collars throughout.
\end{proof}

\subsection{A nested sequence of double mapping cylinders}

For \(m\ge2\) let \(\Delta_m\) be a copy of
\(B((S^1)^\delta)\), with flat complex line \(\lambda_m\) from the
standard character.  Start with
\[
 J_1=C_1,\qquad \ell_1=L_1,\qquad \mathcal P_1=P_1 .
\]
Given \(\ell_{m-1}\) over \(J_{m-1}\), form
\[
 U_{m-1}=\{(x,z,\gamma)\mid x\in\Delta_m,\ z\in J_{m-1},\
     \gamma:(\lambda_m)_x\xrightarrow{\ \cong\ }(\ell_{m-1})_z
                         \text{ unitary}\}.
\]
Denote the projections to \(J_{m-1}\) and \(\Delta_m\) by \(p\)
and \(v\), respectively.  Set
\begin{equation}\label{diag-cylinder}
 J_m=J_{m-1}\ \cup_p\ (U_{m-1}\times I)\ \cup_v\ \Delta_m.
\end{equation}
The line \(\ell_m\) on this space is the union of the two end
lines, identified along the cylinder by \(\gamma\).  The entire
preceding cylinder space occurs at the left end.  In particular
\(\Delta=\Delta_2\) is a fixed subspace of every \(J_m\), \(m\ge2\).

\begin{lemma}\label{diag-delta}
For every prime \(p_0\) the inclusion \(\Delta\to J_m\) is a
mod-\(p_0\) homology equivalence for all \(m\ge2\).
\end{lemma}

\begin{proof}
The isometry space models the homotopy pullback of the two line
classifications over \(BS^1\).  In particular the homotopy fibre
of \(p\) is the homotopy fibre of \(\Delta_m\to BS^1\), a model
of \(B(\R^\delta)\).  Indeed the associated principal circle bundle
over \(\Delta_m\) has the contractible cover
\(E((S^1)^\delta)\times\R\), with the discrete additive group of
\(\R\) acting by translations in the second coordinate and via
its quotient \((S^1)^\delta\) in the first.  Its positive integral
homology consists of rational vector spaces.  To see this, express
the additive group as the filtered union of its finitely generated
free abelian subgroups and take exterior powers. The fibre
therefore has the mod-\(p_0\) homology of a point. The homology
Serre spectral sequence gives a mod-\(p_0\) equivalence both for
\(\Delta_m\to BS^1\) and for \(p\), since only the degree-zero
fibre row remains and it is constant. The double mapping cylinder then shows
that the inclusion of the new end \(\Delta_m\to J_m\) is one too.
The classifying map of \(\ell_m\) to \(BS^1\) has this property
by restriction to the new end. Its restriction to the original
\(\Delta_2\) is also the discrete comparison. Two-out-of-three
for \(\Delta_2\to J_m\to BS^1\) proves the claim for the fixed
inclusion.
\end{proof}

\begin{lemma}\label{diag-j}
There are rank \(m+1\) atlases \(\mathcal P_m\) on
\(\ell_m\oplus\eps^{m-1}\) and maps \(a_m:C_m\to J_m\) with
unitary identifications \(L_m\cong a_m^*\ell_m\) satisfying
\[
 \mathcal P_m|_{J_l}=\mathcal P_l\oplus\eps^{m-l},\qquad
 a_m|_{C_l}=a_l,\qquad
 a_m^*\mathcal P_m=P_m
       \qquad(1\le l\le m).
\]
Here and below inclusions into larger spaces are understood in
restriction formulas.  The line identifications restrict in the
same way.  Over \(\Delta\) the atlas is the flat line atlas with
horizontal real axes.
\end{lemma}

\begin{proof}
We record the local form needed to iterate the construction.  In a
local unitary frame \(u_a\) write the chart as
\[
 \bigl(X,Z\,\e(f_a(z,X,|Z|^2))\bigr),\qquad
 X=X_0(z)+U,\qquad Z=Z_{0,a}(z)+V .
\]
The real centre \(X_0\) is common to the charts and \(Z_{0,a}\)
is the coefficient of a common line centre.  For
\(u_b=\e(c_{ba}(z))u_a\) the phase condition is
\begin{equation}\label{diag-phase}
 f_b-f_a-c_{ba}(z)=g_{ba}(X,|Z|^2)
\end{equation}
locally, with \(g_{ba}\) independent of \(z\).  Integer changes of
branch can be included in \(g_{ba}\).  Replacing \(u_a\) by
\(\e(d_a(z))u_a\) replaces the coefficient \(Z\) by
\(\e(-d_a(z))Z\) and \(f_a\) by \(f_a+d_a(z)\), leaving the chart
unchanged.  For \(P_1\) the centre is the orthogonal projection
of the first coordinate vector onto the line, with coefficient
\(\overline{w_0}\) in frame \(w\). Its phase is
\(t_0\alpha(|Z|^2)+t_1(1-\alpha(|Z|^2))\).
In a frame change each active \(t_i\) changes by \(c_{ba}\)
plus a locally constant integer. The two coefficients sum to one,
so the remainder in \eqref{diag-phase} is a fixed linear
combination of \(\alpha\) and \(1-\alpha\). At \(C_0\) the
standard frame gives \(Z=1+V\) and phase zero, a fixed
translation of the horizontal chart.

In the interior of \eqref{diag-cylinder} use the images under
\(\gamma\) of local parallel frames of \(\lambda_m\).  In these
frames \(c_{ba}\) is locally constant.  Write \(s\) for the
cylinder coordinate and \(T\) for the new fibre coordinate.  Use
the same two cutoffs as in Section~\ref{weight}, denoted here by
\(\lambda_0\) and \(c\).  Set
\[
 \begin{split}
 S&=s+T,\qquad X=c(s)X_0(z)+U,\qquad Z=c(s)Z_{0,a}(z)+V,\\
 f'_a&=\lambda_0(S)f_a(z,X,|Z|^2).
 \end{split}
\]
Include \(S\) as the last real output.  The factor \(\lambda_0\)
is one for \(S\le1/3\) and zero for \(S\ge2/3\).
The factor \(c\) is one for \(s\le3/4\) and zero for
\(s\ge7/8\).  Use the old phases only while they are needed.
On a sufficiently small fibre neighbourhood the phase has already
vanished where the centres change.  The new difference in
\eqref{diag-phase} is
\[
 \lambda_0(S)g_{ba}(X,|Z|^2)-(1-\lambda_0(S))c_{ba}.
\]
This is a fixed change of angular coordinate, and the fibre
derivative is invertible since the real outputs and the squared
radius are invariant under the rotation.

Here are the charts at the actual identifications.  For an old
chart domain \(D\subset J_{m-1}\) take the domain with preimages
\(D\) and \(p^{-1}(D)\times[0,\delta)\) for small \(\delta>0\).
Use the old chart in its old frame together with \(S=s+T\)
on this collar, with \(S=T\) at the left end.  In its overlap
with the interior description one has \(c=1\) and \(\lambda_0=1\),
so the change of frame cancels out of the angular chart.  At the
right end use a parallel frame on \(D'\subset\Delta_m\) and the
same frame on \(v^{-1}(D')\times(1-\delta,1]\).  Here \(c=0\)
and \(\lambda_0=0\), with \(S=1+T\) at the end.  The translation
by one there is fixed.  These are saturated open neighbourhoods
with charts descending through all identifications. In the
pulled-back old frame the left formula is exactly
\((H_z(\eta),s+T)\), where \(H_z\) is the old chart and
\(\eta\) collects all old fibre variables. Its vertical
derivatives of orders one and two are
\(\diag(DH_z,1)\) and \((D^2H_z,0)\), with zero mixed entries
in the latter. They are independent of the discarded isometry
and of the point in the discrete line base. In the parallel
frame on the right the corresponding derivatives are identity
and zero. Hence the fibre derivatives descend continuously by
the same quotient topology as the charts. The local phase condition holds
on both end neighbourhoods.  This proves the induction for the
atlases.

Take \(a_1=\id\).  In a unit representative \(w\) for \(C_m\)
put \(s=|w_m|^2\).  For \(0<s<1\) normalize \(w_m>0\), put
\(u=w_{<m}/\sqrt{1-s}\), and take \(z=a_{m-1}([u])\).  Fix a
vertex of \(\Delta_m\) with a unit frame.  Use this vertex for
\(x\), and let \(\gamma\) send its frame to the image of \(u\)
under the preceding line identification.  The image of \([w]\)
is \((x,z,\gamma,s)\).  At \(s=0\) use the old map and at
\(s=1\) use the fixed vertex.  This descends continuously by
the description of \(C_m\) as the double mapping cylinder of the
Hopf projection \(S^{2m-1}\to C_{m-1}\) and the constant map
to a point.  Preserve the complex coefficient in the frames
\(w\) and \(\gamma(u_x)\), where \(u_x\) denotes the fixed frame
at \(x\).  At \(s=0\) the common phase of the two frames cancels,
and at \(s=1\) the normalized frame tends to the last coordinate
vector.  Thus the line identification also extends with the
stated restrictions.

In these frames the last argument of \(w\) is zero.  Consequently
the formula for \(f'_a\) pulls back to precisely the recursion for
\(P_m\).  More explicitly, the centres pull back to the prescribed
centres at each step.  If a preceding phase differs from the
prescribed one by a fixed function \(g(X,|Z|^2)\), the new
difference is \(\lambda_0(S)g(X,|Z|^2)\), again a fixed
transition.  This proves the asserted atlas equality.
\end{proof}

\subsection{The object at index zero}

The point \(a_2(C_0)\) differs from the chosen vertex \(o\)
of \(\Delta_2\).  Use the cylinder segment in \(J_2\) joining
them, with \(\gamma\) specified by the standard frame at \(C_0\)
and the chosen frame at \(o\).  For \(m\ge2\) put
\[
 C'_m=C_m\cup_{C_0}[0,1],\qquad C'_0=\{1\},\qquad J_0=\{o\}.
\]
The end \(0\) of the segment is attached at \(C_0\).  Extend the
line constantly along it and extend \(a_m\) by this one segment in
\(J_2\subset J_m\), with its line identification.  Retain the
notation \(a_m\) for the extended map.  The map at index zero
takes \(1\) to \(o\).

Extend \(B'_2\) horizontally on the segment.  The required extension
of \(h'_2\) on the segment times the first time interval has three
horizontal sides and, on the fourth, the restriction of
\(\mathcal P_2\) to the chosen segment.  Its two corners on
that side agree with the horizontal charts up to fixed target
changes.  Use Section~\ref{atlas} on the boundary and \(T(1,3)\)
on this square in the prescribed frame.
For the remaining time keep the terminal atlas.  For \(m>2\)
use these same extensions with extra horizontal axes.  They agree
on \(C_0\times I\) by Lemma~\ref{diag-sync}.  We now have
\begin{equation}\label{diag-whisker}
 h'_m:B'_m\oplus\eps\simeq a_m^*\mathcal P_m
                \quad\text{over }C'_m .
\end{equation}
All restriction formulas hold on the appended segments as well.
At the common point \(1\) all the charts are horizontal throughout
the comparison.  Reparametrize each of the time intervals by one
common map, stationary near its ends, after all these extensions.
This gives simultaneous collars without changing the restriction
identities.  Collapsing the segment gives a natural map of
these pointed spaces to the original projective spaces, preserving
the lines.

\subsection{Coordinate choices on chains}

For a diagram \(X(j)\) on \(\Lambda\) use the following model of
its homotopy colimit.  Give a strict chain
\(\sigma=(j^0<\cdots<j^n)\) the piece
\begin{equation}\label{diag-chain}
                         X(j^0)\times \sigma ,
\end{equation}
where the second factor denotes its closed geometric simplex.
Omitting the first vertex uses \(X(j^0)\to X(j^1)\), and other
faces keep \(X(j^0)\) unchanged.  We use product diagrams, with a
specified type for each of the \(r\) factors.  The following table
gives the space, the atlas and the number \(c_i\) of real fibre
coordinates used by a factor at a positive index \(j_i\), with
\(m=2j_i\).
\[
 \begin{array}{c|c|c|c}
  \text{type} &\text{space}&\text{atlas}&c_i\\ \hline
  \text{projective} & C'_m & B'_m &m\\
  \text{intermediate} & J_m &\mathcal P_m&m+1\\
  \text{flat} & \Delta &\text{flat line}&2
 \end{array}
\]
At index zero use a point in every type and put \(c_i=0\).
Its maps to positive indices use \(1\) or \(o\) as just fixed.
For the flat type use identities between positive indices.
The other maps are inclusions.  The line over a zero index
is a fixed plane with its prescribed frame.  The maps include
its fixed identification with the line at the basepoint.

At most one factor will have intermediate type.  In place of
this factor we may also use \(C'_m\) with the comparison
\eqref{diag-whisker}, counting \(m+1\) directions and leaving
the entire time interval as a parameter.  In each case restriction
to a smaller positive index retains the initial segment of the
list of real axes and makes all further axes horizontal.  At
index zero the line becomes horizontal as well.

Fix a chain \(\sigma\) as in \eqref{diag-chain} and put \(j=j^0\).
Define \(I(j)=\{i\mid j_i>0\}\).  Split off the complex lines for
\(i\in I(j)\) from the rank \(q\) bundle.  The remaining fixed space
\(V_j\) is the sum of the planes for the zero indices and the
\(q-2r\) trivial axes.  Write
\[
 N_j=\dim V_j=q-2|I(j)|,\qquad
 b_j=\sum_{i\in I(j)}(c_i-2),\qquad
 d_j=N_j-b_j=q-\sum_{i\in I(j)}c_i .
\]
The \(b_j\) positions are indexed by factor and then by the
names of that factor's real axes.  Each strict step increases
\(|j|\) by at least one, so \(|j|+n\le r\).  The total of the
\(c_i\) is at most \(2|j|\) with projective and flat types and
at most \(2|j|+1\) with one intermediate type.  Thus
\begin{equation}\label{diag-room}
 d_j\ \ge\
 \begin{cases}
  2n+1 &\text{with projective and flat types only},\\
  2n   &\text{with one intermediate type}.
 \end{cases}
\end{equation}

On \(\sigma\) choose a continuous isometric embedding
\(e_\sigma(t):\R^{b_j}\to V_j\), \(t\in\sigma\), and an atlas
on its orthogonal complement \(D_\sigma\to\sigma\) of rank
\(d_j\).  The complement atlas depends only on the simplex
parameter.  In the total bundle use the product of this atlas
and the indicated factor atlases, assigning their real coordinates
by \(e_\sigma\).  More explicitly the input of an assigned real
axis with label \(a\) is \(\langle v,e_\sigma(t)a\rangle\) for
\(v\in V_j\), and the input to the complement atlas is the
orthogonal projection of \(v\) to \(D_\sigma(t)\).  All local
charts undergo the same change of fibre variables, so their
fixed transitions are retained.

We impose the following face rule.  Faces keeping the first
vertex use the choices for their own shorter chains.  On the
face \(\tau\) dropping \(j\), write \(l=j^1\).  The space
\(V_l\) is a fixed subspace of \(V_j\).  Retain just the columns
of \(e_\tau\) whose labels occur at \(j\).  The complement
on this face is the orthogonal sum of
\begin{enumerate}
\item the complement \(D_\tau\) with its given atlas,
\item the excess columns of \(e_\tau\) with the horizontal
atlas in these very frames, and
\item the fixed planes for \(j_i=0<l_i\) with their fixed
horizontal coordinates.
\end{enumerate}
The columns in the second item can vary over \(\tau\).  Keeping
their frames specifies their atlas on the whole face.

\begin{lemma}\label{diag-labels}
The rule gives identical restrictions as atlases on every iterated
face, including at a vertex with zero-dimensional complement.
\end{lemma}
\begin{proof}
Write the ordered column labels as
\[
 \mathcal L(j)=\bigcup_{i\in I(j)}
       \{i\}\times\{1,\ldots,c_i(j_i)-2\},
\]
where $c_i(j_i)$ is the indicated cost for the fixed type at $i$.
If $j\le l\le k$ then these sets are nested. The columns of the
face beginning at $k$ restricted first to $l$ and then to $j$
are exactly those in $\mathcal L(j)$, in their original frames.
The discarded sets at the two steps partition
$\mathcal L(k)\setminus\mathcal L(j)$. The planes in
$V_j\ominus V_k$ likewise split as those in $V_j\ominus V_l$
and $V_l\ominus V_k$, in their fixed frames. Both paths give
exactly these horizontal factors and the original complement
atlas. Faces keeping the first vertex merely restrict the
parameter. This proves consistency for pairs of faces and hence
for all iterated faces.

Orient $V_j$ by its ordered fixed planes and remaining axes, and
orient $D_\sigma$ by placing the ordered assigned columns before
it in $V_j$. By \eqref{diag-room} only vertices can have $d_j=0$.
There choose the full assignment with positive orientation.
All regroupings are fixed permutations of the output blocks,
corrected if necessary by a fixed reflection of an output in
positive dimension to use oriented charts. They are fixed
changes of transverse coordinates, so the atlases agree.
\end{proof}

\begin{lemma}\label{diag-choice}
The choices exist on all chains with the face rule just stated.
The resulting product atlases agree on all faces of
\eqref{diag-chain}.  With projective and flat types only, any two
systems of such choices give concordant product atlases.
\end{lemma}

\begin{proof}
At a vertex choose any admissible embedding and the horizontal
atlas on its complement.  Proceed by dimension.  For \(b_j>0\)
the embedding space is \(V_{b_j}(\R^{N_j})\), which is
\((d_j-1)\)-connected by the successive sphere fibrations of
Stiefel manifolds.  For \(b_j=0\) it is a point.  On an
\(n\)-simplex with \(n\ge1\) the boundary embedding therefore
extends by \eqref{diag-room}.  Trivialize its complement over
the closed simplex.  The face rule has specified an atlas on its
boundary, independently of the parameter in \(X(j)\).
Use the gluing and smoothing of Section~\ref{atlas} and apply
\(T(n-1,d_j)\), since \(d_j\ge2n\ge2\).  This fills the
complement.  The restriction formulas of the factors and the
face rule give precisely the same atlas on each identified face.
On finite pieces the inclusions within any one diagram are
closed embeddings.  The pieces \eqref{diag-chain} thus glue by
the finite gluing result in Section~\ref{atlas}.

For two systems without intermediate type, extend in order of
increasing chain dimension $n$, relative to the given systems
on $\sigma\times\{0,1\}$. Each proper face of $\sigma$ times
$I$ already has its comparison. On a side dropping the first
vertex, use the same restriction of ordered columns at each
time, including the horizontal factors with their moving frames.
Lemma~\ref{diag-labels} gives agreement on intersections.
The column identities hold as families, so the regroupings
use the same fixed changes of outputs throughout the interval.

The boundary of $\sigma\times I$ is $S^n$. Now $d_j\ge2n+1$,
so the embedding space is at least $n$-connected. Extend the
embedding over the prism and trivialize its complement there.
For $n\ge1$ we have $d_j\ge3$, so $T(n,d_j)$ fills the
complement relative to the assembled boundary. When
$n=0$ the embedding space is connected and a continuous
trivialization of the complement over the interval gives the
horizontal atlas.  Its restrictions at the two points agree with
the given ones up to fixed target changes.  No filling assertion
in rank one is used.  This proves the concordance claim.
\end{proof}

\subsection{The comparison diagrams}

Let \(K_s\), for \(0\le s\le r\), denote the model
\eqref{diag-chain} in which the first \(s\) factors are flat and
the others projective.  For \(1\le s\le r\) let \(M_s\) have
factor \(s\) intermediate, with earlier factors flat and later
ones projective.  There are natural maps with the specified
bundle isometries
\begin{equation}\label{diag-span}
                  K_{s-1}\xrightarrow{u_s} M_s
                                \xleftarrow{v_s} K_s .
\end{equation}
The maps on factor \(s\) are \(a_m\) and \(\Delta\subset J_m\)
at positive indices, and the map of points at index zero.
Section~\ref{test} supplies the bundle on \(K\).  Denote by
\(\kappa:K_0\to K\) the projection that collapses the appended
segments and forgets the chain parameter.  Similarly, write
\(\omega:K_r\to\Delta^r\) for the projection that inserts \(o\)
at every zero index.  Here \(\Delta^r\) denotes the product
of \(r\) copies of the fixed discrete classifying space.

\begin{proposition}\label{diag-result}
The map \(\kappa\) is a homotopy equivalence with the prescribed
bundle identification.  Each \(v_s\) is a mod-\(p\) homology
equivalence for every prime \(p\).  The atlases on the displayed
spaces can be chosen so that the one on \(K_r\) is the pullback
by \(\omega\) of the flat product, and each arrow of
\eqref{diag-span} has a concordance from its source atlas to the
pullback of its target atlas.  These concordances give atlases
on the mapping cylinders with the prescribed ends.
\end{proposition}

\begin{proof}
Collapsing the appended segments is a natural objectwise homotopy
equivalence, hence gives an equivalence on homotopy colimits.
For the resulting diagram of projective products, intersections
are indexed by coordinatewise minima.  Adding the objects in a
linear extension of the partial order attaches each product along
the union of its smaller products.  This is a subcomplex of the
product cell structure.  In the homotopy colimit the corresponding
attachment is a homotopy pushout, as is seen by coning the chains
of smaller indices at the new terminal index.  The subcomplex
inclusion makes the ordinary pushout a homotopy pushout as well.
Induction gives the claimed equivalence with the union \(K\).
The bundle identifications follow from the line identifications
on each object.

Lemma~\ref{diag-delta} and the K\"unneth formula give the
homology assertion about \(v_s\) on each object.  Filter
\eqref{diag-chain} by chain length.  The relative layer in
dimension \(n\) is a wedge of \(n\)-fold suspensions of
\(X(j^0)_+\), one per chain, with a disjoint basepoint added
to \(X(j^0)\).  The filtration is finite.  This proves the
assertion for \(v_s\).

Fix a system of choices on each \(K_s\) and on each \(M_s\)
by Lemma~\ref{diag-choice}.  For \(K_r\) one may take the flat
pullback itself, using the fixed horizontal frames on all remaining
axes.  Use just one system on \(M_s\) for both of its incoming
arrows.  After precomposing with \(u_s\), insert the comparison
\eqref{diag-whisker} on factor \(s\) in the very positions used
on \(M_s\), leaving the complement unchanged.  Its entire time
interval obeys the face rule by Lemma~\ref{diag-sync} and the
appended segments.  At its initial end move the last assigned
axis of that factor to the complement with the horizontal
atlas in its assigned frame.  This is a valid system for \(K_{s-1}\).
Indeed if \(l_s>j_s>0\), the last axis at \(l_s\) differs from
the last axis at \(j_s\), but either order of restriction and
reassignment retains just the first \(2j_s-2\) real axes of
factor \(s\).  Every excess axis receives the same horizontal
coordinate in its named frame.  At \(j_s=0\) the whole
comparison over the basepoint is horizontal.

After precomposing with \(v_s\), the same system on \(M_s\)
gives the flat line and horizontal added axes for factor \(s\).
Move all of these added axes to the complement in their assigned
frames.  The same restriction argument gives a system for \(K_s\).
Use the concordance part of Lemma~\ref{diag-choice} on the
two outer spaces to match their previously fixed choices.
Thus no comparison of two intermediate systems is required,
even at a vertex where \(d_j=0\).

Finally reparametrize each resulting concordance by one function
of time, constant near both ends.  On an end collar use the
charts of the end space pulled back by the attaching map with
its specified bundle isometry.  All preimages of any one end
chart use this same chart.  This gives saturated chart domains
at the identification even if \(u_s\) fails to be injective.
When two cylinders meet one space, use its charts on both
collars.  This proves the mapping cylinder assertion.
\end{proof}

\section{The auxiliary bundle and the completed comparisons}\label{comparison}

\subsection{A space carrying the comparisons}

Let $Y=B(G^\delta)$, for the group $G$ given the discrete topology,
with its tautological flat bundle. Use separate copies of the spaces
$K_s,M_s$ of Proposition~\ref{diag-result} and $Y$, and attach the
mapping cylinders of the arrows in \eqref{diag-span}, with their
bundle isometries. Also attach the cylinder of the composite
\[
           K_r\xrightarrow{\omega}\Delta^r\longrightarrow Y,
\]
where the second map comes from the ordered block rotation torus
with the remaining coordinates fixed. Denote the union by $V$.
The given isometries produce an oriented Euclidean bundle over $V$.
On finite parts the concordances of Proposition~\ref{diag-result}
and the flat comparison on the final cylinder give actual atlases.
In particular the homotopies used here are built into the parameter
space. We take the weak topology from the finite parts of
Section~\ref{finite} as the definition throughout.

Write $S(X)=|\Sing X|$ and $e_X:S(X)\to X$ for evaluation.
Pass to $\bar V=S(V)$ with its bundle pulled back by $e_V$. Set
\[
 C(q)=\widetilde{\Gr}_q(\R^{2q+2})^{(q+1)},\qquad
 E=\bar V\ \cup\big(\bar V^{(q)}\times I\big)\cup C(q).
\]
Fix a finite semialgebraic triangulation of the oriented
Grassmannian over the real algebraic numbers. The argument
works for any such choice, so for $q=3,4$ the triangulation
may be adapted to Section~\ref{examples}. Attach the bottom of the
cylinder by inclusion and its top by a map to $C(q)$ together with
an oriented isometry to the tautological bundle. We justify this
choice and the connectivity needed below.

The full frame space over the Grassmannian is the Stiefel manifold
of ordered orthonormal $q$-frames in $\R^{2q+2}$, which is
$(q+1)$-connected by successively forgetting vectors. The frame
space $W(q)$ over $C(q)$ is at least $q$-connected. In fact cells
of the base omitted by the skeleton have dimension at least $q+2$.
Over each such disk the frame space is a product with $G$, so
the relative cells upstairs also have dimension at least $q+2$.
A map to $C(q)$ with the indicated isometry can therefore be made
over a complex of dimension $q$ by extending over one cell at a
time in a frame. The same argument gives uniqueness up to a
homotopy with isometries, since comparison prisms have dimension at
most $q+1$. The argument uses only the bundle over each closed cell
and applies to CW models with noninjective attaching maps.

Write $\nu:E\to B$ for the bundle classifying map, with frame
space $F$ as a model for its homotopy fibre. The part formed by
$C(q)$ and the cylinder retracts with its bundle to $C(q)$.
The remaining cells from $\bar V$ have dimension at least $q+1$
and again the same lower bound holds for relative cells in the
frame space. Thus $F$ is $q$-connected. Since $B$ is simply
connected, so is $E$. Attaching maps here need not be cellular on
the target triangulation. One can use the relative disk attachments
directly or replace the maps by cellular approximations, which do
not change the homotopy type with its bundle.

\subsection{Compatibility on the discrete torus}

In the homotopy arguments below apply $S$ to the entire source
diagram, including $Y$, $X_p$ below, discrete tori, $K_s$ and $M_s$.
We suppress $S$ on these sources. In particular a map $a:X\to V$
now gives $S(X)\xrightarrow{S(a)}\bar V\hookrightarrow E$.
The bundle is the pullback along $a e_X=e_V S(a)$, with the
given identifications pulled back as well. A homotopy with domain
$X\times I$ gives one on $S(X)\times I$ by the natural map to
$S(X\times I)$ using the identity singular simplex of $I$
and the product formula for realization in compactly generated
spaces. This respects both endpoints. Evaluations are weak
equivalences, so homology comparisons are unchanged.

For a prime $p$ use the Bousfield--Kan completion \cite{BK} with unit
$\eta_{U,p}:U\to U^\wedge_p$. When $U$ is simply connected these
targets are local for mod $p$ homology equivalences, and the units
are mod $p$ homology equivalences
\cite[Theorems~11.1.1(ii) and 11.1.2(ii)]{MP}. The former
gives a bijection on homotopy classes for every mod $p$
equivalence. We justify the mapping space version below.
No finite type restriction is needed.
Mapping spaces below are derived mapping spaces, so this locality
also applies when the source has nontrivial fundamental group.

For clarity, we verify the extension property directly using
the exact sequence in Theorem~11.1.2 of \cite{MP}. Put
$C=\Z[1/p]/\Z$. For $i\ge2$ the group $\pi_i(U^\wedge_p)$
is an extension of $\operatorname{Hom}(C,\pi_{i-1}U)$ by
$\operatorname{Ext}^1(C,\pi_i U)$, and the target is simply
connected. If $D'$ is an abelian group on which multiplication
by $p$ is invertible, then
\[
 \operatorname{Ext}^a\big(D',\operatorname{Ext}^b(C,M)\big)=0
 \qquad(0\le a,b\le1)
\]
over $\Z$, with $\operatorname{Ext}^0=\operatorname{Hom}$.
Indeed tensor length-one free resolutions of $D'$ and $C$.
The total complex is acyclic since both tensor and Tor vanish
(use $\Z\hookrightarrow\Z[1/p]$). It is split exact as a
bounded acyclic complex of free groups. Applying
$\operatorname{Hom}(-,M)$ gives a double complex with zero total
cohomology. Its second page consists of the groups displayed
above and there are no higher differentials. Consequently both
Hom and Ext out of $D'$ into each completed homotopy group vanish.

Now replace a mod $p$
equivalence by a cofibration $X\hookrightarrow Y_1$ of CW models
using its mapping cylinder. For all $k\ge0$ the inclusion
\[
 (X\times D^k)\cup(Y_1\times S^{k-1})\longrightarrow Y_1\times D^k
\]
is a mod $p$ equivalence by relative K\"unneth, with empty
$S^{-1}$. The relative integral homology groups of this pair
are uniquely $p$-divisible by the coefficient sequence. By the
preceding calculation and the universal coefficient theorem all
relative cohomology groups with coefficients in
$\pi_i(U^\wedge_p)$ vanish. Ordinary cellular obstruction theory
thus extends any map on the displayed subcomplex to $U^\wedge_p$.
The coefficients are constant because the target is simply
connected. The successive extensions, with changes on the last
skeleton relative to the preceding one, stabilize on each skeleton
and give a map by the weak topology. This solves the disk lifting problems
for restriction of mapping spaces, hence gives the required
weak equivalence. In particular one may take homotopy fibres of
the two comparison maps of mapping spaces at compatible base maps.

\begin{lemma}\label{toruscompat}
For each $p$ there is a section of $\nu^\wedge_p$ up to homotopy
whose restriction along the discrete coordinate torus agrees with
the given lift through $Y$ after completion, as a lift over
$B^\wedge_p$.
\end{lemma}

\begin{proof}
We recall the torus comparison of \cite[\S3]{K1012},
giving the argument here with its required compatibility
with the base homotopies. The construction of
\cite[Lemma~2.1]{Kuosa} gives a space $X_p$
with a map to $B(G^\delta)$ whose composite with the discrete
comparison to $BG$ is a mod $p$ homology equivalence. More
specifically it uses the $p$-stubborn orbit category of $G$
in the decomposition of \cite[\S1]{JMO92}, stated in
\cite[Theorem~2.2]{JMOsurvey} and recalled in mod $p$ form
in \cite[pp.~8--9 of the author manuscript]{JMO}. The precise
input, for a compact connected Lie group, is the mod $p$ homology
equivalence
\[
   \hocolim_{G/P\in\mathcal R_p(G)} EG\times_G(G/P)
          \longrightarrow BG .
\]
Indeed the $p$-local cohomology isomorphism of the survey gives
the mod $p$ cohomology isomorphism by the coefficient sequence,
and hence the homology isomorphism by duality over the field.
Here the objects have $P$ an extension of a finite $p$-group by
a torus, with $N_G(P)/P$ finite and having no nontrivial normal
$p$-subgroup. The arrows are all $G$-maps.
The category has a finite skeleton and finite morphism sets
\cite[Proposition~1.5]{JMO92}, also stated immediately after
\cite[Definition~2.1]{JMOsurvey}. In particular we may use the same
ordinary index category after giving the cosets the discrete
topology. At an object $G/P$ the
discrete diagram has value
\[
             E(G^\delta)\times_{G^\delta}(G/P)^\delta .
\]
The homotopy colimit is $X_p$, projecting to $Y$. The comparison
to the topological diagram is induced by the functorial maps of
the universal spaces and the identity on the underlying cosets.
Transitivity identifies this map at the given object with
$B(P^\delta)\to BP$, by taking the stabilizer at the identity
coset in both universal spaces. To see the mod $p$ homology
equivalence for a possibly disconnected $p$-toral group $P$,
put $\pi=P/P_0$ with $P_0$ the identity component. This case is
covered directly by \cite[Lemma~3]{Milnor} since $P_0$ is a torus.
We give the reduction to make the coefficient action explicit. Compare
the classifying space fibrations of the discrete and topological
group extensions over the same $B\pi$. On the fibres,
$B(P_0^\delta)\to BP_0$ is a mod $p$ homology equivalence by
\cite[Lemma~3]{Milnor} for the torus $P_0$. Naturality under
conjugation identifies the $\pi$-actions. Thus the homology
Serre spectral sequences agree from the second page, with the
corresponding local coefficients, proving the assertion for
$B(P^\delta)\to BP$. The objectwise homology equivalences
pass to the homotopy colimit
by the skeletal filtration of the simplicial replacement.
All projections to $B$ commute with this comparison.

A maximal torus $T_{\max}$ containing the specified coordinate
torus occurs inside one such $P$. Indeed write
$W_T=N_G(T_{\max})/T_{\max}$ and take $P$ to be the full
inverse image of a Sylow $p$-subgroup $\Sigma_P\subset W_T$.
Its identity component is $T_{\max}$, so every element
normalizing $P$ normalizes $T_{\max}$. Thus
$N_G(P)/P\cong N_{W_T}(\Sigma_P)/\Sigma_P$. Its order is prime
to $p$ by the Sylow condition. This verifies the defining
$p$-stubborn condition. The discrete diagram at this object
is a model of $B(P^\delta)$, and the inclusion of the discrete
coordinate torus factors through it compatibly with the bundle.
Indeed the two maps from the classifying space of this discrete
torus to $Y$ use the same homomorphism to $G^\delta$. On free
universal spaces the two equivariant maps are equivariantly
homotopic by cell extension into the contractible target. Passing
to associated bundles gives this homotopy with the prescribed
end isometries. For the colour model of Section~\ref{finite}
choose representatives using disjoint reserved sets of colours
with the prescribed labels and interpolate the two sets of join
weights.

Let $h:X_p\to E$ be the lift through $Y$ and
$j_p=\eta_{B,p}\nu h$. Choosing CW replacements naturally
has no effect on these maps with their comparison homotopies.
The map $j_p$ is a mod $p$ equivalence. Precomposition by $j_p$
gives equivalences on mapping spaces into $E^\wedge_p$ and into
$B^\wedge_p$. Taking the homotopy fibres at the identity on
$B^\wedge_p$ and at $j_p$ respectively gives an equivalence
on spaces of lifts. The point on $X_p$ given by
$\eta_{E,p}h$ with its naturality homotopy thus yields a section
together with a comparison over $B^\wedge_p$. Restriction to
the object just specified and then to the coordinate torus
proves the lemma. This argument retains the homotopy on the
base as part of the lift.
\end{proof}

\subsection{A single lift on $K$}

For a map $b:X\to B$, write
\[
 \mathrm{Lift}_p(X,b)=\hofib_{\eta_{B,p}b}
   \big(\mathrm{Map}(X,E^\wedge_p)\longrightarrow
                        \mathrm{Map}(X,B^\wedge_p)\big).
\]
Call an $E$-lift of $b$ compatible if its image by the unit and
the lift given by the chosen section represent the same component
of this space. Both points include their paths in the base.

\begin{lemma}\label{transport}
Compatibility pulls back along arbitrary maps and is preserved by
transport through a homotopy of $b$ together with its lift. It is
also detected by pullback along any mod $p$ homology equivalence.
\end{lemma}
\begin{proof}
Precomposition pulls back the points and their paths. Over an
interval of base maps take the pullback of the mapping path
fibration of the displayed map. Each end fibre includes by a
homotopy equivalence. The two lifted paths therefore preserve
equality of components. For the last assertion, precomposition
is a weak equivalence on both mapping spaces by locality.
It induces a weak equivalence of the indicated homotopy fibres.
\end{proof}

We verify compatibility for every prime using Lemma~\ref{transport}.
It holds on $K_r$ by Lemma~\ref{toruscompat} and the final
cylinder. Suppose it holds on $K_s$. The lift on $M_s$ pulled
back by $v_s$ is compatible by the cylinder of $v_s$. Since $v_s$
is a mod $p$ equivalence, the same mapping-space argument as in
the lemma gives compatibility on $M_s$ itself. Pulling back by
$u_s$ and using its cylinder gives compatibility on $K_{s-1}$.
These comparisons are made over the identified bundles, using
the isometries along the corresponding cylinders. Induction and
the equivalence to $K$ give compatibility on $K$ for a lift of the
classifying map of $\xi$. More explicitly, restore the notation
$S(K_0)$ and precompose its lift with a homotopy inverse to
$\kappa e_{K_0}:S(K_0)\to K$. This weak equivalence is between
CW complexes. Transport along the resulting homotopy on $K$
identifies the base map with the specified classifying map.

Let $\widehat U=\prod_p U^\wedge_p$, let $\eta_U$ be the product
of the units and let $\widehat s$ denote the product of the
sections with the chosen homotopies. Form homotopy pullbacks
\[
 \mathcal D_0=B\times^h_{\widehat B}\widehat E,\qquad
 \mathcal D=E\times^h_{\mathcal D_0}B .
\]
The map $E\to \mathcal D_0$ uses $\nu,\eta_E$ and the naturality
homotopy. The map $B\to \mathcal D_0$ is the section determined by
$\widehat s\eta_B$. The compatibility just proved gives one
$\mathcal D$-lift of $K\to B'\to B$. This is a lift on the entire
union, not merely a list of lifts of its top-dimensional products.

Here is a proof of the arithmetic fibre assertion of
\cite[Lemmas~3.1--3.2]{Kuosa} in the form needed here.

\begin{lemma}\label{arith}
The fibre $A$ of $\mathcal D\to B$ is $(q-1)$-connected and rational.
It admits a $G$-equivariant map to $F$ in principal bundle models.
\end{lemma}
\begin{proof}
The map $\nu$ induces isomorphisms on $\pi_i$ for $i\le q$.
So does $\widehat\nu$, by the natural short exact sequence in
\cite[Theorem~11.1.2]{MP}, whose outer terms in degree $i$
depend functorially on $\pi_i$ and $\pi_{i-1}$, respectively.
The completed map also has a section up to homotopy. Its fibre is
therefore $q$-connected, using surjectivity in degree $q+1$.
This is also the fibre of $\mathcal D_0\to B$. Consequently $\mathcal D_0$ is
simply connected, and $E\to \mathcal D_0$ induces isomorphisms through
degree $q$. Its homotopy fibre at the section point models $A$
by the second pullback. This proves the connectivity assertion.

For any prime $p$, both product units $\eta_E,\eta_B$ are mod $p$
homology equivalences. Indeed the product is the completion at
the set of all primes \cite[Corollary~11.1.3]{MP}, whose unit is
a homology equivalence at each of those primes.

Here is also a direct check for spaces of arbitrary type.
Let $U=E$ or $B$ and $Z=\prod_{\ell\ne p} U^\wedge_\ell$.
Multiplication by $p$ is invertible on every homotopy group of
$Z$. Indeed it is an automorphism of $\Z[1/\ell]/\Z$ for each
$\ell\ne p$, so the assertion follows on both terms of the
Hom and Ext sequence and then on the product. Thus the $p$-th
power map of the connected loop space $\Omega Z$ is a weak
equivalence. In the first positive degree of nonzero mod $p$
homology of this loop space every class would be primitive by
K\"unneth. The power map would act there by $p$, a contradiction.
Hence $\Omega Z$ is mod $p$ acyclic, and so is $Z$ by the path
fibration since $Z$ is simply connected. Projection of the
product completion to its $p$ factor is therefore a mod $p$
equivalence. Composing with the product unit recovers the
single-prime unit, as required.

Compare
$\mathcal D_0\to B$ with $\widehat E\to\widehat B$ over $\eta_B$.
The fibres agree and the bases are simply connected. The homology
Serre spectral sequences over $\mathbb F_p$ give a mod $p$
equivalence $\mathcal D_0\to\widehat E$. Its composite with $E\to \mathcal D_0$
is $\eta_E$, so $E\to \mathcal D_0$ is itself a mod $p$ equivalence.

Use the homology spectral sequence for
$A\to E\to\mathcal D_0$ with $\mathbb F_p$ coefficients.
Suppose $j>0$ were least with $H_j(A;\mathbb F_p)\ne0$.
Rows $1,\ldots,j-1$ vanish, and $E^2_{0,j}=H_j(A;\mathbb F_p)$
since the base is simply connected. The only possible
differential into this term starts on the base row. Such a
differential must vanish because the edge map onto base
homology is surjective. Thus $E^\infty_{0,j}\ne0$ gives a
nonzero filtration subgroup in the kernel of that edge map
in degree $j$, contradicting injectivity. Hence the reduced
mod $p$ homology of
$A$ vanishes for every prime. The coefficient exact sequences give
bijectivity of multiplication by each prime on every positive
integral homology group. A simply connected space with this
property is rational, since its rationalization is then an integral
homology equivalence and hence a weak equivalence.

In these models the total spaces of the respective pulled-back
universal principal bundles are $A$ and $F$. The orbit of a frame
in $A$ maps to the orbit in $F$. Concretely, take a CW replacement
of $\mathcal D$ with its projection to $E$ and use the composite to $B$ as
its classifying map. A homotopy between any two chosen classifying
maps gives an isomorphism of their pullback principal bundles.
Thus we may use the pullback of the actual frame bundle on $E$
along this projection. Its projection to $F$ is strictly
equivariant.
\end{proof}

\section{Averaging and the full frame orbit}\label{orbit}

\subsection{An affine target in the required range}
Use the simplicial group $G_\bullet=\Sing G$ acting on the right
on $A_\bullet=\Sing A$. Form the affine part of the free simplicial
rational vector space
\[
  \mathcal L_\bullet=
    \left\{\sum_j c_j[\sigma_j]\in\Q[A_\bullet]\ \middle|\
                                    \sum_j c_j=1\right\},
       \qquad \iota(\sigma)=[\sigma].
\]
The sums are finite in each degree. The action extends by linearity
and $\iota$ is equivariant. Choosing a vertex identifies this affine
space with the augmentation kernel as a simplicial set. We use
this identification only to compute homotopy groups. In particular
the target is Kan. The normalized chain complex gives
\[
          \pi_i\mathcal L_\bullet=\widetilde H_i(A;\Q)
                    \quad(i>0),
\]
and $\iota$ induces the rational Hurewicz map. Indeed a simplex
representing a homotopy class by having all faces at the basepoint
is sent, after translation, to its ordinary reduced singular chain.
The homotopy groups of a simplicial abelian group are computed by
its normalized Moore complex.

Since $A$ is $(q-1)$-connected, stabilization is an isomorphism on
$\pi_i$ for $i\le2q-2$ by Freudenthal. Rational stable Hurewicz is
an isomorphism on the suspension spectrum, by the identification of
the rational sphere spectrum with $H\Q$. This also follows by
filtering a CW model by finite subcomplexes and taking the filtered
colimit. The homotopy groups of $A$ are already rational. Thus
$\iota$ induces isomorphisms through degree $2q-2$. In particular
its homotopy fibre is at least $(2q-3)$-connected.

\begin{lemma}\label{model}
Let $Q\to X$ be a principal $G$-bundle over a CW model, classified
by $b:X\to B$. For $U_\bullet=A_\bullet$ or $\mathcal L_\bullet$
the diagonal quotient
\[
  \big(\Sing Q\times U_\bullet\big)/G_\bullet\longrightarrow\Sing X
\]
is a Kan fibration. Its sections are equivariant maps from
$\Sing Q$ to $U_\bullet$. For $U_\bullet=A_\bullet$ this fibration
models the homotopy pullback of $\mathcal D\to B$ by $b$.
\end{lemma}
\begin{proof}
Each singular base simplex has a frame over its entire standard
simplex. Any two differ by one simplex of $G_\bullet$. Thus the
quotient over the representable simplex is trivial and the Kan
property of the fibre solves every horn problem. Writing a section
in a chosen frame gives a unique point of the fibre in that
degree. Writing it in all frames is exactly equivariance for
the two right actions. This argument also applies with a
simplicial interval parameter.

For $A_\bullet$, the map of the quotient to
$\Sing((Q\times A)/G)$ is an isomorphism degree by degree.
Indeed every simplex of the latter lifts by choosing a frame over
its projection to $X$, and the ambiguity is exactly the diagonal
action. In spaces, $(Q\times A)/G$ pulls back
$(EG\times A)/G\to B$ by $b$ after a bundle identification.
This is a bundle projection, hence models the homotopy pullback.
The map $(EG\times A)/G\to A/G=\mathcal D$ is a bundle with contractible
fibre $EG$. The maps to $B$ agree up to the classifying homotopy
given by the two projections of the same principal bundle
$EG\times A$ over the diagonal quotient. This gives the claimed
model. Singular replacement preserves these pullback models,
and realization followed by evaluation gives back the original
weak homotopy types. Thus a derived section gives a derived
$\mathcal D$-lift and conversely. One can use an actual section in the
Kan model since the base is cofibrant and the projection fibrant.
\end{proof}

\subsection{The average on a finite covering}
Take $Z$ as in Section~\ref{test}, $\pi:EW\times K\to Z$ and
the principal $G$-bundle $Q$ on $Z$ obtained by adding the last
trivial direction to the bundle classified by $f$ if necessary.
By the identification in Section~\ref{test}, $\pi^*Q$ is the
oriented orthonormal frame bundle of $\mathrm{pr}_K^*\xi$,
where $\mathrm{pr}_K:EW\times K\to K$ is projection. Pull back
the equivariant map for the $\mathcal D$-lift on $K$ from
Section~\ref{comparison} along $\mathrm{pr}_K$ to get
$\phi:\pi^*Q\to A$. For each singular simplex $\sigma$ of
$Q$ set
\[
             \ell(\sigma)=\frac{1}{|W|}
              \sum_{\widetilde\sigma\ \mathrm{over}\ \sigma}
                       [\phi\widetilde\sigma]\in\mathcal L_\bullet .
\]
There are exactly $|W|$ lifts. Restriction to a face or precomposition
by a degeneracy induces a bijection of the sets of lifts, since a
lift is determined by one value on a simplex. Multiplication by
a simplex of $G_\bullet$ likewise induces a bijection. Thus $\ell$
is simplicial and equivariant and gives a section with fibre
$\mathcal L_\bullet$ over $Z$. The lift on $K$ need not be
$W$-equivariant. In particular this average does not use the
conjugation symmetry of $P_m$ in Theorem~\ref{stabilized}.

\subsection{A section on the required skeleton}

Pull the associated bundle back to the mapping cylinder of
$f:Z\to B'$ by the retraction onto $B'$, always using the
inclusion into $B$. For clarity write $(M_f,Z)$ for this pair.
Lemma~\ref{invariants} and the exact cohomology sequence give
\[
          H^i(M_f,Z;U)=0\qquad (i\le4r+1)
\]
for every rational vector space $U$. Indeed the corresponding
rational relative homology groups vanish over the field $\Q$,
so there is no restriction on the dimension of $U$. One may use
CW models and cellular approximation of $f$. Transport the section
along the classifying homotopy if a model changes. The coefficient
systems from the ambient space are constant since $M_f$ is simply
connected.

Use the relative Moore--Postnikov tower for the bundle with fibre
$\mathcal L_\bullet$. At the stage with fibre
$K(\pi_j\mathcal L_\bullet,j)$ the obstruction to extending the
given lift on $Z$ lies in
$H^{j+1}(M_f,Z;\pi_j\mathcal L_\bullet)$. The fibre is connected
and simply connected, and all these groups vanish for $j\le4r$.
This extends the lift through the $4r$-th stage on the whole
cylinder. It suffices to restrict to the $4r$-skeleton of $B'$
and lift through the remaining connected cover there. This last
restriction is important because $Z$ itself need not have finite
dimension. No claim is made about obstructions beyond the stated
range.

The homotopy fibre of the map of associated bundles induced by
$\iota$ is $(2q-3)$-connected. Since $4r\le2q-2$, the section on
this skeleton lifts back to the associated $A_\bullet$-bundle.
Thus there is a $\mathcal D$-lift of
\begin{equation}\label{liftB}
                      (B')^{(4r)}\longrightarrow B'\longrightarrow B .
\end{equation}
The equality case $4r=2q-2$ occurs for every odd $q$. The last
obstruction then uses $\pi_{2q-3}$ of the homotopy fibre, within
the range just proved.

\subsection{From spheres to a product of rotations}

For other criteria detecting ordinary nullity and the behaviour
on homotopy groups under completed sections see
\cite{KDetect,KDiv}. Here we use the particular lift
\eqref{liftB} and the action on the auxiliary fibre.

\begin{proposition}\label{ordinary}
The inclusion of a fibre orbit $G\to F$ of the actual oriented
frame bundle over $E$ is null-homotopic.
\end{proposition}

\begin{proof}
Let $a:G\to A$ be an orbit, $a(g)=a_0g$. Choose sphere maps
$\gamma_j:S^{4j-1}\to G'$, $1\le j\le r$, representing a basis
of rational homotopy after tensoring. Such ordinary maps exist by
clearing denominators. The degrees follow from the polynomial
generators of $H^*(B';\Q)$, by mapping $B'$ to the corresponding
product of rational Eilenberg--Mac Lane spaces and looping.
The classifying map of each clutched bundle on $S^{4j}$ can be
taken in the skeleton of \eqref{liftB}. Therefore
$a\gamma_j$ is null after the inclusion into $G$. For example, in
the two disk frames a lift gives two maps of disks to $A$ whose
boundary values differ by the action of $\gamma_j$. Contracting
one disk map to $a_0$ shows that the orbit composed with
$\gamma_j$ is homotopic to the boundary of the other disk map.

If $q=2r+2$, the rational cohomology of $B$ is
$\Q[p_1,\ldots,p_r,e]$ with Euler generator in degree $q$.
Restriction to $B'$ keeps all these Pontryagin generators and
kills $e$. Equivalently, in the fibration
$G'\to G\to S^{2r+1}$, the only nonzero rational homotopy
group of the base is in degree $2r+1$. Its connecting map
lands in $\pi_{2r}(G')\otimes\Q=0$, since the rational
generators of $G'$ have odd degrees $4j-1$. Thus the earlier
spheres stay independent and a sphere projecting with nonzero
degree to $S^{2r+1}$ completes them to a rational basis. Such
an ordinary sphere exists by clearing denominators. Its dimension
is $q-1$, even if this repeats a degree already present.
Its orbit is null by the $(q-1)$-connectivity of $A$.

Multiply the sphere maps in order to obtain $m$ from a product
of spheres to $G$. It is a rational homology equivalence by the
rational homotopy basis and nilpotence, as in
\cite[Lemma~4.1]{Kuosa}. The composite $am$ is null. Indeed
apply the first orbit contraction with all later factors acting
on its right, then contract the next factor, and so on. The
group action is essential to this step. As $A$ is simply connected
and rational, precomposition by $m$ is a bijection on homotopy
classes with target $A$ \cite[Theorem~6.1.1]{MP}. Thus $a$ is
null. Composing with the equivariant map to $F$ shows ordinary
nullity of the frame orbit there. Any other choice of initial
frame gives a homotopic orbit since $F$ is connected.
\end{proof}

\begin{remark}
When $q=4$, one may omit the projective tests. Use only $Y$
in place of $V$ in Section~\ref{comparison}. The completed sections
and Lemma~\ref{arith} still apply, and $A$ is $3$-connected.
Both rational sphere generators of $\SO(4)$ have degree three.
The last product argument thus works immediately. On finite pieces
this version needs only the flat atlas and the elementary extension
through dimension five. They work with smooth charts by the same
proofs, taking all fibre derivatives in Lemma~\ref{smooth}.
This gives a smooth existence route alongside \cite{K4}.
\end{remark}

\section{Finite extraction and the transverse charts}\label{finite}

We give the passage from the orbit homotopy of
Section~\ref{orbit} to Theorem~\ref{main}.  The search in this
section uses semialgebraic bases, bundles, isometries and maps
of frame spaces.  The transverse charts will be constructed on
the selected model after the search.  In particular we need no
decision procedure for equality of differentiable germs.

\subsection{Finite parts of the discrete classifying spaces}

For each of the discrete groups used in \(\Delta_m\) and \(Y\)
take the quotient of the join of countably many copies of the
group by the diagonal right action.  Call the index of a copy
its colour.  The join is free and contractible.  Indeed every
finite subcomplex can be coned off using a fresh colour, and
the join has the weak topology of a CW complex.  The quotient
simplices have distinct colours within a simplex.  On the
simplex specified before passage to the quotient by the labels
\(h_i\) at its colours, record
\begin{equation}\label{finite-edges}
 A_{wv}=h_wh_v^{-1},\qquad A_{vv}=1,\qquad
 A_{vw}=A_{wv}^{-1},\qquad A_{uw}A_{wv}=A_{uv}.
\end{equation}
The edge data and the colour set determine the simplex.  Conversely,
any data satisfying the last three identities are realized, by
taking \(h_i=A_{iv}\) for one fixed vertex \(v\).  Faces restrict
the data.  Distinct simplices can have the same set of vertices,
but each closed simplex is embedded and its faces are distinct.
Barycentric subdivision gives a simplicial complex.

Use unit complex numbers for \(\Delta_m\) and matrices in \(G\)
for \(Y\).  Let \(t_i\) be the barycentric weights.  A parallel
orthonormal frame on the open star \(t_v>0\) is represented by
the block column
\begin{equation}\label{finite-frame}
       L_v=(\sqrt{t_w}A_{wv})_w,\qquad
       L_v^*L_v=1,\qquad L_v=L_w A_{wv}.
\end{equation}
Unused blocks are zero.  The column gives a frame in the direct
sum indexed by the colours.  On a common face containing \(v\)
the formulas agree.  On a component of the intersection of two
stars the edge \(wv\) is fixed.  This describes the flat bundle
of the given representation, including an isometric embedding
in a trivial bundle on each finite part.

Use ordered product triangulations to make the discrete comparison
\(\Delta^r\to Y\) of Section~\ref{comparison}.  In a product of
ordered simplices the simplices of this triangulation are chains
of tuples of vertices.  Reserve a distinct colour in \(Y\) for
each tuple of colours and one more colour \(o_Y\) for the chosen
basepoint.  Use the block diagonal of the factor edge labels
on each edge, treating a repeated vertex in a factor as the
identity, and use the identity in the remaining \(q-2r\)
directions.  The identities \eqref{finite-edges} hold factorwise.
Identify the product frames and the target frame on each tuple
star.  The edge identities make this identification well defined.
Equivalently, on the covering joins label each tuple by the block
diagonal of its group elements.  This map is equivariant for the
specified group homomorphism, so it realizes exactly the discrete
comparison with its bundle identification.

A finite index \(\alpha\) chooses finite families of these labelled
simplices closed under faces in each \(\Delta_m\) and in \(Y\).
Include the distinguished vertices and include in \(Y\) the
images of the entire finite product of the chosen part of
\(\Delta=\Delta_2\), with all faces.  These requirements add
only finitely many simplices.  The system is directed by inclusion.

\subsection{The underlying finite bundles}

In all formulas for \(V\) use the chosen parts in place of
\(\Delta_m\) and \(Y\), keeping the projective spaces, all chains
and all comparison cylinders. Call the resulting space \(V_\alpha\).

Realize each finite part of \(\Delta_m\) or \(Y\) by mapping the
barycentre of each nonempty labelled simplex \(\sigma\) to a distinct
coordinate vector \(e_\sigma\) and extending linearly on the subdivision.
This separates simplices with the same colours but different edge data.
On a chain of faces with subdivision coordinates \(\lambda_\sigma\),
the original weight of colour \(w\) is
\(
 t_w=\sum_{\sigma\ni w}\lambda_\sigma/(\dim\sigma+1).
\)
By \eqref{finite-edges} and \eqref{finite-frame}, the \((w,u)\)-block of
\(L_vL_v^*\) is \(\sqrt{t_wt_u}\,A_{wu}\) on the support simplex and
zero if either weight vanishes. Thus the projection is independent of
the choice of \(v\) with \(t_v>0\). For \(\Delta_m\) it is a Hermitian
line projection. For \(Y\) the exterior product of the \(q\) columns
of \(L_v\) also agrees on overlaps since \(\det A_{wv}=1\).
All these data are semialgebraic, and enlarging the finite part
only adds zero coordinates to the old embeddings.

Here are precise models for the attachments. A complex line is
represented by its Hermitian rank one projection.  In the isometry
space of \eqref{diag-cylinder}, \(\gamma\) can be taken to be a
complex matrix with
\[
  \gamma^*\gamma=P_{(\lambda_m)_x},\qquad
  \gamma\gamma^*=P_{(\ell_{m-1})_z}.
\]
Thus this space and its two projections are semialgebraic on each
finite part.  In the description of \(a_m\), the choice \(w_m>0\)
in the interior, the normalization of \(u\) and the two end rules
are semialgebraic, as are the segment and its frame.  This includes
the line identifications, by induction.

For compact semialgebraic sets \(X,D\) with attaching maps
\(a,b:D\to X\), attach \(D\times I\) by its two ends.  Here
\(X\) can be a disjoint union.  Place \(X\) in a Euclidean
space, add zero coordinates to its points, and use for the
cylinder the map
\[
  (z,t)\longmapsto
  \big((1-t)a(z)+t b(z),\,\tau,\,\tau t,\,\tau z\big),
                   \qquad \tau=t(1-t).
\]
In the interior one recovers \(t,z\), and the ends have exactly
the required identifications.  Compactness gives the quotient
topology.  Assume the bundles on \(D\) and \(X\) have isometric
embeddings in trivial bundles and that \(J_0,J_1\) are the two
fibrewise end isometries into the bundle on \(X\).  Use the
injection
\[
 T_{z,t}y=\big((1-t)J_0(z)y+tJ_1(z)y,\,\tau y\big)
\]
on the fibre at \(z\).  Its polar normalization
\(T_{z,t}(T_{z,t}^*T_{z,t})^{-1/2}\), taken on that fibre,
is the prescribed isometry at each end.  It is semialgebraic
since the positive definite square root has a semialgebraic
graph.  The image planes, with their orientations, descend
continuously.  For a complex line apply the same construction
over \(\C\).  This gives the bundle and its actual frame space,
even for attaching maps with many preimages.

The piece \(X(j^0)\times\sigma\) in \eqref{diag-chain} for a
positive-dimensional simplex has this form too.  Write the simplex
as the cone from its barycentre on its boundary.  At the outside
end use the face map on \(X(j^0)\times\partial\sigma\) into the
previous stages, and at the inside end use the projection to a
copy of \(X(j^0)\).  All face maps on each boundary agree on
their intersections.  The bundle maps there are the specified
line isometries and the identity on the fixed summand.  Hence
the base \(V_\alpha\) and its unit frame space are compact semialgebraic
sets, and the rank \(q\) bundle has an isometric semialgebraic
embedding in a trivial bundle.

Recall the weak topology from the finite parts \(V_\alpha\).
This directed colimit of compact Hausdorff pieces is compactly
generated. The constructions in Section~\ref{diagrams} give
the same colimit. Indeed products in compactly generated spaces
preserve colimits separately by the exponential law, and the
diagonal is cofinal in any finite power of the indexing poset.
For open restrictions the weak topology
restricts to the weak topology of the open parts. This handles
the isometry bundle in local trivializations with circle fibre.
The cylinder and simplex identifications are pushouts, and
colimits commute with colimits. At every stage the compatible
Euclidean embeddings, extended by zeros, separate points by
continuous coordinate functions, ensuring Hausdorffness.
The ambient embeddings may use the same coordinate
blocks at every stage, padding with zero rows on passage to a
larger part.  The classifying maps to the infinite Grassmannian
are continuous by restriction to the finite parts.  Thus we have
a genuine bundle, which can be pulled back along the evaluation
\(\bar V=|\Sing V|\to V\).

\begin{lemma}\label{finite-compact}
Every compact subset of \(V\) is contained in some \(V_\alpha\).
\end{lemma}

\begin{proof}
A point has a finite support in labelled simplices.  In a discrete
classifying space take the open simplex of the point.  In a product
take the union of supports, and in an isometry bundle use the
support of the basepoint.  In a cylinder interior use the support
of the parameter from its attaching domain.  At an identified end
use the support in the old space.  This last convention also applies
to the cone descriptions of chain pieces.  Close the data under
faces and the required product images.  The finite parts are
embedded in the union, and a point belongs to a given part exactly
when its required data are present.

If a compact subset escaped every finite part, one could select a
sequence in it each of whose terms requires a simplex absent from
the accumulated supports of the earlier terms.  Any one finite
part meets only finitely many terms.  The sequence as a set and
all of its subsets are therefore closed in the weak topology.
This gives an infinite closed discrete subspace of a compact
space, a contradiction.
\end{proof}

\subsection{Approximation relative to closed subsets}

We recall two facts we use from real algebraic geometry
\cite{BCR}.  A compact semialgebraic set admits a semialgebraic
triangulation compatible with any prescribed finite family of
semialgebraic subsets.  Quantifier elimination for real closed
fields gives a decision procedure with real algebraic coefficients.
In particular, a finite system of first-order conditions over the
real algebraic numbers with a real solution has a real algebraic
solution.

\begin{lemma}\label{finite-approx}
Let \(X,Z\) be compact semialgebraic sets and let \(D\subset X\)
be a closed semialgebraic subset.  A continuous map \(f:X\to Z\)
whose restriction to \(D\) is semialgebraic is homotopic relative
to \(D\) to a continuous semialgebraic map.
\end{lemma}

\begin{proof}
Triangulate the pair and the target.  Embed the target as a
subcomplex of the simplex on all its vertices.  After barycentric
subdivision it is a full subcomplex.  It has a semialgebraic
retraction from its open star, given by normalizing the weights
of its vertices.  Similarly, after subdivision, on the source
there are a retraction \(r_D\) from the open star of \(D\)
and a sum of weights \(s_D\) which equals one exactly on \(D\).

Approximate \(f\) uniformly in the ambient target simplex by
linear interpolation of its values at the vertices of a sufficiently
fine subdivision.  Where \(s_D\) is close enough to one, the
semialgebraic map \((f|_D)r_D\) is uniformly close to \(f\) by
compactness.  Blend the first approximation with this second map
using a piecewise linear function of \(s_D\), zero outside that
region and one on \(D\).  Omit the blend if \(D\) is empty.
Both the resulting approximation and the straight segments from
\(f\) to it can be kept in the target star.  Retraction to the
target gives the desired map and relative homotopy.
\end{proof}

All real constants may be used for this existence argument.  We
will apply transfer to a single finite collection of data below,
keeping all identities between the entries exact.

\subsection{Transporting the orbit homotopy}

Triangulate the finite oriented Grassmannian used to define
\(C(q)\) semialgebraically, and fix \(C(q)\) as its
\((q+1)\)-skeleton.  An oriented plane can, for example, be recorded
by its orthogonal projection together with its oriented unit exterior
product.  Write \(W(q)\) for the oriented orthonormal frame space
over \(C(q)\).  Its \(q\)-connectivity was used in
Section~\ref{comparison}.  We can take the fixed triangulation
over the real algebraic numbers.  Indeed a semialgebraic
homeomorphism from a finite complex, and its compatibility with
any specified algebraic pieces, are expressible by first-order
conditions on the coefficients in a graph description.

Choose a new finite semialgebraic triangulation of \(V_\alpha\)
and put \(D_\alpha=V_\alpha^{(q)}\).  Choose a map
\(f_\alpha:D_\alpha\to C(q)\) and an oriented isometry
\(J_\alpha\) of its source bundle onto the pulled back bundle.
Both can be taken semialgebraic.  To see this, choose the
triangulation fine enough that each closed simplex has a
semialgebraic orthonormal frame.  Projecting suitable constant
vectors to the planes, followed by orthonormalization, gives such
frames on a finite open cover.  Over a simplex the boundary data
of the desired map with isometry are now a map to \(W(q)\).
Extend by connectivity and apply Lemma~\ref{finite-approx}
relative to the boundary.  Start at the vertices and proceed
through dimension \(q\).

Form
\[
 E_\alpha=V_\alpha\ \cup\ (D_\alpha\times I)\ \cup\ C(q)
\]
using inclusion at the bottom and \((f_\alpha,J_\alpha)\) at
the top.  Write \(F_\alpha\) for the oriented orthonormal frame
space of the resulting rank \(q\) bundle, and \(u_\alpha\)
for its frame from \eqref{finite-frame} at \(o_Y\).  These are
semialgebraic data by the cylinder construction.

\begin{proposition}\label{finite-homotopy}
For some finite part and such a choice of attachments there is a
continuous semialgebraic homotopy
\begin{equation}\label{finite-ends}
 H:G\times I\to F_\alpha,\qquad
 H(g,0)=u_\alpha,\qquad H(g,1)=u_\alpha g^{-1}.
\end{equation}
All the finite data, including \(H\), can be found by a
terminating search with real algebraic coefficients.
\end{proposition}

\begin{proof}
Take the ordinary null homotopy of the frame orbit in \(F\)
proved in Section~\ref{orbit}.  Choose as base frame the one at
the singular vertex of \(o_Y\).  A change of frame point along
a path gives a homotopy of orbits by the right action, and a
constant end can be joined to the prescribed frame by a path.
Reverse time and precompose the group variable by inversion as
needed for \eqref{finite-ends}.

The projection of this homotopy to \(E\) is compact.  It is
contained in a part
\[
 E_0=Q\ \cup\ (Q^{(q)}\times I)\ \cup\ C(q)
\]
with \(Q\) a finite subcomplex of \(\bar V\) containing the
chosen vertex.  Indeed include all of the finite \(C(q)\)
and use the weak topology from the closed cells of \(\bar V\)
and the prisms on its \(q\)-skeleton.  Each cell closure uses
only finitely many cells and the top attachments land in
\(C(q)\).  The closed discrete subset argument of
Lemma~\ref{finite-compact} applies even if the top attachment
is not cellular.

By Lemma~\ref{finite-compact} the evaluation \(c:Q\to V\)
lands in some \(V_\alpha\).  It carries the tautological
isometry of the evaluation pullback.  We give a map from
\(E_0\) to \(E_\alpha\) together with a bundle isometry.  On
\(Q\) use \(c\), and on \(C(q)\) the identity.  On the cylinder
use three successive time intervals.
\begin{enumerate}
\item Move \(c|_{Q^{(q)}}\) into \(D_\alpha\) by cellular
approximation, using the new triangulation of \(V_\alpha\).
Move the bundle isometries with this homotopy.  Explicitly,
subdivide time so that orthogonal projections along any one
subinterval stay within \(1/2\) in operator norm of the initial
projection on that subinterval, uniformly on the compact
source.  Project to the moving planes and use polar normalization
on the restrictions.  This transports the frames continuously
and preserves orientation.
\item With the resulting map and isometry traverse the new
cylinder and use \(J_\alpha\) at its top.
\item We now have two maps from \(Q^{(q)}\) to \(C(q)\) carrying
isometries, the one just obtained and the old top attachment.
Connect them with their isometries in \(C(q)\).  In a trivialization
over each cell the extension problem on its prism has target
\(W(q)\).  The largest prism boundary is \(S^q\), so
\(q\)-connectivity suffices.  The last end agrees exactly with
the old attachment.
\end{enumerate}
This construction gives an equivariant map of the frame space
over \(E_0\) to \(F_\alpha\), with the prescribed identification
on the base fibre.  Thus the whole homotopy transfers.  The
freedom to choose a new \(q\)-skeleton and a new attachment
after evaluation is important.  There is no need to encode
arbitrary singular simplices as semialgebraic maps.  Apply
Lemma~\ref{finite-approx} to the transferred homotopy relative
to \(G\times\{0,1\}\).  Its ends are already semialgebraic.

To specify the search, enumerate in increasing total code length
the finite colour and face data, ordered triangulations, and
finite Boolean combinations of polynomial sign conditions for
the graphs of all required semialgebraic maps.  For a fixed
description leave the coefficients as variables.  Require
\eqref{finite-edges}, group membership, the specified restrictions
to faces and the product images in \(Y\).  Different simplices
with the same colours must differ on some edge.  Check the
finite combinatorial requirements directly.  Use the displayed
models for the bundles, their orientations, the cylinders and
all the prescribed base maps.  For the remaining graphs require
exact domain, single valuedness, image in the required target
and continuity.  Require bijectivity for the triangulation
homeomorphisms, with the specified subspaces respected.  Check
the isometry and attachment conditions, and finally both
equalities \eqref{finite-ends} for all \(g\in G\).

These are first-order conditions over the reals.  In particular
continuity can be written with distances and quantifiers over
points and positive radii.  For homeomorphisms one can also
check continuity of the inverse graph.  Coefficients of all
unknown graphs and the entries in all discrete labels are
chosen simultaneously.  The preceding argument gives a real
solution for some finite description.  Quantifier elimination
and transfer give a solution over the real algebraic numbers.
One can recover it by enumerating defining integer polynomials
with isolating rational intervals and checking the conditions.
Equivalently, include such codes in the initial enumeration.
This proves termination.
\end{proof}

\subsection{A polynomial certificate for the homotopy}\label{certificate}

Here is a more restricted choice for the last unknown map in
the search. Record each frame by its base point and the matrix
of its columns in the ambient bundle embedding. Thus
$F_\alpha\subset\R^M$ is compact and the endpoints are
$a=(o_Y,u_\alpha)$ and $b(g)=(o_Y,u_\alpha g^{\mathsf T})$
in this notation. Triangulate a closed box containing $F_\alpha$
in its interior, compatibly with $F_\alpha$. After subdivision
the latter is a full subcomplex. Intersect its open star with
the interior of the box and call the resulting open set $U$.
Normalization of the weights at its vertices, transported by the
triangulation, gives a semialgebraic retraction
$R:U\to F_\alpha$ as in Lemma~\ref{finite-approx}.

For the homotopy it suffices to enumerate one vector of
rational polynomials $P$ in the matrix entries of $g$ and $t$,
and an integer $k\ge 1$. Put
\[
  D(g,t)=P(g,t)+(1-t)(a-P(g,0))+t(b(g)-P(g,1)).
\]
Test that for every $(g,t)\in G\times I$ the closed ball of
radius $1/k$ around $D(g,t)$ lies in $U$. This is a first-order
test. On success take $H=R\circ D$. The two endpoint conditions
are automatic. To see termination for suitable finite data,
let $H_0$ be a continuous homotopy obtained by transport. Its
compact image has positive distance $\delta$ from the complement
of $U$. Stone--Weierstrass and approximation of finitely many
coefficients by rationals give $\|P-H_0\|_\infty<\delta/4$.
Since the endpoint correction is a convex combination of errors,
$\|D-H_0\|_\infty<\delta/2$, and a sufficiently large $k$ works.
Enumerate the box and its compatible triangulation together with
the finite model, the polynomial code and $k$. Interleave these
choices since an arbitrary model need not admit any such $P$.

\subsection{Two small witnesses}\label{examples}

For earlier explicit smooth constructions in ranks three and four
see \cite{K3,K4}. In these ranks there are short witnesses for the frame
step. Here one can use only $C(q)$, choosing the triangulation
in its definition to suit the construction. Take two orthonormal
$q$-frames $U,V$ with mutually orthogonal images in $\R^{2q+2}$.
For $R\in\SO(q)$ put
\[
  D=U((1-t)I+tR)+4t(1-t)V,\qquad
  H_R(t)=D(D^{\mathsf T}D)^{-1/2}.
\]
The end frames are $U$ and $UR$. Writing $u=t(1-t)$, the squared
norm on unit vectors is bounded above by $1+16u^2\le2$
and below by $(1-2t)^2+16u^2=3/4+16(u-1/8)^2$.
Hence polar normalization gives a semialgebraic frame throughout.

For $q=3$ take $R=g^{-1}$. The projection to the oriented
Grassmannian has semialgebraic image of dimension at most four.
For $q=4$ use the same quaternionic factorization as in \cite[\S1]{K4P}.
Set $a=g^{-1}(1)$ and $k=L_{\bar a}g^{-1}$, where $L_a$ denotes
left multiplication.
Then $k$ fixes $1$. Follow $H_k$, then $H_{L_a}k$, so that
the seam is $Uk$ and the endpoint is $Ug^{-1}$. Each projected
piece still has image of dimension at most four, since $k$ and
$a$ have three-dimensional parameter spaces and right
multiplication by $k$ does not change the oriented plane.
Use a semialgebraic triangulation compatible with the respective
compact images and the initial plane. These images are then
subcomplexes of the $(q+1)$-skeleton. The initial plane is a
vertex whose atlas can be taken horizontal in frame $U$. The
last pullback and smoothing below apply directly. In these
two ranks all the required individual cell constructions may
also be made smooth by the same arguments with smooth inputs.
The general search is used for ranks where we do not specify
such a small witness.

\subsection{Reading off the foliation}

\begin{proof}[Conclusion of the proof of Theorem~\ref{main}]
For the selected finite part take the parallel charts from
\eqref{finite-frame} on the discrete pieces.  In the ambient
bundle these are \(y\mapsto L_v^*y\).  Use the projective
fillings and comparisons of Theorem~\ref{stabilized}, the
cylinders of Lemma~\ref{diag-j}, and the choices and concordances
of Lemma~\ref{diag-choice} and Proposition~\ref{diag-result}.
This gives the atlas on \(V_\alpha\), including the final flat
cylinder to \(Y\) restricted to this finite part.  All the
coordinate assignments, choices of complementary frames over
simplices and prisms, and polyhedral retractions in this finite
construction can be taken semialgebraic.  For example, extend
the boundary assignments into the indicated Stiefel manifold
using Lemma~\ref{finite-approx}.  A complementary frame can
be transported along the linear contraction of a simplex or a
prism using the projection formula above.  A sufficient time
subdivision is found by testing successively finer uniform
partitions.  A cylinder retraction onto the bottom and the
cylinder of a subcomplex can be made cell by cell, projecting
each prism onto its bottom and sides from a point above the
interior of its top.  The graph search in the proof of
Proposition~\ref{finite-homotopy} works for these finite choices
as well.  The actual atlases and the complementary fillings
use the chart constructions of the preceding sections.

Construct charts on \(C(q)\) by filling one closed simplex at a
time.  For the last cylinder do the same on the prisms of
\(D_\alpha\), relative to both ends.  On its top use the
pullback via \((f_\alpha,J_\alpha)\) of the charts just
constructed on \(C(q)\).  Use the relative smoothing and gluing
of Section~\ref{atlas} for continuous parameter boundaries.
The largest disk in either construction has dimension \(q+1\).
We use Lemma~\ref{elem} here in the cases \(T(p,q)\)
with \(p\le q\), including the extreme case \(T(q,q)\).
Reparametrize the cylinder to be stationary in end collars,
using the prescribed end charts on all their preimages before
taking the quotient.  The result is a transverse atlas
\(\mathcal K\) on the rank \(q\) bundle over \(E_\alpha\).

For the homotopy of Proposition~\ref{finite-homotopy}, write
\(c_H\) for its projection to \(E_\alpha\).  Regard a frame
as an isometry from \(\R^q\).  The charts on the trivial bundle
over \(G\times I\) are
\[
 (g,t,y)\ \longmapsto\
     \mathcal K_i\big(c_H(g,t),H(g,t)y\big).
\]
Each has invertible vertical derivative and the transitions
are the original fixed transitions restricted to the pullback.
Make time stationary near the ends.  By \eqref{finite-ends} and
the parallel chart at \(o_Y\), the two collar maps are \(y\)
and \(g^{-1}y\).  Apply Lemma~\ref{smooth} relative to smaller
collars, choose a common positive radius by compactness, and
extend to the whole fibre as in Section~\ref{atlas}.  This gives
the asserted jointly \(C^2\) foliation with its prescribed end
maps and normal framing.
\end{proof}

\section{The classical loop space consequence}\label{loops}

We make explicit the implication from the rotation problem to the
splitting in \cite[F.5.5]{List} and \cite[Problem~14.6]{Hurder},
in the same regularity class. This implication is classical
\cite{Product}. We give the argument directly, independently
of the problem numbering in the comment after F.5.5.
For the conditional homology result see \cite[\S3]{Frame}.

\begin{corollary}
Write $F_q^2$ for the homotopy fibre of the normal bundle map
$\nu_q:B\Gamma_q^{+,2}\to B\SO(q)$. The connecting map
$\SO(q)\simeq\Omega B\SO(q)\to F_q^2$ is null-homotopic.
In particular its reduced homology map is zero with any constant
coefficients, as asked over characteristic zero in
\cite[F.2.3]{List} and \cite[Problem~14.7]{Hurder}.
There is a homotopy equivalence of spaces
\[
           \Omega B\Gamma_q^{+,2}\ \simeq\
                  \SO(q)\times\Omega F_q^2.
\]
\end{corollary}

\begin{proof}
Use the total space of the pulled back universal frame bundle
as a model of $F_q^2$. The connecting map is the orbit of a
frame over the basepoint, up to the convention of inversion.
Indeed lift a loop in $B\SO(q)$ to the universal principal bundle
and take its final frame. The endpoint construction gives the
usual equivalence $\Omega B\SO(q)\simeq\SO(q)$.

Restrict the atlas of Theorem~\ref{main} to germs along the zero
section. This gives a concordance of framed Haefliger structures
on $\SO(q)$, using the vertical frame for the normal bundle.
At either end the germ cocycle uses just one transverse chart
and the value of the chart along the zero section is zero.
Thus the unframed classifying maps can be taken constant there.
The frames in those charts are respectively $I_q$ and $g^{-1}$
by vertical differentiation. One may first use oriented linear
frames. In reducing to orthonormal frames take the standard metric
at the common endpoint vertex, so polar reduction preserves both
of these frames. The concordance therefore contracts
the frame orbit after precomposition by inversion. This use of
the classifying space can also be seen from the nerve of the germ
groupoid by a partition of unity subordinate to the charts,
using a single chart on each smaller collar. A free contraction
gives a based one by extending the orbit over a cone and contracting
inside that cone to its marked boundary point.

In the homotopy fibre sequence, $\Omega B\Gamma_q^{+,2}$ models
the homotopy fibre of this connecting map. A chosen null-homotopy
identifies this homotopy fibre with the product of the source and
the loop space of the target, by concatenation of paths.
This gives the asserted equivalence. No multiplicative splitting
or section of $\nu_q$ is asserted.
\end{proof}

In rank five, precomposition of the frame orbit with a generator
$S^7\to\SO(5)$ gives a map extending over $D^8$. In particular
this gives the bounding in \cite[F.2.4]{List} and
\cite[Problem~14.8]{Hurder} in class $C^2$. The smooth
case was already treated in \cite[Corollary~6.2]{K5}.

\section{Analytic data in the construction}\label{margins}

The frame homotopy of Section~\ref{finite} and several auxiliary
parameter maps can be found by searching for finite descriptions
of semialgebraic graphs.
Using them also requires local choices of domains and derivative
bounds for the charts. We spell out both procedures. In particular,
abstract equality of two unspecified germs would give no numerical
lower bound for a common domain.

\subsection{Auxiliary parameter maps}

Use unit circles with basepoint $1$, their products, rational
cubes, and unit spheres with a marked pole. Use stereographic
coordinates for spatial compactifications. Collapsing a nonempty
closed semialgebraic subset $A$ of a compact model to a point is
realized by $x\mapsto d(x,A)(1,x)$. This gives the smash products
and reduced suspensions. Wedges use separate coordinate blocks
with common origin, and joins use $(t,tx,(1-t)y)$ for $0\le t\le1$.
For spheres the join identification uses $(\sqrt t\,x,\sqrt{1-t}\,y)$.
Choose oriented identifications of smash spheres using products
of stereographic coordinates on the open cells. All these models,
including interval pinches at rational breakpoints, are
semialgebraic over the real algebraic numbers.

For a based homotopy $f_0\simeq f_1$ on $A$ without an explicit
formula, search for a graph on $A\times I$, prescribing
$f_i$ on $A\times\{i\}$ and the target basepoint on
$\{*\}\times I$. Test domain, target, uniqueness, continuity
and these restrictions as in Proposition~\ref{finite-homotopy}.
For an equivalence $f$ search
simultaneously for a based inverse $g$ and the homotopies from
$gf,fg$ to the respective identities. Indeed one can first
approximate a topological inverse relative to its basepoint by
Lemma~\ref{finite-approx}, then apply the lemma to both homotopies
with the resulting ends fixed. This proves termination given the
topological witnesses below. The simultaneous search avoids
waiting for homotopies of an incorrect trial inverse.

\begin{enumerate}
\item \emph{Pinch identities, Lemma~\ref{pairlaw}.}
Use maps from a suspension to a wedge of copies, one per variable.
Associativity moves the breakpoints linearly. For a unit shrink
the constant interval to length zero. For an inverse the outgoing
and returning paths have suspension coordinate $\min(2t,2-2t)$,
which contracts by multiplication by $1-u$ for $u\in I$. Reflect
the coordinate for the other order. On a double suspension the
two orders of pinching the two coordinates give the same four
rectangles after transposing the middle labels. Putting units on
one diagonal and the two variables on the other, in turn, gives
agreement and commutativity of the operations by the unit
homotopies. These are explicit based homotopies.

\item \emph{Cubes and degrees.}
For \eqref{torus-add} compare the rational cube collapse described
there to iterated pinch, as maps $S^n\to\bigvee S^n$, before
smashing with the torus. Include the single cube versus the
identity. The projected degrees are all one. For a degree $a$
self-map of $S^k$ compare with pinch into $|a|$ copies and fold,
reflecting each copy for $a<0$, and use the constant map for zero.
Both searches terminate by the degree-$k$ Hurewicz isomorphism
for a wedge of $k$-spheres, $k\ge2$, taking $k=n$ for cubes.
The power maps here use
$z\mapsto z^N$ on circles, smashed or joined as appropriate.
Thus $P[N]$ uses $z^N/|z|^{N-1}$ extended by zero at zero.

\item \emph{Torus splitting.}
Use the inverse search for $h$ in \eqref{torus-split}, with
the two spaces displayed there. The simply connected homology
equivalence proved there supplies the based inverse. Order subsets
compatibly with restriction. On a coordinate subtorus delete
the now constant pinch intervals by the unit homotopies above.
Powers commute exactly with the projections. Pull back by the
inverse on each wedge summand, use the degree comparison, then
glue the resulting concordances and pull back by $h$. The inverse
homotopies restore the original parameters.

\item \emph{Phase separation.}
For $A=S^1,\mathbb T^2$ and $B=S^{2m-1}$ the quotient
$A*B\to\Sigma(A\wedge B)$ collapses the contractible subcomplex
$(A*\{*\})\cup(\{*\}*B)$. Cofibration gives the based equivalence
for the inverse search. Equivalently search directly on
$S^1*B$ for the homotopy in \eqref{sumaxes}, from the joined
diagonal to the pinch followed by the two joined axes in
$\mathbb T^2*B$. After the quotients this is the suspended loop
identity, since the diagonal and the concatenated axes both
have winding vector $(1,1)$.
The source quotient respects pinch up to based homotopy by the
preceding sphere degree test on both projections. This proves
termination of the direct search.

\item \emph{Relative contractions.}
For Theorem~\ref{cancel} compare the identity of the cone $CX$
with the constant map to the marked point in its base, fixing
that point. The point inclusion is a cofibration between
contractible spaces. For the disk and the trace loop of
\eqref{loop} use straight segments to the marked boundary point
in the disk, identifying $I/\partial I$ with its circle by
stereographic coordinates. For the correction in Section~\ref{pair}
retract $(B\times I_r)\times I$ onto its initial face together
with $D\times I$, fixing that union. The prism projections of
Section~\ref{finite} after compatible triangulation give this
retraction, also for the cylinder in Lemma~\ref{diag-sync}.
Deform each prism along the projection segments. Lift this
deformation by the polar isometries of Section~\ref{atlas},
testing the projection bound $1/2$ on successively finer
time subdivisions until it holds by uniform continuity.
The face and prism extensions of column assignments in
Lemma~\ref{diag-choice} have the full boundary prescribed, with
termination by \eqref{diag-room} and Stiefel connectivity.
\end{enumerate}

Integer combinations operate on actual concordances. Take wedge
copies and pull back by pinch, precomposing a negative summand
by suspension reflection. For $D_2$ first append a reflected
$D_2$ at both ends of the based comparison with $P[N]^*D_2$.
The degree and inverse homotopies give a null concordance
of $(N^n-1)D_2$. Put $d=2^n-1$. Using $N=2,d$ gives
multipliers $d$ and $d^n-1$, so take
$d^{n-1}$ copies of the first and one reflected second. Cancel
opposite terms by the first item, leaving one copy of $D_2$.
Likewise in \eqref{torus-id} append the inverse of the common
summand to both ends of the comparison. Concatenation uses
stationary end collars, leaving $s$ unchanged. No graph search
for a concordance of analytic charts is involved.

\subsection{Data kept on a patch}

On a finite piece use compact parameter patches with open
extensions and a positive fibre radius. Keep an effective open
description of each chart domain, meaning that smaller closed
coordinate boxes lying strictly in the domain can be certified
by strict tests. On such boxes keep approximations with arbitrarily
small uniform error to the chart and its first two vertical
derivatives, with moduli of continuity. For jointly regular charts
used on smooth cells keep joint derivatives as well. On overlaps
keep the formula for a fixed transition, its inverse and an open
patch of validity. Refine the cover of an overlap as needed.
This last item comes from the identities in the construction,
including the identities for the given end atlases of a concordance.
It is not obtained by testing equality of numerical samples.

A finite cover with strict margins is found by enumerating smaller
rational boxes and subdivision depths in parallel. On a
semialgebraic compact domain the covering condition for a proposed
finite list of rational boxes is a real closed field test. For
preimages under continuous formulas, one uses uniform enclosures
on smaller boxes and a strict inclusion in an available target
domain. Compactness ensures a finite successful list. One tests
all precisions and all candidates by dovetailing, so failure to
decide equality at a particular threshold cannot stall the search.
This procedure applies on a finite disjoint union of parameter
disks before attachment. On glued faces use the prescribed
identifications and pullback charts in collars as in
Section~\ref{atlas}.

For compact semialgebraic parameter maps, a uniform modulus
at any rational accuracy is found by testing successively
smaller rational distances by quantifier elimination. The same
procedure gives enclosures of the images of closed boxes.
For a continuous formula descending along a compact semialgebraic
quotient $\pi$, one can also work entirely upstairs. To obtain
a modulus downstairs at accuracy $\epsilon$, cover the pairs
$(x,y)$ upstairs satisfying $|\pi(x)-\pi(y)|\le 1/k$ by boxes
certifying that the two formula values differ by less than
$\epsilon$. Search over $k$ and covers together. On the compact
equal-image relation the difference is zero, so a finite open
cover works there and then for some $k$. The same test applies
to the retained vertical derivatives in a common frame. In
Lemma~\ref{diag-j}, for example, one can take end collars of
width $1/16$ and $|T|<1/32$. In the stated end frames the old
chart or the parallel chart is independent of the collapsed
parameters throughout the collar, with the additional output
$s+T$. Thus the equalities include both vertical derivatives.

The initial flat transitions are constant matrices. For the
projective charts one uses phase sectors with argument branches
on slightly larger sectors. A phase is discarded only inside
an open zero region guaranteed by the cutoff inequalities.
A change of lift on a small connected overlap is by an integer
determined to within less than $1/3$ by the two branches. The
rotations, translations and flows in the resulting fixed
transitions have the explicit inverses obtained by reversing
the parameters. In the torus quotient a field is dropped inside
the open complement of a larger closed support bound. These
bounds can be chosen at positive distance from the collapsed
sets by the gaps in the cutoffs. The regions near spatial
infinity and between the finitely many first-level boxes have
strict margins fixed when the boxes and cutoffs are chosen.
The infinitely many descendants are used by their common flow
formula, with the estimates of Section~\ref{torus}. There is
no need to decide whether an individual point belongs to a
limiting closed set.

For the map $j$ of Section~\ref{weight} use its distance
coordinates in $\mathcal Y$. Each circle component can be
enclosed either by normalizing $w_i$ away from zero or by the
ball about zero of radius $d(p(w),C_i^*)$ in the compact sphere
model. At $w_i=0$ the latter radius vanishes. Hence for any
positive accuracy one of the two tests succeeds on a neighbourhood
of each point. The analogous estimate for the centre on the
join is $|Z^0|^2\le 8^{m-1}x_0$. The radial homotopy $B_u$,
including the value at infinity, already has a semialgebraic
graph in compact coordinates.

\paragraph{Inverse sectors in the comparison for $D_2$.}
Here $a_1\ge\sqrt{\delta}$, by the plateau of $\eta$.
Use $|V|\le\sqrt{\delta}/8$. Where $c=1$ the input
$a_1+V$ has modulus at least $7\sqrt{\delta}/8$ and argument
in turns of absolute value less than $1/16$. The angular
substitution and rotation preserve this modulus.
In the first rank and for $S<.70$ in the second, cover the
input $z$ of the fixed postcomposition by sectors
\[
 z=R\,\e(\alpha),\qquad
 |\alpha-u_j|<1/(8N),\qquad u_j=j/(16N),\quad 0\le j<16N,
\]
choosing the lift near $u_j$. Even the open sectors with
half-width $1/(16N)$ cover. On the larger sector the output
$R\,\e(\theta)$ has the unique lift $|\theta-Nu_j|<1/8$,
and its inverse on this branch is $R\,\e(\theta/N)$.
The smaller closed sector therefore leaves at least $1/16$
turn of output margin. Store $j$ from the input patch, since
distinct sheets can have identical image.

On $.68<S<.74$ the rotation has stopped and $c=1$. At the
postcomposition step the input angle is $\vartheta/M(S)$,
where $M(S)=N^{\beta_0(S)}$ and $\vartheta$ is the original
angle in turns. Use the inverse angle $\theta/M(S)$ on
$|\theta|<1/8$ about zero, again with the same output margin.
For $S>.72$ use the identity, even at zero. The three open
$S$-ranges still cover if restricted respectively to
$S\le.695$, $.685\le S\le.735$ and $S\ge.725$.
On overlaps use the branches through the recorded input.
All nontrivial inverse formulas thus use argument lifts on
larger arcs bounded away from their cuts and from the origin.
Their derivatives have uniform enclosures there by the same
elementary formulas. Subdivision can always put a point on
the edge of one working sector strictly inside another.

\subsection{Pullback, inversion and pasting}

For a pullback take the open preimage and retain the same
transition. Direct products use the product transitions. Fixed
postcomposition conjugates the transition by the two local
postcompositions. It is enough to use local inverse branches.
For example if $J=D_xK(b_0,x_0)$ and on a product patch
\[
             \|I-J^{-1}D_xK(b,x)\|<1/2
                \quad (|x-x_0|\le h),
\]
the image in each fibre contains the ball about $K(b,x_0)$
of radius $h/(2\|J^{-1}\|)$. Solve by iteration of
$x\mapsto x+J^{-1}(z-K(b,x))$. Take a smaller ball to allow
for the variation of $K(b,x_0)$ on the patch. In particular
the inverse branch and a uniform domain for it are obtained
together. One may use a rational approximate inverse in this
test if the strict contraction bound holds.

For pasting, consider two closed pieces and charts $K_1,K_2$
identified on part of their intersection by a recorded transition
$T$. Use $K_1,T^{-1}K_2$ on the two pieces. Choose a smaller
open ambient patch whose intersection with the common face is
in the recorded comparison, on a common fibre ball. One can
find such patches by covering the compact intersection first
and excluding its closed complement. On a second such glued
chart there are two formulas for the transition, one from
each piece. On a common fibre at an intersection point both
formulas are defined and give the same value throughout the
image of the shared open fibre ball, since both compute the
same second chart there. The inverse estimate gives an actual
ball in this common image. Restrict both sides to patches with
images in that ball. The transition on either side is now the
same fixed map there, by the established identity on the common
image. This also supplies open margins for the resulting
transition. Away from the common face one simply excludes the
other closed piece. Repeating the construction works for
finitely many pieces. With a noninjective attachment one starts
with the collar charts on the full preimages of old domains.
This provides the same comparisons before the finite pasting
on the interior side of the collar.

An equivalent local implementation is useful at a multiple
intersection. Triangulate the finite closed semialgebraic pieces
compatibly and work in open stars of a sufficiently fine
subdivision. First take smaller semialgebraic patches inside
any open domains specified by analytic preimages. Every
subcomplex meeting an open vertex star contains that vertex,
and any intersection of such subcomplexes within the star
contracts to the vertex. Use the inverse estimate to give
each representative a fixed target ball on its part of the
star, with the inverse branch taking values inside the recorded
comparison radius. For a fixed $z$ in the target ball the
expression $K_j(b,K_i(b,\cdot)^{-1}(z))$ is locally constant
in $b$ by the fixed transition rule on the intersection. It is
therefore its value at the vertex. Use that single fibre to
normalize the charts and restrict the working ball once more
so that all compositions are defined. The recorded comparison
radius here is a uniform one for an open fibre patch. Agreement
as germs separately on individual fibres would be insufficient.

The identities that allow this rule include the boundary
identities of the explicit homotopies. For a cancellation by
pinch, the common patch is a collar or the common basepoint
fibre. A based comparison of pairs specifies on that fibre
both the rank $n$ chart comparison and the whole rank $n+1$
comparison in $s$. In the second one we keep the indicated
fixed shifts in $S=s+T$. When a parameter map collapses a
subspace one uses a single chart for the collapsed value and
its open inverse image. In particular a free comparison is used
as a based one only after the actual correction of the basepoint
loop or the disk contraction of Section~\ref{pair}.

\subsection{Bounds and the final radius}

For a smooth base change or a fibre substitution one can update
the grid bound in Lemma~\ref{elem} without differentiating
a coordinate transition. Put $P_K=(D_xK)^{-1}D_uK$.
Under $(u,x)\mapsto(f(u,x),A(u,x))$ it becomes
\[
      (D_x A+P_K D_x f)^{-1}(D_u A+P_K D_u f),
\]
where $P_K$ is evaluated at the image. Enclose the indicated
derivatives on the smaller patches. The grid factor has inverse
norm less than two and the compressions have a single changed
row and a positive lower bound for the changed diagonal entry.
On arbitrary compact patches with an invertible vertical
derivative the same strict inverse test terminates after
subdivision. The scalar cutoffs have elementary enclosures at
the flat endpoints, using $x^j e^{-x}\le j!$ for $x\ge0$,
with a higher power to obtain a tail bound. An integrated speed
used in a compression can also be evaluated by subdivision with
a first derivative bound.

For an inverse $H=F^{-1}$ the derivatives use
$DH=(DF\circ H)^{-1}$ and
$D^2 H=-DH\,D^2F(H)[DH,DH]$. Uniform error in the inverse
argument is controlled in the second formula by a modulus for
$D^2F$. For limits whose second derivatives have uniform tails
$\epsilon_k$, take the modulus bound
$2\epsilon_k+\omega_k(t)$, where $\omega_k$ is a modulus for
the $k$-th finite approximation. Choose $k$ first. Spatial
inversion with parameters is handled by adjoining the parameters
as unchanged coordinates when joint derivatives are available.
For continuous parameter charts apply Lemma~\ref{smooth} before
using joint derivatives. The local equation in its proof uses
fixed transitions with the preceding overlap margins, so its
implicit differentiation only calls for the derivatives recorded
there and smooth approximants made from samples and partitions
of unity. On a smooth compact base use a finite family of smaller
coordinate boxes and products of smooth cutoffs, normalized by
their sum, to obtain these partitions.

These analytic estimates describe how to make the local choices
for the particular formulas above. The decision procedure
of Proposition~\ref{finite-homotopy} concerns the finite frame
data alone. We do not claim a formal computable-analysis theorem
for an entire atlas or an algorithm for arbitrary pointwise
germ oracles. At the final finite cover take half the
least of the retained positive radii in orthonormal frames.
All formulas then apply on that common ball. Neither the size
of the cover nor the reciprocal of the radius is claimed to
be small.

\section{A regularity margin}\label{holder}

There is a small gain in regularity in the main construction.
Here $C^{2,\alpha}$ means that the second derivatives are locally
H\"older continuous of exponent $\alpha$, with $0<\alpha<1$.
This section concerns regularity of the resulting charts. The
algorithm needs only the error bounds through order two.

\begin{proposition}\label{gain}
For $q=2r+1$ or $2r+2$, $r\ge1$, the construction of
Theorem~\ref{main} admits jointly $C^{2,\alpha}$ charts for
each $0<\alpha<1/(2r-1)$.
\end{proposition}

\begin{proof}
First consider the commuting fields in Section~\ref{torus},
for which the original data used in the projective construction
are smooth. For the family indexed by words of length $j$ in
\eqref{torus-tree}, the $\alpha$-H\"older seminorm of the second
spatial derivative on one cube is at most
\[
           (N\rho^{1+\alpha})^{-j}[D^2Y_i]_\alpha .
\]
This follows by dividing the second derivative estimate by the
additional length factor $\rho^{j\alpha}$. A segment between
points in distinct cubes meets their boundaries, where all
derivatives vanish. The triangle inequality through those points
gives at most twice the estimate for the entire depth. Thus
$W_i$ is $C^{2,\alpha}$ once $N\rho^{1+\alpha}>1$. Its joint flow
is $C^{2,\alpha}$ in space and time on compact sets. Indeed
the first spatial variation solves a linear equation with
coefficient $DW_i$ along the flow. The second solves the same
linear equation with the added term $D^2W_i$ on two first
variations. The flow and first variations are locally Lipschitz
on compact time intervals, so subtracting the second variation
equations and using the integral inequality for a linear system
gives the spatial H\"older bound. The equations give Lipschitz
dependence in time for the second variation and the required
regularity of the mixed and pure time derivatives. Compose the
individual flows for multiple times.

Here $l\le n-1$ and the largest $n$ needed in the comparison
on $K$ is $2r$. Thus $n-l(1+\alpha)>0$ in every use, including
the smaller subtori. Taking the integer $b$ sufficiently large
makes
\[
            N\rho^{1+\alpha}
           =2^{-1-\alpha}b^{n-l(1+\alpha)}>1
\]
in all these instances. For a prescribed rational exponent
this is a strict, decidable inequality. For an arbitrary
admissible exponent use a larger rational one below the bound.

\paragraph{Inductive invariant.}
At every continuous parameter step keep charts with continuous
vertical derivatives through order two and locally uniform
$\alpha$-H\"older bounds on the second derivatives in the fibre.
Require every fixed transition to be $C^{2,\alpha}$. In fact
once fixedness has been proved, its regularity follows even
on a single common fibre. If $K'=T\circ K$, then as germs at
the image of a point over $b_0$,
\[
           T=K'(b_0,\cdot)\circ K(b_0,\cdot)^{-1}.
\]
This applies also to comparisons used to identify two atlases
on a subspace. On smaller boxes composition and fibre inversion
preserve the bounds. Indeed the first derivatives and inverse
first derivatives are bounded there, so the maps and local
inverses are uniformly Lipschitz. The second derivative of an
inverse is a product of three inverse first derivatives and one
second derivative evaluated along the inverse, up to sign and
contraction of indices. The product and composition estimates
therefore preserve the exponent.

Products, continuous base pullbacks and continuous linear bundle
identifications, including polar transport, preserve this
invariant. In finite closed pasting first match the representatives
by the fixed germs just described. For each fixed base point
the whole smaller fibre box uses one of finitely many pieces,
so the maximum of their bounds suffices. On a mapping cylinder
collar the chart on the full preimage is the end chart in the
identified bundle. None of these operations differentiates a
chart in a base variable.

\paragraph{Initial charts and identifications.}
In \eqref{torus-inner} the lift changes are $\Phi(k)$ and
$(y,S)\mapsto(\Phi(\lambda(S)k)(y),S)$, including for the fields
$W$ and their rescalings. The flow estimate includes mixed
derivatives in time and space, as required for the fibre variable
$T$ in $S=s+T$. The exterior seams use the identity. Affine
placement uses the smooth isotopy $H_a$ with fixed endpoint
postcomposition, and changing the contraction centre uses a
smooth translation depending on $S$.

In \eqref{phasechart}, \eqref{companion} and
Lemma~\ref{diag-j} the angular changes are smooth rotations
depending on the real outputs and the squared radius, including
the smooth cutoffs in $S$. The omitted phases vanish locally
from the formulas. The centres need only be continuous in the
base. In the shifted pair the angular substitutions use a
right half-plane separated locally from zero. The fixed power
map $z\mapsto z^N/|z|^{N-1}$ is smooth off zero, with the
interpolation on the right half-plane and the identity where
zero is allowed. The isotopy $G_r$ in \eqref{loop}, its version
with time $r\beta_0(S)$ and the shifts in $S$ are smooth.
The maps $B_u$ in the quotient argument act only on the base.
No angular derivative at a collapsed base point is needed.
Flat charts add constant linear transitions. On the end
neighbourhoods in Lemma~\ref{diag-j} one uses the preceding
chart or a parallel chart together with $S=s+T$, whose
vertical derivative in $T$ is one.

\paragraph{Passage to joint regularity.}
At each use of Lemma~\ref{smooth} take the retained region
jointly $C^{2,\alpha}$. In the equation
$y=B_b(K_i(b,\cdot)^{-1}(z))$ all terms of the sum use fixed
$C^{2,\alpha}$ transitions with smooth coefficients. The lone
inverse chart outside the sum occurs only with a cutoff
supported in the retained regular region. Thus the right side
is jointly $C^{2,\alpha}$ and its derivative in $z$ is
invertible. The implicit function theorem preserves the exponent,
as follows also from the inverse estimate above applied to the
map keeping $b$ as its first coordinate. The interpolation to
this fibre change preserves the continuous parameter invariant.

For Section~\ref{topcell} the retained lower collar comes from
the smooth projective atlas. In smoothing the comparison its
end collars additionally use the already regularized filling
and the smooth radial modification of $P_n$. In
Corollary~\ref{cells} one first regularizes the boundary sphere,
so the graph substitution of Lemma~\ref{elem}, where the base
argument depends on the fibre, acts on jointly $C^{2,\alpha}$
charts. Its smooth substitutions, compressions and open product
seams retain joint regularity throughout the induction. This
covers the complementary disks and the finite cell attachments.
Finally the pullback in Section~\ref{finite} preserves the
invariant and has smooth representatives $y$ and $g^{-1}y$ on
the end collars. Relative smoothing on $G\times I$ and the
smooth radial substitution give the asserted charts.
\end{proof}

This estimate is only a sufficient condition for this particular
construction. It makes no assertion at equality. For comparison,
the analogous third derivative estimate would need $N\rho^2>1$,
whereas disjoint packing needs $N^l\rho^n<1$. These inequalities
force $2l<n$, which fails for the required $l=n-1$ and $n\ge2$.
This explains the limitation of this estimate for $C^3$ and above.
\appendix

\section{A consequence for discrete flow groups}\label{flownote}

This observation is independent of the extraction in
Section~\ref{finite}. It explains how a similar cancellation in
group homology can be used without a hypothesis on all the
lower homology groups. We use the self-similar construction
of \cite{KFlows}, where the higher-dimensional assertion in
question is stated with a lower homology hypothesis for general
$m$. That work already treats $m\le3$ without this hypothesis.
For antecedents on commutators and product cycles see
\cite{Mather74,Tsuboi85}. The point here is to apply the diagonal
to the source torus before passing to the homology of any group.
The original fields can have overlapping supports. We work inside
the group generated by flows even for nonintegral regularity.
Compare the conditional degree-two result for the full comparison
map in \cite{KSecond}. We only consider specified cycles.
For integer orders $r\ge2$ compare the strict vanishing range
reported in \cite[(ii), Theorem~1]{ShinOrder}. The perfectness
argument in \cite[(iii)]{ShinOrder} would cover the entire
compactly isotopic identity component in degree one, even at
the critical order $n+1$. Below the inequality is strict,
the group is generated by flows, and nonintegral orders are included.

Let $U$ be an open cube or $\R^n$. For $r=k+\alpha$, $k\ge1$
an integer and $0\le\alpha<1$, use $C^k$ for $\alpha=0$
and $C^{k,\alpha}$ for $\alpha>0$. Let $G_r(U)$ be the group
generated by time-one maps of compactly supported $C^r$ vector
fields in $U$, given the discrete topology. For commuting such
fields $Y_1,\ldots,Y_m$ write $b(Y)$ for the image of the
integral fundamental class under the map
$\mathbb T^m=B\Z^m\to BG_r(U)$ given by their time-one maps.

\begin{proposition}\label{flowhomology}
For every $m\ge1$ with $m(r-1)<n$ we have $b(Y)=0$.
Consequently the class is also zero in the homology of the
discrete group of all compactly supported $C^r$ diffeomorphisms.
\end{proposition}

For $m=1$ and integers $1\le r\le n$, the conclusion in the
larger group also follows from Mather's perfectness theorem
\cite[Theorem~1]{Mather75}, since the given flow is a compactly
supported isotopy. The argument below proves vanishing inside
$G_r(U)$ itself.

\begin{proof}
Induct on $m$, simultaneously for all the indicated open sets.
Smooth coordinate changes preserve the groups and flows in
question because the supports are compact. Thus we may work in
$\R^n$ at each inductive step. Use \eqref{torus-tree} with
$l=m$, $N=b^n$, $D=N^m$, $\rho=(2b^m)^{-1}$ and $b$ large
enough that
\[
            \rho^{1-r}/N=2^{r-1}b^{m(r-1)-n}<1 .
\]
This choice uses only the strict inequality in the proposition.
For derivative orders $0,\ldots,k$ the bounds at depth $j$ are
at most $(\rho^{1-r}/N)^j$ times the original norm. For
$\alpha>0$, the same estimate holds for the H\"older seminorm
of the top derivative within a single cube, by scaling. Between
distinct cubes use the exit and entry points of the line segment
where the derivative is zero. This costs a factor of at most
two for the sum at each depth. The series converges in $C^r$,
with commuting limit fields $W_i$. In particular no topology
on $G_r(U)$ is needed.

Write $U_0=Q_0$ and $U_j=B_j Q$ for $1\le j\le D$. These are
pairwise disjoint. The time-one maps of $W$ factor through
$\prod_{j=0}^D G_r(U_j)$ followed by multiplication of extensions
by the identity. More precisely the classifying map factors,
up to homotopy, through the diagonal of $\mathbb T^m$ into
$D+1$ copies, followed by the product of the maps for
$Y,(B_1)_*(W/N),\ldots,(B_D)_*(W/N)$. This uses the finite
identity for $W$ after grouping by first letter.

In the product of tori the diagonal fundamental class is the
signed sum of external products of coordinate subtori over all
ordered partitions $(I_0,\ldots,I_D)$ of $\{1,\ldots,m\}$,
allowing empty parts. Indeed each circle generator is primitive
and one expands the exterior product of their diagonals.
An empty part denotes a point. Every term with at least two
nonempty parts vanishes after the product of the classifying
maps. For any nonempty proper part $I_j$ the corresponding
factor vanishes by induction in $G_r(U_j)$, since
$|I_j|(r-1)<n$. This is an assertion about images of the
individual external products, valid also in the presence of
torsion in the target groups. For $m=1$ there are no mixed
terms.

The remaining $D+1$ terms have positive sign. Conjugation
placing a copy of $W/N$ in $U_j$ is inner in the ambient
flow group. In fact each $B_j$ is a contraction about a point
of $Q$, so it agrees on $Q$ with the time-one map of its
affine generating field multiplied by a smooth cutoff equal
to one near $\overline Q$ and zero outside a compact set.
Therefore
\[
        b(W)=b(Y)+N^m b(W/N).
\]
On the other hand $b(W)=N^m b(W/N)$ by precomposing with the
degree $N^m$ power map of the torus. Subtraction proves the
claim with integral coefficients.
\end{proof}

The proof concerns tori coming from joint flows. It gives no
vanishing statement for arbitrary cycles of the same dimension,
or at the equality $m(r-1)=n$.

\section{Smooth rotation pairs and fewer projective fillings}\label{smoothappendix}

We give two refinements of the proof. A change of coordinates
on the space of rotation invariants reduces the smooth torus
problem to data on the rotation axis. A modification of the
comparison diagrams limits the ranks in which we need the
relative projective filling. In the following statement
$C^{2,\alpha}$ has the local meaning of Section~\ref{holder}.

\begin{theorem}\label{rank-regularity}
The projective conclusion of Theorem~\ref{stabilized}, including
the prescribed relative concordance, holds smoothly for $n=2$
and for all odd $n\ge3$.

For $q=2r+b_q$, $r\ge1$ and $b_q\in\{1,2\}$, put
\[
 t=\max\{1,\lfloor r/(b_q+1)\rfloor\},\qquad L=2t.
\]
The construction for Theorem~\ref{main} can be made with relative
projective fillings only in even ranks $2\le n\le L$. It gives jointly
$C^{2,\alpha}$ charts for every $0<\alpha<1/(L-1)$. When $t=1$
there is also a jointly smooth solution. Including the two elementary
cases $q=1,2$, this proves smooth existence for
\[
                        q\in\{1,2,3,4,5,6,7,8,10,12\}.
\]
\end{theorem}

In ranks $5,6,7,8,10,12$, smooth existence also follows
from the ordinary orbit results of \cite{K5,Kuosa,K78,K1012}
and relative recovery as in \cite[\S2]{Frame}. Here a single
reduction controls the ranks of the required projective fillings.
For the smooth assertion in rank two of the projective construction
we use the six-factor local formula of
\cite[Proposition~2, arXiv version]{HRT}.
We give no algorithm for evaluating this inverse. The construction
at the stated H\"older exponents can use the controlled series
of Section~\ref{torus} even in rank two and requires no such input.
No optimality claim about the regularity of solutions is intended.

\subsection{Smooth pairs of rotations}

Use the pairs of Section~\ref{pair}, with continuous parameters,
continuous vertical derivatives of every order and fixed smooth
transitions. The construction of \eqref{torus-inner} and
\eqref{torus-outer} makes sense for any finite number of commuting
smooth compactly supported fields. The bound on their number in
Theorem~\ref{cancel} was needed for the series. In the next three
subsections we use only the charts, the finite operations and
the splitting \eqref{torus-split}.

Write $n=d+2\ge2$ and use coordinates $(X,Z)\in\R^d\times\C$.
Set $M=\R^d\times[0,\infty)$ and $\tau=|Z|^2$. Smooth functions
on $M$ are taken to extend smoothly in a neighbourhood of each
boundary point. For $g\in C^\infty_c(M)$ put
\[
          R_g(X,Z)=(0,2\pi\ii Zg(X,\tau)).
\]
These fields commute. Denote by $z(g_1,\ldots,g_k)$ the smooth
pair class for $(R_{g_i})$ on $\Sigma^n(\mathbb T^k)_+$.
Let $A_k(g_1,\ldots,g_k)$ be its component on $S^{n+k}$
in \eqref{torus-split}.

\begin{proposition}\label{rot-traces}
The function $A_k$ is additive in each argument and alternating.
For $1\le k\le d$ the entire class $z$ is zero. For $k=d+1$ all
its lower components vanish and $A_k$ depends only on the traces
$g_i(X,0)$.
\end{proposition}

\begin{proof}
The pullback by the splitting is an isomorphism of abelian
groups, since the splitting is a suspension and a homotopy
equivalence. Its inverse and the projection to the top component
are therefore homomorphisms. Use $k+1$ fields with first two
coefficients $f,h$ and duplicate the first angle of the
$k$-torus. Pullback gives the $k$-field pair with coefficient
$f+h$, in both ranks because all the times in the companion
have the same factor $\lambda(S)$. In the splitting, a projection
retaining both duplicated angles factors through the reduced
diagonal $S^1\to S^1\wedge S^1$ on that coordinate. It is
based null. A projection retaining neither misses the first
angle. Of those retaining exactly one, only the ones retaining
all the other angles contribute to the top. Naturality of
suspension pinch now gives
\[
 A_k(f+h,g_2,\ldots,g_k)=
 A_k(f,g_2,\ldots,g_k)+A_k(h,g_2,\ldots,g_k).
\]
Permutations act on the top sphere by their signs. If two
arguments coincide the value is killed by two. Halve those two
arguments and apply this observation again. The original value
is four times the new value and hence zero. This uses no torsion
hypothesis on the group.

\paragraph{Isotopies and the exterior centre.}
We take a common $p_*$ outside the supports of all the finitely
many fields and auxiliary isotopies in a given calculation.
Simultaneous pushforward of the fields by the end of a compactly
supported smooth isotopy $H_a$ from $\id$ preserves $z$.
Indeed the proof of \eqref{torus-placement} uses only the
isotopy for this assertion. Move the regions and use
$u_a=H_a u H_a^{-1}$ and $c(S)u_a+(1-c(S))p_*$ as centres.
In both charts apply $H_a^{-1}$ after adding the fibre variable
and before the old flow. This keeps the transitions fixed.
At $s=0$ the product identity persists and at $s=1$ the centre
$p_*$ has a fixed neighbourhood. The final fixed target changes
$H_1$ and $(H_1,\id)$ give the pushforward.

Here are details if the exterior centre has already been
specified. As in Section~\ref{torus}, interpolate the cutoffs
$u$ from exterior value $p$ to $p'$ with contraction centre
$p$ fixed. At the end change the contraction centre by the
fixed translation depending on $S$. The two centres at infinity
during the interpolation are $p+a(p'-p)$ and $p+ac(S)(p'-p)$.
Realize the translation by the flow $G_a$ of a compactly
supported field equal to $p'-p$ near the segment from $p$ to $p'$.
Choose a path $w_u$ from $p$ to a point with a neighbourhood
fixed by this flow. Take $\chi=1$ on $S\le7/8$ and $\chi=0$
near $S=1$, with a smooth transition. The charts
\[
  G_a(w_u+v),\qquad
  \big(G_{ac(S)}(\chi(S)w_u+(1-\chi(S))p+v),S\big)
\]
contract the trace loop freely. At $u=0$ they give the trace,
and at $u=1$ they give a constant pair, since $\chi=1$ wherever
$c$ is active and the remaining shift depends only on $S$.
The ends in $a$ agree as atlases over all $u$
via the fixed target maps $G_1$ and $(y,S)\mapsto(G_{c(S)}(y),S)$.
At $s=0$ the chart is the required product, and at $s=1$
its centre is always $p$. Use collars in $a$.
As in Section~\ref{pair} the disk extension of the loop and the
homotopy extension property make the comparison based.

\paragraph{One unused coordinate.}
Suppose $f$ is supported compactly in a relative coordinate box
in $M$, with coordinates $h_2,\ldots,h_k,u$ and possibly others.
The $h_j$ are the remaining global coefficient functions.
Allow a box meeting the boundary. In that case either $u$ is a
tangential coordinate and $\tau$ is among the other coordinates,
or $u=\tau$ and $f(X,0)=0$. We claim that
\[
                      A_k(f,h_2,\ldots,h_k)=0 .
\]
Choose $H\in C^\infty_c(M)$ equal to $u$ on an open neighbourhood
of $\supp f$ in the box. In box coordinates change only
\[
                       u\longmapsto u+a f/P,\qquad 0\le a\le1,
\]
where $P$ is a sufficiently large positive integer. Choose it so
that the derivative in $u$ exceeds $1/2$ and moving points stay
where $H=u$. If $u$ is the normal coordinate $\tau$, the
displacement vanishes on the actual boundary. Every such
interval map is increasing and onto,
and extension by the identity gives an isotopy $\psi_a$ of $M$.
We have $h_j\circ\psi_a=h_j$ and $H\circ\psi_1=H+f/P$.

Write $\psi_a(X,\tau)=(X',T_a(X,\tau))$ and lift it to
\[
       (X,Z)\longmapsto
           \left(X',\sqrt{T_a(X,\tau)/\tau}\,Z\right).
\]
The quotient extends smoothly and positively to $\tau=0$ because
\[
    T_a(X,\tau)/\tau=\int_0^1 (\partial_\tau T_a)(X,v'\tau)\,dv',
    \qquad (\partial_\tau T_a)(X,0)>0 .
\]
The same applies to the inverse. The lift commutes with the circle
action, so pushforward
by its inverse changes $R_g$ to $R_{g\circ\psi_a}$. Thus
\[
 A_k(H,h_2,\ldots,h_k)=A_k(H+f/P,h_2,\ldots,h_k).
\]
Subtract and multiply by $P$ to prove the claim.

\paragraph{Obtaining the coordinates.}
For $k\le d+1$ cut off the functions $p_j=X_{j-1}$,
$2\le j\le k$, smoothly to compact support, leaving them
unchanged near $\supp f$. Write
\[
                  g_j=(C p_j+g_j)-C p_j .
\]
Expand by additivity. In each term the remaining functions are
$h_j=Cp_j+\epsilon_jg_j$ with $\epsilon_j\in\{0,1\}$.
For large $C$ the list
\[
                 h_2,\ldots,h_k,X_k,\ldots,X_d,\tau
\]
gives local coordinates near $\supp f$. Indeed the first
$k-1$ rows in the first $k-1$ directions give $CI$ plus a
uniformly bounded matrix. This works at the boundary with
$\tau$ as the last coordinate. Empty lists are allowed.
Partition $f$ by a finite smooth partition of unity subordinate
to such coordinate boxes and apply the claim in each one.
For $k\le d$ use $u=X_k$. For $k=d+1$ and zero trace of $f$
use $u=\tau$. In the latter case all the pieces still have
zero trace. Additivity gives the asserted dependence on traces.

Each nonempty lower component is the top component on its
coordinate subtorus by \eqref{torus-split}, so the same proof
applies to it. The empty component contracts by the linear
change of centre of Section~\ref{torus}.
\end{proof}

\subsection{The projective symmetry}

For the construction on the projective attaching sphere let
$m=n-1$ and suppose first that $m$ is even. Choose throughout
$\lambda(x)=1-\beta(3x-1)$ with $\beta$ as in Lemma~\ref{elem}.
Thus $\lambda(1-x)=1-\lambda(x)$. In the notation
$X_2,\ldots,X_m$ of Section~\ref{weight} take the common
compact cutoff in $D_1$ invariant under $X_2\mapsto1-X_2$.
It suffices to take it equal to one on a neighbourhood of
the centres and their reflections. Before the common cutoff
the traces are
\[
 \lambda(X_2)\prod_{j>2}\lambda(X_j),\qquad
 (1-\lambda(X_2))\prod_{j>2}\lambda(X_j),\qquad
 (1-\lambda(X_i))\prod_{j>i}\lambda(X_j)\quad (i\ge3).
\]
Here $\alpha(0)=0$ for the radial step in Section~\ref{weight}.

Apply a half turn in the plane with coordinates
$(X_2-1/2,\operatorname{Im} Z)$. On a neighbourhood of all the
supports this is the simultaneous reflection of $X_2$ and
complex conjugation of $Z$. Realize it by a compactly supported
isotopy. With $\rho^2=(X_2-1/2)^2+(\operatorname{Im} Z)^2$
and $w$ the remaining coordinates, use the angle
$t\pi\chi_1(\rho^2)\chi_2(w)$ for $0\le t\le1$.
Both cutoffs are smooth and compactly supported, and their
product is one on a neighbourhood of the supports and their
rotates. Both $\rho^2$ and $w$ are preserved, so negating the
angle gives the inverse. The exterior centre can be chosen
outside this compact cylinder. The pushforward negates every rotation and
interchanges the first two traces. If $a$ is the top component,
Proposition~\ref{rot-traces} gives $a=(-1)^{m+1}a=-a$.
The same reasoning applies to the family with all coefficients
halved. Its top component $a'$ is killed by two, and
$a=2^m a'=0$. All other components vanish by the proposition.
This proves smooth nullity of the torus pair used for $D_1$
when $n$ is odd.

\subsection{A single flow and its prescribed stabilization}

For $n=2$ the attaching sphere requires one angle. The following
argument works for a single smooth compactly supported field on
$\R^n$ for every $n\ge2$.

\begin{lemma}\label{one-smooth-flow}
For such a field the torus pair of Section~\ref{torus} is
smoothly null in the category of continuous parameters.
\end{lemma}

\begin{proof}
Fix a compact set $K_*$ for all supports and an exterior centre
far from it. Consider smooth families $G_S$ of diffeomorphisms
supported in $K_*$, constant near zero in $S$ and equal to the
identity for $S\ge a$ for some $a<3/4$. Extend constantly
beyond the interval. Use a smooth path $P_S(t)$ from $\id$ to
$G_S$, with common support and constant end collars in $t$.
Require independence of $S$ near zero and the identity throughout
the path for $S$ from some point before $3/4$ onwards. For
example take a smooth $\bar S(S)$ equal to zero near zero and
equal to $S$ outside the initial region of constancy on $[0,1]$.
On the region of constancy let it take values in that region.
Write $\theta(t)=\beta(3t-1)$ for the smooth end profile of
Lemma~\ref{elem} and take
\[
                    P_S(t)=G_{1-\theta(t)+\theta(t)\bar S(S)} .
\]

On the time circle $[0,1]/(0\sim1)$ use inner charts
\[
             P_0(t)(x+v),\qquad
             (P_S(t)(c(S)x+(1-c(S))p_*+v),S).
\]
Take the exterior charts \eqref{torus-outer} and common inner
regions enclosing all supports. The path is trivial before the
centre moves, so the spatial seam works as in Section~\ref{torus}.
The time seam has fixed changes $G_0$ and
$(y,S)\mapsto(G_S(y),S)$. The vertical Jacobian of the companion
is block triangular with invertible diagonal blocks. At $s=0$
the product restriction holds on a neighbourhood in $T$, and
at $s=1$ the second atlas is horizontal.

If $Q_S(t)$ is another path to the same $G_S$, then
$D_S(t)=P_S(t)^{-1}Q_S(t)$
is the identity on both time collars. Use
\[
                    P_S(t)D_{1-\theta(r)+\theta(r)\bar S(S)}(t)
\]
for a comparison in $r$, choosing the initial flattening within
a common interval of constancy. At $r=0$ the second factor
is $D_1(t)=\id$, and at $r=1$ it is $D_S(t)$ since $D$ is
constant on the initial interval. Thus the endpoints are $P$
and $Q$. For $S$ sufficiently close to $3/4$ from below, both
$S$ and every intermediate argument are in the terminal region
where the paths are trivial. For $S$ close to zero the comparison
is independent of $S$. At every $r$ the time collars give
$\id$ and $G_S$, hence the same two fixed changes $G_0$ and
$(y,S)\mapsto(G_S(y),S)$. The spatial seam is untouched since
all factors are supported in $K_*$. This gives a concordance
relative to the cut and to spatial infinity.

At the cut in the circle the pair on $S^n$ is the one with
centres $u(x)$ and $c(S)u(x)+(1-c(S))p_*$. Prepend the path
from constant centre $p_*$ to this pair by linear interpolation
of $u$, and append its reverse. With time collars this gives
a pair constant on a neighbourhood of the wedge in $S^n\times S^1$.
It therefore gives a based class $J(G)$ on $S^n\wedge S^1$.
Its pullback under the smash quotient on $\Sigma^n(S^1)_+$
is the original class. Indeed insert the two paths gradually,
first using just their ends next to the original pair and then
their whole lengths. Throughout this change the restriction
at spatial infinity is the constant pair.

For $G_SH_S$ take the concatenation of the path for $G_S$ and
$G_S$ times the path for $H_S$, with composition from the left.
In the second block postcompose the inner charts by $G_0^{-1}$
and $(y,S)\mapsto(G_S^{-1}(y),S)$. The second block now begins
with the centre charts. At the middle cut the transition from
these charts to the terminal charts of the first block is $G_0$
in rank $n$ and $(y,S)\mapsto(G_S(y),S)$ in rank $n+1$.
Thus the two representatives define the same atlas there.
At the final cut the transition from the start of the first block
to the end of the second uses $G_S^{-1}G_SH_S=H_S$, and $H_0$
in rank $n$. These changes are independent of the circle parameter
and are the identity at the spatial seam.
The exterior charts are left untouched even
where their centres may return to the supports. Thus the product
is represented by
the concatenation of the two loops before changing the starting
pair. After that change the extra path followed by its reverse
contracts. Pinch in the circle direction gives
\[
        J(GH)=J(G)+J(H),\qquad J(\id)=0,\qquad
        J(G^{-1})=-J(G).
\]
The middle equality follows also from the constant path.
The sphere has dimension $n+1\ge3$, so the target is abelian
and $J$ vanishes on commutators.

Apply this to $G_S=\Phi(\lambda(S))$, where $\Phi$ is the
flow. The path $\Phi(\theta(t)\lambda(S))$ gives precisely the
original torus pair after a degree one reparametrization of
the time circle. A based homotopy to the identity is obtained
by linear interpolation between $\theta(t)$ and $t$ on the unit
interval.

We specify the external input. For a precompact
open $B\subset\R^n$ and $n\ge2$, \cite[Proposition~2]{HRT}
provides six fixed compactly supported smooth fields $V_\nu$
on $\R^n$ and smooth maps $\sigma_\nu$ from a $c^\infty$-open
identity neighbourhood in $\mathrm{Diff}^\infty_c(B)$ to
$\mathrm{Diff}^\infty_c(\R^n)$, with $\sigma_\nu(\id)=\id$ and
\[
         F=\prod_{\nu=1}^6[\sigma_\nu(F),\exp V_\nu],
         \qquad [P,Q]=PQP^{-1}Q^{-1}.
\]
Here $F$ is extended by the identity. Enclose the support of
the field in $B$. The curve of flow maps is smooth in this
group by joint smoothness and common compact support. Thus
$F_S=\Phi(\lambda(S)/M)$ lies in the neighbourhood for all $S$
for a sufficiently large integer $M$. The maps
$\sigma_\nu(F_S)$ are smooth curves, jointly smooth upon
evaluation. They have common compact support on the parameter
interval by the characterization of smooth curves in
\cite[\S1, first paragraph]{HRT}. The parameter curves here
extend across both ends by their constant values.
Thus we can choose $K_*$ at the outset of the finite product
calculation to contain these supports and all the $\supp V_\nu$.

Use $\exp(\xi(S)V_\nu)$ in the second entries, where $\xi=1$
through $2/3$ and $\xi=0$ from some point before $3/4$ onwards,
with smooth interpolation. This preserves the product since
the first entries are already the identity on the changed
region. Both entries now satisfy the requirements for $J$.
It follows that $J(F)=0$, hence $J(G)=M J(F)=0$.
\end{proof}

We can now finish the projective assertion of
Theorem~\ref{rank-regularity}. For $n=2$ use Lemma~\ref{one-smooth-flow}
and for odd $n$ use the symmetry above. In either case pull the
smooth null concordance back using the homotopy inverse $R$ and
the map $j$ of Section~\ref{weight}. This gives free nullity of
$D_1$ and hence based nullity by Lemma~\ref{pairlaw}. The proof
for $D_2$ already uses smooth fibre substitutions on the shifted
half-plane, smooth local target maps and a smooth compactly
supported isotopy. The changes of parameters in \eqref{sumaxes}
and in Section~\ref{topcell} keep all vertical derivatives
continuous. At the end first smooth $B_n$ relative to the lower
collar by Lemma~\ref{smooth}. Insert its reversed smoothing
concordance with one extra direction, then smooth the comparison
relative to its two end collars and the lower neighbourhood
before undoing the radial modification of $P_n$. This gives
the stated smooth relative conclusion.

\subsection{Reducing the ranks in the comparison diagrams}

Retain $K,\xi,\Lambda$ of Section~\ref{test} and the integers
$t,L$ of Theorem~\ref{rank-regularity}. For $j\in\Lambda$ call
a factor large if $j_i>t$ and small if $1\le j_i\le t$.
An index zero is kept separate. There are at most $b_q$ large
factors since $(b_q+1)(t+1)>r$. Thus at the first comparison
we can give an extra direction to every large factor. We
then replace all of them at once by spaces of smaller cost.

\begin{proposition}\label{rank-saving}
There is a variant of Proposition~\ref{diag-result} with spans
\[
 \begin{gathered}
   K_{\mathrm{in}}\xrightarrow{u_{\mathrm{in}}} M_{\mathrm{in}}
                          \xleftarrow{v_{\mathrm{in}}} K'_0,\\
   K'_{s-1}\xrightarrow{u'_s} M'_s \xleftarrow{v'_s} K'_s
                          \quad (1\le s\le r).
 \end{gathered}
\]
Here $\kappa_{\mathrm{in}}:K_{\mathrm{in}}\to K$ is a homotopy
equivalence with the prescribed bundle identification and
$K'_r=K_r$ with the same map $\omega$ to $\Delta^r$.
All arrows carry bundle isometries, and all the arrows from
the right are mod $p$ homology equivalences for every prime $p$.
There are transverse atlases on finite parts, with the given
flat pullback on $K_r$ and a concordance on each arrow from
the source atlas to the pullback of the target atlas. For
these conclusions it suffices to have the relative fillings
$(B_m,h_m)$ of Section~\ref{diagrams} for even $2\le m\le L$.
The construction preserves the smooth or $C^{2,\alpha}$
regularity of those inputs in the continuous parameter sense.
\end{proposition}

\begin{proof}
Use Lemma~\ref{diag-sync} and the appended segment construction
\eqref{diag-whisker} through index $L$, with only even indices
in the synchronization. Indeed at an even step $m\ge4$ we have
$B_m|_{C_{m-2}}=P_{m-2}\oplus\eps$, and $h_m$ is constant there.
Reverse $h'_{m-2}$ with one extra horizontal axis and extend
this change from $C_{m-2}$ to $C_m$ exactly as in the lemma.
Reversing the extension with one more axis, followed by $h_m$,
restricts to $h'_{m-2}$ with two horizontal axes and a terminal
plateau. Use the same time intervals for all even indices.
Use $P_m,J_m,\mathcal P_m$
and $a_m$ all the way through $2r$. Their definitions in
Sections~\ref{weight} and~\ref{diagrams} use only the recursive
projective formulas, the flat lines and the chosen segments.
No filling $B_m$ occurs in their definitions.

\paragraph{Additional cylinders.}
For each even $m\ge L$ up to $2r$ form
\[
 \widehat J_m=J_m\ \cup_{a_L}\ (C'_L\times I_v),
\]
attaching $v=1$ by $a_L$ followed by $J_L\subset J_m$.
Use the pullback line on the cylinder with the prescribed end
identification. Use $\mathcal P_m$ on $J_m$ and the comparison
$h'_L(v)$ with $m-L$ additional horizontal axes on the cylinder.
This gives a rank $m+1$ atlas. At $v=1$ it glues by
Lemma~\ref{diag-j}, \eqref{diag-whisker} and the end collar,
using Section~\ref{atlas} even if $a_L$ is not injective.
At $v=0$ its restriction to $C'_k$ for even $2\le k\le L$
is $B'_k$ with $m+1-k$ horizontal axes. The chosen point
$1\in C'_0$ goes to $(1,0)$ where every direction is horizontal.

For even $m>L$ also form
\[
 \widehat C_m=C'_m\ \cup_{C'_L}\ (C'_L\times I_v),
\]
using the inclusion at $v=1$. The map
$\widehat C_m\to\widehat J_m$ uses $a_m$ on the old space and
the identity on the cylinder coordinates. This respects the
attachment since $a_m|_{C'_L}=a_L$, with the inclusion understood.

\paragraph{The first span.}
Use the chain model \eqref{diag-chain} for three product diagrams.
For a positive index $j_i$ write $m=2j_i$. The factor spaces are
\[
 \begin{array}{c|ccc}
          & K_{\mathrm{in}} & M_{\mathrm{in}} & K'_0\\ \hline
  0<m\le L & C'_m & C'_m & C'_m\\
  m>L      & \widehat C_m & \widehat J_m & \widehat J_L .
 \end{array}
\]
Use a point at zero. From a small or zero index to a large
index the structure maps go to $v=0$ by the given inclusions in
$C'_L$. Between large indices the maps are the usual inclusions
keeping the cylinder, or the identity in the last column.
Within the small indices use the earlier inclusions.
Both arrows in the first span are identities at small or zero
indices. At a large index the left arrow uses the map just
constructed, and the right arrow uses $\widehat J_L\subset
\widehat J_m$. These are natural maps with the given line
identifications.

Retraction of the added cylinders to their attached ends reduces
the mod $p$ assertion on the right to $J_L\to J_m$. This inclusion
is a mod $p$ equivalence since both spaces contain the same
$\Delta$ by mod $p$ equivalences, by Lemma~\ref{diag-delta}.
The assertion follows on products by K\"unneth and on the chain
model by its finite filtration by chain length. On the leftmost
diagram collapse the extra cylinders to their attached ends and
the appended segments to $C_0$. These collapses commute with the
structure maps and are objectwise homotopy equivalences.
The homotopy colimit argument in Proposition~\ref{diag-result}
therefore gives $\kappa_{\mathrm{in}}$ with the asserted bundle
identification.

Construct one system of choices on $M_{\mathrm{in}}$. A small
factor uses $B'_m$ at cost $m$. A large one uses the atlas
of $\widehat J_m$ at cost $m+1$. As before the cost at zero is
zero and its fixed plane is available. If a chain of dimension
$a$ starts at $j$, the complement has dimension
\[
            d_j\ge q-(2|j|+b_q)\ge 2a .
\]
The cost is nondecreasing in each factor index. The restriction
from a large to a small index retains exactly the initial list
of real axes of $B'_k$ for the smaller even value $k$. All further
axes are horizontal in their named frames. Thus the label
argument of Lemma~\ref{diag-labels} applies. At positive chain
dimension the embedding space is $(d_j-1)$-connected, or a point,
and the complement uses $T(a-1,d_j)$ as in
Lemma~\ref{diag-choice}. This constructs the system. At a vertex
of complement dimension zero take a positively oriented full frame.

Choose the atlas on $K_{\mathrm{in}}$ by pullback from this
system. A constant concordance suffices along $u_{\mathrm{in}}$.
Under $v_{\mathrm{in}}$ each large factor restricts to the
atlas of $\widehat J_L$ and $m-L$ horizontal axes. Move these
last axes into the complement in their assigned frames. For
large indices the retained list has length $L-1$ and at a
small factor of even value $k$ it has length $k-2$. In either order of
reassignment and restriction the discarded columns partition
the same difference of label sets, with the same fixed planes
at zero indices. This gives a valid system on $K'_0$.

On $K'_0$ each large factor now costs $L+1\le m-1$. The total
cost is at most $2|j|$, leaving at least $2a+b_q$ directions.
Hence two systems on this space can be compared over the
prisms of Lemma~\ref{diag-choice}. The boundary sphere has
dimension $a$ and the complement has dimension at least
$2a+1$. At $a=0$ use a path of embeddings and a trivialization
of the complement over the interval. We never compare two
systems on $M_{\mathrm{in}}$.

\paragraph{The remaining spans.}
In $K'_s$ use the flat type through factor $s$ and the types of
$K'_0$ afterwards. In $M'_s$ change only the factor at position
$s$ from its type on $K'_{s-1}$. The three spaces of this factor
in the span are
\[
 \begin{array}{c|ccc}
         & K'_{s-1} & M'_s & K'_s\\ \hline
  0<m\le L & C'_m & J_m & \Delta\\
  m>L      & \widehat J_L & J_L & \Delta .
 \end{array}
\]
The middle column uses inclusions up to $L$ and the identity
thereafter. Use a point at zero in all columns with the maps
to $1$, $(1,0)$ or $o$ as appropriate. The left arrow uses
$a_m$ on small indices and the retraction
$\widehat J_L\to J_L$ on large ones. A point $(x,0)$ retracts
to $a_L(x)$, making this natural even at zero since $a_L(1)=o$.
The right arrow uses the usual inclusion of $\Delta$, giving
the asserted mod $p$ equivalence as in the first span.

In the middle the cost of the changed factor is
$\min(m,L)+1$ for $m>0$. No other factor exceeds its own $m$.
Thus $d_j\ge 2a$ in each middle space, and $d_j\ge 2a+1$ in
each outer space. The same label and extension proofs apply.
Choose a single system on each middle space and the flat
pullback itself on $K'_r$.

For the comparison on the left use $h'_m$ at a small index.
At a large index pull the atlas of $\widehat J_L$ back by
the homotopy which fixes $J_L$ and on its cylinder is
\[
                 (x,v)\longmapsto (x,v+(1-v)u),
                               \qquad 0\le u\le1 .
\]
Transport coefficients in the cylinder line using the given
identification at $v=1$. At $v=0$ and $x\in C'_m$, $m\le L$,
this is $h'_L(u)|_{C'_m}$ and hence precisely $h'_m(u)$ with
the extra horizontal axes. The restriction at $1\in C'_0$
is horizontal throughout. A common time flattening preserves
these equalities.

Use the positions of the middle system throughout this comparison.
At its initial end return the last assigned axis to the complement
for a small index and none for a large one. At the end for the
right arrow all assigned real axes of this factor return to the
complement. In each case the retained labels are the initial
segment of the required length, including the empty list at
zero. By the same difference of label sets as above, this gives
systems on the outer spaces. Use the prism comparisons there
to match their chosen systems. The end collars for the arrows
use the entire inverse images of target chart domains, so both
arrows at a middle space use its same charts on the attached ends.
This proves the assertion about the cylinders.

Finally, Lemma~\ref{smooth} holds with all vertical derivatives
continuous and smooth transitions. In its equation for the inverse
the only term involving a single inverse chart has coefficient
supported where that chart is already jointly smooth. The other
terms use fixed smooth transitions. Thus the implicit solution is
smooth. The proof of Lemma~\ref{elem} uses finite subdivisions,
smooth substitutions and product collars, so with smooth inputs
the same proof gives smooth outputs. Consequently
Corollary~\ref{cells} applies with all vertical derivatives
continuous. These arguments preserve $C^{2,\alpha}$ with the
local bounds described in Proposition~\ref{gain}. All atlas
assertions just made are on finite parts as in
Section~\ref{diagrams}.
\end{proof}

\subsection{Transport to the test complex and regularity}

\begin{proof}[Completion of the proof of Theorem~\ref{rank-regularity}]
Build $V$ of Section~\ref{comparison} using all the spans of
Proposition~\ref{rank-saving}, including the first one, and
the unchanged comparison with $Y$ from $K'_r=K_r$.
Form $E$ afresh for this $V$. The frame connectivity argument
uses the same skeleton dimension and the same $C(q)$, independently
of the number of spans. Lemma~\ref{toruscompat} uses the given
lift through $Y$, which is still present. For each prime apply
Lemma~\ref{transport} successively from $K'_r$ to $K'_0$.
The cylinder of $v_{\mathrm{in}}$ and detection along this
mod $p$ equivalence give compatibility on $M_{\mathrm{in}}$.
Pullback along $u_{\mathrm{in}}$ and its cylinder give it on
$K_{\mathrm{in}}$. Each step includes the base homotopy given
by the bundle identifications.

Take a homotopy inverse $\eta:K\to K_{\mathrm{in}}$ of
$\kappa_{\mathrm{in}}$ and pull the $E$-lift back along $\eta$.
Transport the bundle along $\kappa_{\mathrm{in}}\eta\simeq\id_K$,
for example by the successive polar isometries of
Section~\ref{atlas} on this compact base. The resulting path
of classifying maps gives a lift over the original classifying
map of $\xi$ in the mapping path model. Compatibility persists
by Lemma~\ref{transport}. This gives exactly the single $\mathcal D$-lift
used in Section~\ref{orbit}. The averaging argument uses the
original action on $K$ with its bundle $\xi$ and this lift.
It requires neither an action on the auxiliary diagrams nor
pointwise descent of the atlas along $\kappa_{\mathrm{in}}$.
Lemma~\ref{arith} and Proposition~\ref{ordinary} therefore apply
to the new model.

For Section~\ref{finite} include the additional cylinders and
the two arrows of the first span at each finite index. Their
attaching maps, retractions, and line identifications are
semialgebraic on these parts by the same formulas for $a_m$,
the segment and the cylinders. The new cylinder interiors have
the finite supports of their source points, and the attached
ends use the supports of their target points as in
Lemma~\ref{finite-compact}. No new discrete groups occur.
Consequently the finite approximation and search of
Proposition~\ref{finite-homotopy} apply to the frame bundle
of the modified model. The homotopy inverse $\eta$ was used
only to obtain the lift. Its graph is not part of this search.
On the selected finite part the
construction uses the atlases of Proposition~\ref{rank-saving}.
The largest remaining filling disk has dimension $q+1$ as
before. Relative smoothing on the group times the interval
and the final radial substitution preserve the stated regularity
and both prescribed end maps.

For $0<\alpha<1/(L-1)$ use the argument of
Proposition~\ref{gain} with the largest filling rank now $L$.
Each use of the series satisfies $n-l(1+\alpha)>0$ since
$l\le n-1$ and $2\le n\le L$. All the higher rank formulas
for $P_m$ and $\mathcal P_m$ themselves have smooth transitions
and smooth dependence in the fibre. For $t=1$ the only
required relative filling is $(B_2,h_2)$, proved smooth above.
For $b_q=1$ this covers $r=1,2,3$ and for $b_q=2$ it covers
$r=1,\ldots,5$. In $q=3,4$ the original upper index was
already two. For $q=5,6,7,8,10,12$ the new first span avoids
all the relative fillings of even rank at least four.
For $q=1,2$ the elementary constructions of Section~\ref{intro}
work smoothly. This proves the theorem. The endpoint argument
of Section~\ref{loops} also applies with the groupoid of germs
of the corresponding regularity.
\end{proof}

\begin{remark}
There is a counting constraint specific to the first diagram
if each positive factor at index $j_i$ is assigned separately
either $B'_{2j_i}$ or $P_{2j_i}$ with the indicated costs.
For $t\ge2$ write $r=(b_q+1)t+h$ with $0\le h\le b_q$.
Use $b_q+1$ entries equal to $t$, another $h$ entries equal
to one, and pad with zeroes. Without $B'_{2t}$ this vertex
would cost at least $(b_q+1)(2t+1)+2h=2r+b_q+1$, exceeding $q$.
This only concerns these independent choices of factors.
\end{remark}

\subsection{Limits of two parts of the argument}

Two calculations distinguish restrictions on the methods from
restrictions on the regularity of a foliation.

\paragraph{The sign calculation.}
When $m=d+1\ge3$ is odd, the additive alternating functional
\[
           I(h_1,\ldots,h_m)
                =\int_{\R^d}h_1\,dh_2\wedge\cdots\wedge dh_m
\]
on compactly supported smooth traces is invariant under
orientation preserving changes of axis coordinates and under
simultaneous reversal of the axis orientation and the direction
of rotation. Indeed integration by parts gives alternation, and
the sign of the latter operation is $(-1)^{m+1}$. On the
projective traces write $h=\chi f$ with $f$ the vector of weights
at $Z=0$ and take $\chi=1$ near $[0,1]^d$. For $m\ge2$,
\[
 \begin{aligned}
 I(h_1,\ldots,h_m)
  &=\frac1m\int_{\R^d}\chi^m
       \det[f,\partial_2 f,\ldots,\partial_m f]\,dX\\
  &=\frac1m\prod_{i=2}^{m}
       \int_\R -\lambda'(x)\lambda(x)^{i-2}\,dx
    =\frac1{m!}.
 \end{aligned}
\]
The first equality expands the determinant using alternation.
Differentiated cutoff terms give proportional columns. For the
second equality sum the rows into the first using $\sum f_i=1$.
The remaining matrix is triangular and the product is supported
in the cube. Thus the listed symmetries alone cannot force
vanishing for odd $m$. No invariance of $I$ under general
concordances is asserted.

\paragraph{Disjoint copies.}
For the critical projective family $Y_i=R_{g_i}$, $m=n-1$,
take the same cutoff equal to one on the axis cube. There are
axis points $a_j$ with $g_i(a_j)=\delta_{ij}$, using the origin
and the coordinate unit vectors in the real directions.
Consider disjoint bounded open regions $U_w$ contained in a
common bounded set and fields on them given by
\[
 W_i|_{U_w}=(B_w)_*
   \left(\sum_{j=1}^m a_{ij}^{(w)}Y_j\right),\qquad
 A_w=(a_{ij}^{(w)}).
\]
Here $B_w$ embeds a neighbourhood of the supports and test
points smoothly in $U_w$. Use the zero extension of each
pushed field, with support compactly contained in $U_w$.
If the fields extend with
$C^{2,\alpha}$ regularity across the closure of the union, with
$1/(n-1)\le\alpha\le1$ and Lipschitz second derivatives allowed
at $\alpha=1$, then
\[
                         \sum_w|\det A_w|<\infty .
\]
Indeed let $b_w=\max_{i,j}|a_{ij}^{(w)}|$, and choose a maximizing
pair. At $p=B_w(a_j)$ the field vanishes, and its derivative is
conjugate to that of the corresponding linear combination at $a_j$.
The normal eigenvalues have modulus $2\pi b_w$. At a nearest
point of $\partial U_w$ both first and second derivatives
vanish by compact containment and continuity. Integration along
the joining segment of length $r_w$ gives
\[
       2\pi b_w\le \|DW_i(p)\|\le C r_w^{1+\alpha}/(1+\alpha)
\]
for a common H\"older bound $C$. The open balls of radii $r_w$
are disjoint. Thus $\sum b_w^{n/(1+\alpha)}<\infty$.
In particular $b_w\le1$ except for finitely many $w$, and
$|\det A_w|\le m!b_w^m$ proves the assertion.

In \eqref{torus-tree} the sum of absolute determinants at each
depth is one. Hence changing the placements alone in this
disjoint construction cannot reach the endpoint for the critical
rotation family. This conclusion concerns copies of the given
fields, and imposes no bound on other representatives of their
pair classes.

For the time-one maps of \eqref{torus-tree} the obstruction
persists under a local $C^1$ change of coordinates at a limit
point of an infinite branch. Indeed, every neighbourhood
contains a full subtree. At the corresponding fixed points
of a copy of depth $j\ge1$ a time-one map has an eigenvalue
$\e(N^{-j})$, unchanged by $C^1$ conjugacy. Its distance to
one is at least $4N^{-j}$ by the chord bound for the sine on
$[0,\pi/2]$. Restrict to a subtree of prefix length $j_0$
compactly inside the coordinate neighbourhood. Its regions
have disjoint images in a bounded set. Suppose the conjugated
maps extend in class $C^{2,\alpha}$ and write $H$ for such a
map minus the identity. At the test point $p_w$ of the image
region let $r_w$ be the distance to its boundary. Both $DH$
and $D^2H$ vanish at the nearest boundary point by the identity
collar. Integration as above gives, uniformly in the chosen map,
\[
 4N^{-j}\le\|DH(p_w)\|\le C r_w^{1+\alpha}/(1+\alpha).
\]
There are $(N^m)^{j-j_0}$ image regions at depth $j\ge j_0$.
The balls of radii $r_w$ therefore require total volume at
this depth at least a constant times $N^{mj-jn/(1+\alpha)}$.
Since $m=n-1$, these lower bounds are not summable when
$\alpha\ge1/(n-1)$.

\section{Tests involving the Euler class}\label{euler}

In this appendix $e$ denotes the Euler class. We address a
separate question about the normal bundle. It is not used to
construct the homotopy in Theorem~\ref{main}. Write
$\nu_q^s:B\Gamma_q^{+,s}\to B\SO(q)$ for the oriented normal
bundle map in regularity $s$.

\begin{theorem}\label{euler-products}
Suppose $q\ge2$ is even. For each $d\ge0$ with $4d\le q$,
the pullback by $\nu_q^\infty$ is injective on
\[
        e\,\Q[p_1,\ldots,p_{q/2}]_{4d}
                   \ \subset H^{q+4d}(B\SO(q);\Q),
\]
where the subscript denotes cohomological degree.
There are tests by real analytic foliations of closed manifolds
of dimension $q+4d$. All pure Pontryagin polynomials of that
degree vanish on these tests.
\end{theorem}

\begin{corollary}\label{all-classes}
For every $q$ and $0\le k\le 2q$ the map
\[
  (\nu_q^2)^*:H^k(B\SO(q);\Q)\longrightarrow
                         H^k(B\Gamma_q^{+,2};\Q)
\]
is injective. The same holds with real coefficients.
\end{corollary}
\begin{proof}[Deduction of the corollary]
For odd $q$ apply Corollary~\ref{classes}. For even $q$ the
standard ring description with $e^2=p_{q/2}$ expresses any
class uniquely as a pure Pontryagin polynomial plus $e$ times
a Pontryagin polynomial. First use the smooth tests in the
theorem, regarded as $C^2$ tests, to eliminate the second
summand of any proposed relation. Use Corollary~\ref{classes}
on the first. The same finite evaluation matrices work over
$\R$.
\end{proof}

This gives the assertion asked for in \cite[F.2.5]{List} and
\cite[Problem~14.5]{Hurder} with regularity specified as $C^2$.
The smooth assertion here concerns the part with one Euler
factor. Under smooth Haefliger--Thurston connectivity, its
injectivity would follow already from \cite[\S3]{Frame}.
The point here is to exhibit real analytic test manifolds.
We claim no conclusion here about $e^3$, whose degree
is $3q$. The following proof of Theorem~\ref{euler-products}
uses no projective filling, rotation concordance, or
connectivity conjecture.

\subsection{An even sphere with a nonlinear action}
Let $G=\mathrm{SU}(n,1)$ for $n\ge1$, preserving the Hermitian
form $|z|^2-|w|^2$ on $\C^n\oplus\C$. Denote the open complex
unit ball by $D$. On the real sphere
$S^{2n}=\{(z,t)\in\C^n\oplus\R:|z|^2+t^2=1\}$ use
\[
 g=\begin{pmatrix} A&b\\ c&h\end{pmatrix},\qquad
 j_g(z)=cz+h,\qquad
 g(z,t)=\left(\frac{Az+b}{j_g(z)},\frac{t}{|j_g(z)|}\right).
\]
The denominator is nonzero on the closed ball, since otherwise
$g(z,1)$ would be a nonzero vector in the positive subspace
with nonpositive squared norm for the form. Also
$|j_g(z)|^2-|Az+b|^2=1-|z|^2$. The sphere equation follows,
and the multiplicative chain rule for $j_g$ gives the group
law, including for the last real coordinate. This is a real
analytic action across the equator. It preserves orientation
by connectedness. The first coordinate on $D$ gives the usual
transitive ball action, with stabilizer
$K=S(\mathrm U(n)\times\mathrm U(1))$ at zero.

Choose a torsion-free uniform lattice $\Gamma<G$. To specify
the existence input, $G$ is connected semisimple, so a discrete
cocompact subgroup exists by \cite[Theorem~C]{Borel}.
It is finitely generated. Indeed its translates of a precompact
open set cover $D$, the intersection graph of the cover is
connected, and only finitely many translates of the closure
meet that closure by properness. Apply
\cite[Proposition~2.3(2)]{Borel} in the given complex matrix
representation and pass to a torsion-free subgroup of finite
index. Point stabilizers on $D$ are finite, hence trivial for
$\Gamma$. Working in $G$ itself retains the standard linear
representation.

Over the closed complex $n$-manifold $M=\Gamma\backslash D$
form the flat sphere bundle
\[
         \pi:X=\Gamma\backslash(D\times S^{2n})\to M .
\]
The diagonal action is real analytic and preserves the product foliation with
plaques in the $D$ direction. Its normal bundle identifies
with the oriented vertical tangent $V$. As a smooth bundle
$X$ is also $(\Gamma\backslash G)\times_K S^{2n}$ via
$[\Gamma g,u]\mapsto [g0,gu]$, with inverse obtained by
locally lifting a basepoint to $G$. On $K$ the sphere action
is $(z,t)\mapsto(h^{-1}Az,t)$, with the first block exactly
the isotropy representation on $T_0D$. Thus $X$ is the unit
sphere bundle of $TM\oplus\eps$, with $TM$ taken as real.
For the general topological stable identity and the same Euler
integration argument for even spheres see
\cite[Lemma~4.1 and the calculation following it]{NSphere}.
There the formula is used for a vanishing result above the Bott
range. Here the identification with this specific linear sphere
bundle lets us compute nonzero numbers in the range of interest.
The radial direction and integration along the sphere give
\begin{equation}\label{euler-stable}
 V\oplus\eps\cong\pi^*(TM\oplus\eps),\qquad
 p(V)=\pi^*p(TM),\qquad \pi_!e(V)=2 .
\end{equation}
The orientation of $V$ is the fibre orientation. In particular
$\langle\pi^*a\smile e(V),[X]\rangle=2\langle a,[M]\rangle$
for $a\in H^{2n}(M;\Q)$. Flatness here
uses diffeomorphisms of the sphere. The representation on
$T_0D$ is a representation of $K$. Its Pontryagin classes
need not vanish on a flat principal $G$-bundle reduced to $K$.

\subsection{The characteristic numbers}
Let $E$ be the flat complex bundle of the standard
representation over $M$ and $L$ the negative line with local
frame $(z,1)$. Write $x=c_1(L)$. Viewing $D$ as the space
of negative lines gives
\[
 TM=L^\vee\otimes(E/L),\qquad
 TM\oplus\underline{\C}\cong L^\vee\otimes E
\]
as complex bundles, the second isomorphism using a smooth
splitting. The positive degree rational Chern classes of $E$
vanish by flatness. By the splitting principle in rational cohomology
\[
    c(TM)=(1-x)^{n+1},\qquad
    p(TM_{\R})=(1+x^2)^{n+1}.
\]
Indeed in the second product the terms of positive degree in
the roots of $E$ have symmetric coefficients in those roots
and hence vanish. The line metric on $L$ in the given frame
is $1-|z|^2$. Its Chern form
$-\frac{\ii}{2\pi}\partial\bar\partial\log(1-|z|^2)$
is positive, since the complex Hessian of the negative
logarithm is a positive scalar times the identity plus a
positive semidefinite matrix. With complex orientation this
gives $a_n=\langle x^n,[M]\rangle>0$.
In particular for $n=2$ the three characteristic numbers
on $X$ are
\[
 \left(\langle p_1(V)^2,[X]\rangle,\,
       \langle p_2(V),[X]\rangle,\,
       \langle e(V)p_1(V),[X]\rangle\right)=(0,0,6a_2).
\]

\begin{proof}[Proof of Theorem~\ref{euler-products}]
Use the Newton polynomials $s_j$ in Pontryagin classes,
defined by the $j$th power sum when the $p_i$ are elementary
symmetric functions. They are additive on direct sums.
For each partition $\mu$ of $d$ put $s_\mu=\prod_a s_{\mu_a}$.
These are a rational basis in degree $4d$ since the leading
coefficient of $p_j$ in $s_j$ is $(-1)^{j-1}j$ and $d\le q/4$.
In the above example with $n=2h$ we have
$s_j(V)=(2h+1)\pi^*x^{2j}$, vanishing for $j>h$.

For $\lambda=(\lambda_1,\ldots,\lambda_l)$ a partition of $d$
take the product of the above foliations with $n=2\lambda_i$.
If $q>4d$ include a sphere $S^{q-4d}$ foliated by points.
Let $Y_\lambda$ be this product with product orientation and
$W_\lambda$ its normal bundle. Its dimension as a base for the
normal bundle is $q+4d$, and $W_\lambda$ has rank $q$.
The optional sphere contributes an Euler number two and
no positive Pontryagin class. For $d=0$ this sphere suffices.
All Pontryagin classes come from the product of the ball
quotients of total dimension $4d$, proving the pure vanishing.

Expand $e(W_\lambda)s_\mu(W_\lambda)$ by additivity of the
power sums and multiplicativity of the Euler class.
Each part $\mu_a$ must be assigned to a factor, and only
assignments with sum $\lambda_i$ in each factor can contribute
by degree. Thus $\mu$ must refine $\lambda$. At equal lengths
only identical partitions can pair, with diagonal value
\[
  2^{\,l+\mathbf 1_{\{q>4d\}}}
   \prod_{i=1}^{l}(2\lambda_i+1)a_{2\lambda_i}
   \prod_{j\ge1} m_j(\lambda)! ,
\]
where $m_j(\lambda)$ counts parts equal to $j$.
This follows from \eqref{euler-stable} and the projection
formula on every factor. Ordering by length gives a triangular
matrix with nonzero diagonal, proving the theorem.
\end{proof}
\section*{Construction and verification}

The search in Proposition~\ref{finite-homotopy} is specified by
its input, enumeration and verification conditions. Its termination
is proved by the comparison argument. No execution of the full
search or bound on its running time is claimed. Finite checks of
individual formulas cannot certify the homotopy comparisons or
the existence of the required finite data.

\end{document}